\documentclass[11pt]{amsart}
\usepackage[margin=1.05in]{geometry}
\usepackage{amssymb,mathtools,enumitem,booktabs,array,xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=green!35!black,urlcolor=blue!45!black]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\numberwithin{table}{section}

\setlist[enumerate]{leftmargin=2.2em,itemsep=1pt,topsep=3pt}

\newcommand{\eHK}{e_{\mathrm{HK}}}
\newcommand{\len}{\ell}
\newcommand{\fm}{\mathfrak{m}}
\newcommand{\fn}{\mathfrak{n}}
\newcommand{\fa}{\mathfrak{a}}
\newcommand{\fb}{\mathfrak{b}}
\newcommand{\fc}{\mathfrak{c}}
\newcommand{\fp}{\mathfrak{p}}
\newcommand{\fq}{\mathfrak{q}}
\newcommand{\ft}{\mathfrak{t}}
\newcommand{\fP}{\mathfrak{P}}
\newcommand{\fQ}{\mathfrak{Q}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cK}{\mathcal{K}}
\newcommand{\ps}[1]{[\![#1]\!]}
\newcommand{\ls}[1]{(\!(#1)\!)}
\newcommand{\Rpd}{R_{p,d}}
\newcommand{\Spd}{S_{p,d}}
\newcommand{\Fe}{F^e_*}
\DeclareTextSymbolDefault{\textsection}{OMS}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\FF}{\mathbb{F}}

\newcommand{\one}{\mathbf{1}}
\newcommand{\br}{\mathbf{r}}
\newcommand{\vth}{\vartheta}
\newcommand{\eps}{\varepsilon}
\newcommand{\ol}[1]{\overline{#1}}
\DeclareMathOperator{\Frac}{Frac}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\frk}{frk}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Supp}{Supp}
\DeclareMathOperator{\Sat}{Sat}
\DeclareMathOperator{\res}{res}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\edim}{edim}
\DeclareMathOperator{\hgt}{ht}
\DeclareMathOperator{\coker}{coker}
\DeclareMathOperator{\syz}{syz}
\DeclareMathOperator{\Mat}{Mat}
\DeclareMathOperator{\Pf}{Pf}
\DeclareMathOperator{\Hilb}{Hilb}
\DeclareMathOperator{\End}{End}

\begin{document}

\title[The strong Watanabe--Yoshida conjecture]{The strong Watanabe--Yoshida conjecture\\ for Hilbert--Kunz multiplicity}
\author{Nicholas Cox-Steib}
\date{Draft of December 10, 2026}

\begin{abstract}
Let $(R,\fm,\kappa)$ be a formally unmixed Noetherian local ring of characteristic $p>0$ and dimension $d\ge 2$, and let $\Rpd$ and $\Spd$ denote the hypersurface singularities of type $A_1$ and $A_2$ of dimension $d$. We prove that if $R$ is not a hypersurface, then $\eHK(R)>\eHK(\Spd)\ge\eHK(\Rpd)$. Together with the theorem of Castillo-Rey for complete intersections, this establishes the strong Watanabe--Yoshida conjecture in every dimension and every characteristic, in its sharp form: among the singular rings the quadric $\Rpd$ has the smallest Hilbert--Kunz multiplicity, and the next value is that of $\Spd$. In dimensions two through eight the proof is by volume estimates, which rest on a growth estimate for colengths in a box of parameters. In dimensions at least nine it rests on a comparison theorem: from a complete normal domain $R$ which is regular in codimension two and not a hypersurface we construct a complete intersection $B'$, defined by two equations of order two, with $\eHK(R)-1\ge\frac14\bigl(\eHK(B')-1\bigr)$; and we show that $\eHK(B')-1>4\bigl(\eHK(\Spd)-1\bigr)$ when $d\ge 9$. The last estimate requires precise information about $\eHK(\Spd)$, which we obtain in the representation ring of Han and Monsky. The same method gives explicit formulas for the Hilbert--Kunz functions of diagonal hypersurfaces, and we determine the hypersurfaces whose Hilbert--Kunz multiplicity is equal to $\eHK(\Spd)$.
\end{abstract}

\maketitle

\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}\label{sec:intro}

\subsection{The conjecture and the main theorem}
Let $(R,\fm,\kappa)$ be a Noetherian local ring of characteristic $p>0$ and dimension $d$. The \emph{Hilbert--Kunz function} of $R$ assigns to a power $q=p^e$ of the characteristic the length
\[
h_q(R)=\len_R\bigl(R/\fm^{[q]}\bigr),\qquad \fm^{[q]}=(x^q\mid x\in\fm),
\]
and the \emph{Hilbert--Kunz multiplicity} of $R$ is the limit $\eHK(R)=\lim_{q\to\infty}h_q(R)/q^d$, which exists by a theorem of Monsky \cite{Mon83}. One always has $\eHK(R)\ge 1$, and a formally unmixed ring is regular if and only if $\eHK(R)=1$ \cite{WY00,HY02}. The question which singular rings have the smallest Hilbert--Kunz multiplicity led Watanabe and Yoshida to the following conjecture \cite[Conjecture~4.2]{WY05}. For $n\ge 1$ let
\[
Q_{2r}=U_1V_1+\dots+U_rV_r,\qquad Q_{2r+1}=U_1V_1+\dots+U_rV_r+W^2
\]
be the standard quadratic form in $n=2r$ or $n=2r+1$ variables, and for $d\ge 1$ put
\[
\Rpd=\kappa\ps{X_0,\dots,X_d}/(Q_{d+1}),\qquad \Spd=\kappa\ps{X_1,\dots,X_d,Z}/(Q_d+Z^3),
\]
where $Q_n$ is written in the $n$ variables $X$. These are hypersurfaces of dimension $d$, the singularities of type $A_1$ and $A_2$; if $p>2$ and $\kappa$ is algebraically closed, $\Rpd$ is isomorphic to $\kappa\ps{X_0,\dots,X_d}/(X_0^2+\dots+X_d^2)$.

\begin{conjecture}[Watanabe--Yoshida]\label{conj:WY}
Let $(R,\fm,\kappa)$ be a formally unmixed Noetherian local ring of dimension $d\ge 1$ and characteristic $p>0$ with algebraically closed residue field. If $R$ is not regular, then:
\begin{enumerate}
\item[\textup{(1)}] $\eHK(R)\ge\eHK(\Rpd)$;
\item[\textup{(2)}] the inequality in \textup{(1)} is strict unless the $\fm$-adic completion of $R$ is isomorphic to $\Rpd$;
\item[\textup{(3)}] $\eHK(\Rpd)\ge 1+c_d$, where the numbers $c_d$ are defined by $\sec x+\tan x=1+\sum_{d\ge1}c_dx^d$.
\end{enumerate}
\end{conjecture}

The conjecture was stated in \cite{WY05} for $p>2$; the form above, which makes sense in every characteristic, is taken from \cite{CR25}. Following \cite{CR25}, we refer to parts (1) and (2) together as the \emph{strong Watanabe--Yoshida conjecture}. Part (3) concerns one explicit family of rings. The numbers $c_d$ appear in the identity $\lim_{p\to\infty}\eHK(\Rpd)=1+c_d$ of Gessel and Monsky \cite{GM10}; the inequality was established for large $p$ by Trivedi \cite{Tri21,Tri23} and for all odd $p$ by Meng \cite{Men25}, see also \cite{PSSY25,Kah25,Men26}, and \cite{CR25} for $p=2$. Parts (1) and (2) were proved by Watanabe and Yoshida up to dimension four \cite{WY01,WY05}, by Aberbach and Enescu in dimensions five and six \cite{AE13}, and in dimension seven in \cite{CSA24}; they are known for rings of multiplicity at most five \cite{AE13}, and for complete intersections by the work of Enescu and Shimomoto \cite{ES05} and of Castillo-Rey \cite{CR25}. We refer to \cite{Hun13} for background on Hilbert--Kunz theory and to \cite{JNS+23} for further results related to the conjecture.

For complete intersections more is true. Castillo-Rey shows in \cite{CR25} that the $A_2$ singularity comes next: if $R$ is a complete intersection of dimension $d\ge 2$ which is not regular and whose completion is not isomorphic to $\Rpd$, then
\begin{equation}\label{eq:CR}
\eHK(R)\ \ge\ \eHK(\Spd)\ >\ \eHK(\Rpd).
\end{equation}
The methods of \cite{ES05,CR25} use the defining equations of a complete intersection, through the upper semicontinuity of the Hilbert--Kunz multiplicity in families \cite{ES05}. The main result of this paper is the inequality \eqref{eq:CR}, in strict form, for all rings which are not hypersurfaces. We say that a Noetherian local ring is a \emph{hypersurface} if its completion is isomorphic to $T/(f)$ for a regular local ring $T$ and an element $f\in T$; in particular regular rings are hypersurfaces.

\begin{theorem}\label{thm:main}
Let $(R,\fm,\kappa)$ be a formally unmixed Noetherian local ring of characteristic $p>0$ and dimension $d\ge 2$. If $R$ is not a hypersurface, then
\[
\eHK(R)\ >\ \eHK(\Spd)\ \ge\ \eHK(\Rpd).
\]
\end{theorem}

No assumption is made on the residue field, and the numbers $\eHK(\Rpd)$ and $\eHK(\Spd)$ do not depend on the field over which the two hypersurfaces are defined. Combined with the statement for hypersurfaces, Theorem~\ref{thm:main} gives the following.

\begin{corollary}\label{cor:swy}
Let $(R,\fm,\kappa)$ be a formally unmixed Noetherian local ring of characteristic $p>0$ and dimension $d\ge 2$ with algebraically closed residue field, and suppose that $R$ is not regular.
\begin{enumerate}
\item[\textup{(1)}] $\eHK(R)\ge\eHK(\Rpd)$, with equality if and only if the completion of $R$ is isomorphic to $\Rpd$. That is, parts \textup{(1)} and \textup{(2)} of Conjecture~\ref{conj:WY} hold in every dimension $d\ge 2$ and every characteristic.
\item[\textup{(2)}] If the completion of $R$ is not isomorphic to $\Rpd$, then $\eHK(R)\ge\eHK(\Spd)>\eHK(\Rpd)$, and the first inequality is strict if $R$ is not a hypersurface.
\end{enumerate}
\end{corollary}

For hypersurfaces, the two statements of the corollary are contained in \cite[Theorem~A]{CR25}; for $p>2$ the inequality $\eHK(R)\ge\eHK(\Rpd)$ for complete intersections is due to \cite{ES05}. We include a proof of the hypersurface case, which also determines the rings with $\eHK(R)=\eHK(\Spd)$ (Theorem~\ref{thm:second} and Proposition~\ref{prop:secondrings}): if $p$ is odd or $d$ is even, these are the rings whose completion is isomorphic to $\Spd$. Thus, for formally unmixed local rings of dimension $d\ge2$ with algebraically closed residue field, the three smallest values of the Hilbert--Kunz multiplicity are $1<\eHK(\Rpd)<\eHK(\Spd)$.

\begin{remark}\label{rem:dimone}
In dimension one the Hilbert--Kunz multiplicity is the Hilbert--Samuel multiplicity $e(R)$, and $\eHK(R_{p,1})=2$. A formally unmixed ring of dimension one is Cohen--Macaulay, so $\edim R\le e(R)$; hence a ring of dimension one which is not a hypersurface has $\eHK(R)\ge 3$.
\end{remark}

\subsection{Rings which are not hypersurfaces}
By the usual reductions, which are carried out in Section~\ref{sec:reduction}, Theorem~\ref{thm:main} follows from the case of complete normal domains with algebraically closed residue field. Put
\begin{equation}\label{eq:bd}
b_{2r}=\tfrac23\,2^{1-r},\qquad b_{2r+1}=2^{-r}\qquad(r\ge1),
\end{equation}
so that $b_2,b_3,\dots,b_9=\frac23,\frac12,\frac13,\frac14,\frac16,\frac18,\frac1{12},\frac1{16}$. These numbers are upper bounds for the two hypersurfaces: $\eHK(\Rpd)\le\eHK(\Spd)\le 1+b_d$ for all $p$ and all $d\ge 2$ (Propositions~\ref{prop:halving} and~\ref{prop:compared}).

\begin{theorem}\label{thm:normal}
Let $(R,\fm,\kappa)$ be a complete normal local domain of characteristic $p>0$ and dimension $d\ge2$ with algebraically closed residue field, and suppose that $R$ is not a hypersurface.
\begin{enumerate}
\item[\textup{(i)}] If $2\le d\le 8$, then $\eHK(R)>1+b_d$.
\item[\textup{(ii)}] If $d\ge 9$ and $R$ is regular in codimension two, then for every $q=p^e\ge p$
\[
\frac{h_q(R)}{q^d}\ \ge\ \eHK(\Spd)+\frac{\gamma_{p,d}}{4},
\]
where $\gamma_{p,d}>0$ is a number depending only on $p$ and $d$, defined in \eqref{eq:margin}.
\item[\textup{(iii)}] If $d\ge 3$ and $R$ is not regular in codimension two, then $\eHK(R)\ge\frac32$.
\end{enumerate}
In each case $\eHK(R)>\eHK(\Spd)\ge\eHK(\Rpd)$.
\end{theorem}

For $d\le 7$ part (i) should be compared with the results of \cite{WY01,WY05,AE13,CSA24} quoted above; dimension eight is new. Part (i) is proved by the method of volume estimates, which goes back to \cite{WY05} and was developed in \cite{AE08,AE13,CSA24}: for a system of parameters $x_1,\dots,x_d$ which generates a reduction of $\fm$, one bounds $h_q(R)$ from below by counting monomials in the parameters. Our main tool is the following estimate, which holds at each level $q$.

\begin{theorem}\label{thm:boxintro}
Let $(R,\fm,\kappa)$ be a complete local domain of characteristic $p>0$ and dimension $d$ with algebraically closed residue field, and let $x_1,\dots,x_d$ generate a reduction of $\fm$ and be in general position in the sense of Lemma~\ref{lem:genpos}. Then for every $q$ and all integers $1\le u_i\le q$,
\[
\len_R\bigl(R/(\fm^{[q]},x_1^{u_1},\dots,x_d^{u_d})\bigr)-u_1\cdots u_d\ \le\ \len_R\bigl(R/\fm^{[q]}\bigr)-q^d.
\]
\end{theorem}

When $u_2=\dots=u_d=q$ this is, in the limit, \cite[Lemma~3.11]{CSA24}. Counting in a box whose sides are shorter than $q$ by a factor $b\ge1$ gives a lower bound for $\eHK(R)$ with two free parameters (Proposition~\ref{prop:cutbox}), in which the Cohen--Macaulay hypothesis of the earlier estimates is replaced by an ideal defined through the free rank of $R$ over a parameter ring. Part (i) of Theorem~\ref{thm:normal} is then reduced to a finite table of inequalities between integers (Table~\ref{tab:boxes}). For surfaces the same inequality gives the bound $\eHK(R)\ge\frac32$ of Watanabe and Yoshida \cite{WY00,WY01}, and part (iii) follows by localization (Corollary~\ref{cor:surfaces}).

In dimensions $d\ge 9$ the thresholds $\eHK(\Spd)-1$ are too small for this method, and part (ii) is proved by comparing $R$ with a complete intersection.

\begin{theorem}\label{thm:compintro}
Let $(R,\fm,\kappa)$ be a complete normal local domain of characteristic $p>0$ and dimension $d\ge3$ with algebraically closed residue field, and suppose that $R$ is regular in codimension two and is not a hypersurface. Let $K=\kappa\ls{w}$. Then there are power series $f,g\in(s_1,\dots,s_d)^2K\ps{s_1,\dots,s_d}$ such that the complete intersection
\[
B'=K\ps{s_1,\dots,s_d,t,z}/(t^2-f,\ z^2-g)
\]
satisfies, for every $q=p^e$,
\[
\frac{h_q(R)}{q^d}-1\ \ge\ \frac14\Bigl(\frac{h_q(B')}{q^d}-1\Bigr).
\]
In particular $\eHK(R)-1\ge\frac14\bigl(\eHK(B')-1\bigr)$.
\end{theorem}

\begin{theorem}\label{thm:twoeqintro}
Let $K$ be a field of characteristic $p>0$, let $d\ge8$, and let $D=K\ps{s_1,\dots,s_d}$, with maximal ideal $\ft$. Let $f,g\in\ft^2$ and $B'=D\ps{t,z}/(t^2-f,\ z^2-g)$. Then
\[
\eHK(B')-1\ \ge\ \frac{h_p(B')}{p^d}-1\ \ge\ 4\bigl(\eHK(\Spd)-1\bigr)\ \ge\ 4\bigl(\eHK(\Rpd)-1\bigr),
\]
and the second inequality is strict if $d\ge 9$. For odd $p$ the same holds for every complete intersection defined by two equations of order at least two in a power series ring of dimension $d+2$.
\end{theorem}

For $d\ge 9$ the two theorems combine to $\eHK(R)-1\ge\frac14(\eHK(B')-1)>\eHK(\Spd)-1$, which is the limit form of Theorem~\ref{thm:normal}(ii). Theorem~\ref{thm:compintro} holds in every dimension $d\ge 3$, but Theorem~\ref{thm:twoeqintro} does not extend to small $d$ (Remark~\ref{rem:boundary}).

The ring $B'$ of Theorem~\ref{thm:compintro} is found as follows. Choose $x_1,\dots,x_d$ which generate a reduction of $\fm$ and for which $\Frac R$ is separable over the fraction field of $A=\kappa\ps{x_1,\dots,x_d}$, and a further generator $y$ of $\fm$. If $R$ were unramified over the subring $A[y]$ at every prime $P$ for which $R_P$ is regular, then $R$ would be equal to $A[y]$, a hypersurface; this is Theorem~\ref{thm:ram}, which we prove by applying Grothendieck's connectedness theorem to the completed tensor product of $R$ with itself. So there is a prime $P$, with $R_P$ regular and $\dim R/P=1$, at which the differentials $dx_1,\dots,dx_d,dy$ satisfy two independent linear relations. The normalization of $R/P$ is a power series ring $\kappa\ps{w}$, and in $S=R\ps{w}$ the two relations give elements $f,g$ which lie in the second symbolic power of the prime $\fP=\ker(S\to\kappa\ps{w})$ and whose images $f_0,g_0$ in $R=S/wS$ are $\kappa$-linear combinations of $x_1,\dots,x_d,y$. Put $B=S[t,z]/(t^2-f,z^2-g)$ and $B_0=B/wB=R[t,z]/(t^2-f_0,z^2-g_0)$. The completion of $B$ at the prime lying over $\fP$ is the ring $B'$, and localization gives $h_q(B')\le h_q(B_0)$ (Proposition~\ref{prop:lower}). On the other hand
\[
h_q(B_0)-q^d\ \le\ 4\bigl(h_q(R)-q^d\bigr),
\]
where the constant four is the rank of $B_0$ over $R$. If $g_0$ is a linear form in the parameters, this is a case of Theorem~\ref{thm:boxintro}, because $h_q(B_0)$ is the sum of the colengths of four boxes with sides $\lfloor q/2\rfloor$ or $\lceil q/2\rceil$ (Lemma~\ref{lem:fourboxes}). Otherwise it follows from a theorem on the numbers of generators of modules over $B_0$ (Theorem~\ref{thm:tworoots}), whose hypotheses are formulated with two homomorphisms from $R[t]/(t^2-f_0)$ to a valuation ring; they are arranged by choosing $y$, before the prime $P$, as an element whose two conjugates over $A$ differ to the least possible order.

\subsection{The two hypersurfaces and diagonal hypersurfaces}
Theorem~\ref{thm:twoeqintro} compares a complete intersection with the number $\eHK(\Spd)$, which must therefore be known precisely; in dimension eight, for instance, $\eHK(\Spd)$ and $\eHK(\Rpd)$ differ by about one percent (Table~\ref{tab:values}). The second part of the paper supplies this information, and applies the method by which it is obtained to diagonal hypersurfaces in general. The first result is elementary and holds in every characteristic.

\begin{theorem}\label{thm:hypintro}
Let $p$ be a prime and $d\ge 2$.
\begin{enumerate}
\item[\textup{(1)}] $\eHK(\Rpd)<\eHK(\Spd)\le\eHK(R_{p,d-1})$, and $\eHK(\Rpd)-1\le b_{d+1}$, $\eHK(\Spd)-1\le b_d$.
\item[\textup{(2)}] There is a concave function $P=P^{(d)}$ on $[0,1]$ with $P(0)=0$ such that $\eHK\bigl(\kappa\ps{X,Z}/(Q_d+Z^m)\bigr)=mP(\frac1m)$ for all $m\ge1$; in particular $\eHK(\Spd)=3P(\frac13)$, and $\eHK(\Rpd)=2P(\frac12)$ if $p$ is odd or $d$ is even. If $p=2$ and $d$ is odd, then $\eHK(S_{2,d})=\eHK(R_{2,d-1})$.
\item[\textup{(3)}] Let $\kappa$ be algebraically closed, and let $R$ be a complete hypersurface of dimension $d$ with coefficient field $\kappa$ which is neither regular nor isomorphic to $\Rpd$. Then $\eHK(R)\ge\eHK(\Spd)$. If $p$ is odd or $d$ is even, then either $R\cong\Spd$ or
\[
\eHK(R)\ \ge\ \eHK\bigl(\kappa\ps{X,Z}/(Q_d+Z^4)\bigr)\ >\ \eHK(\Spd).
\]
If $p=2$ and $d$ is odd, then $\eHK(R)=\eHK(S_{2,d})$ if and only if the quadratic part of the equation of $R$ has exactly a line of singular directions.
\end{enumerate}
\end{theorem}

See Propositions~\ref{prop:halving} and~\ref{prop:compared}, Corollary~\ref{cor:separation} and Theorem~\ref{thm:second}. The strict inequality in (1) and the inequality $\eHK(R)\ge\eHK(\Spd)$ in (3) are due to Castillo-Rey \cite[Theorem~A]{CR25}; we have not found the cases of equality in the literature in this generality. In the last case of (3) the rings in question all have the same Hilbert--Kunz function, but they need not be isomorphic to $S_{2,d}$.

For odd $p$ both hypersurfaces are diagonal, and their Hilbert--Kunz functions can be computed in the representation ring $\Gamma$ of Han and Monsky \cite{HM93}, by means of the description of its first level by the author and Redner \cite{CSR26}. Put $\eta=(p-1)/2$ and $\Sigma_r(p)=\sum_{k=0}^{p-1}\sec^r(2k\pi/p)$.

\begin{theorem}\label{thm:oddintro}
Let $p$ be an odd prime and $d\ge 1$. There are integers $\omega_{p,d}$ and $\omega'_{p,d}$ with $0\le\omega_{p,d},\omega'_{p,d}<p^d$ such that, with $\alpha_{p,d}=\eHK(\Rpd)$ and $\beta_{p,d}=\eHK(\Spd)$, for every $q=p^e$
\[
h_q(\Rpd)=\alpha_{p,d}\,q^d-(\alpha_{p,d}-1)\,\omega_{p,d}^{\,e},\qquad
h_q(\Spd)=\beta_{p,d}\,q^d-(\beta_{p,d}-1)\,(\omega'_{p,d})^{e},
\]
and
\[
\eHK(\Rpd)=1+\frac{h_p(\Rpd)-p^d}{p^d-\omega_{p,d}},\qquad
\eHK(\Spd)=1+\frac{h_p(\Spd)-p^d}{p^d-\omega'_{p,d}}.
\]
Moreover:
\begin{enumerate}
\item[\textup{(1)}] $\omega_{p,d}=(-1)^{\eta(d+1)}\Sigma_{d-1}(p)/p$ and $h_p(\Rpd)-p^d=\omega_{p,d+2}-\omega_{p,d}$; for $d\ge2$ the number $\omega_{p,d}$ is a polynomial in $p$ of degree $d-2$;
\item[\textup{(2)}] $h_p(\Spd)$ and $\omega'_{p,d}$ are explicit finite trigonometric sums, and for $d\ge2$ they are polynomials in $p$ on each of the residue classes $p\equiv\pm1$ modulo $3$;
\item[\textup{(3)}] for $p\ge5$ and $d\ge8$ we have $\beta_{p,d}-1<1.6675\,\bigl(p\sin\frac{\pi}{2p}\bigr)^{-d}$.
\end{enumerate}
\end{theorem}

See Theorem~\ref{thm:HKtwo}, Corollary~\ref{cor:trig}, Propositions~\ref{prop:upperA2} and~\ref{prop:universal}, and Corollary~\ref{cor:closed}. For example,
\[
\alpha_{p,4}=\frac{29p^2+15}{24p^2+12},\qquad
\beta_{p,3}=\frac{77p^2+77\eps p+26}{54p^2+54\eps p+18},\qquad
\beta_{p,4}=\frac{103p^3+103\eps p^2+61p+48\eps}{9\,(9p^3+9\eps p^2+5p+4\eps)},
\]
where $p\ge5$ and $p\equiv\eps=\pm1$ modulo $3$ in the last two formulas. Part (3) is the estimate which enters the proof of Theorem~\ref{thm:twoeqintro}. The mechanism behind Theorem~\ref{thm:oddintro} applies to all diagonal hypersurfaces.

\begin{theorem}\label{thm:diagintro}
Let $p$ be an odd prime, let $a_1,\dots,a_n\ge2$ be integers prime to $p$, with $n\ge2$, and let
\[
R=\kappa\ps{X_1,\dots,X_n}/(X_1^{a_1}+\dots+X_n^{a_n}),\qquad d=\dim R=n-1.
\]
Let $h$ be the least positive integer such that $p^h\equiv\pm1$ modulo $2a_i$ for all $i$; if one of the exponents is equal to two, it suffices that $p^h\equiv\pm1$ modulo $a_i$ for all $i$. Then there are nonnegative integers $A_0,\dots,A_{h-1}$ and $C_0,\dots,C_{h-1}$, each obtained from a product of explicit elements of the first level of $\Gamma$, such that $\Lambda=A_0\cdots A_{h-1}<p^{dh}$,
\[
\eHK(R)=1+\frac{\sum_{j=0}^{h-1}A_0\cdots A_{j-1}\,C_j\,p^{d(h-1-j)}}{p^{dh}-\Lambda},
\]
and $h_{p^{i+th}}(R)=\eHK(R)\,p^{d(i+th)}-\bigl(\eHK(R)\,p^{di}-h_{p^i}(R)\bigr)\Lambda^t$ for $0\le i<h$ and $t\ge0$. In particular, if $p\equiv\pm1$ modulo every $a_i$, and one of the exponents is two or all of them are odd, then $\eHK(R)=1+(h_p(R)-p^d)/(p^d-A_0)$.
\end{theorem}

See Theorems~\ref{thm:diag} and~\ref{thm:square} and Corollary~\ref{cor:onestep}. That the Hilbert--Kunz function of a diagonal hypersurface has this shape is the theorem of Han and Monsky \cite{HM93}; here the constants are identified as products in the first level of $\Gamma$, so that by \cite{CSR26} they are finite trigonometric sums. For the singularities $X_1^2+\dots+X_d^2+Z^a$ of type $A_{a-1}$ all constants are values of universal polynomials, and $h_p-p^d$ is a combination of numbers of Jordan blocks with positive coefficients (Proposition~\ref{prop:universal} and Theorem~\ref{thm:excess}); for example, if $p\equiv\eps=\pm1$ modulo $a$ and $3\le a<p$, then
\[
\eHK\bigl(X_1^2+X_2^2+X_3^2+Z^a\bigr)=\frac{(9a^2-4)(p^2+\eps p)+2(a-2)(5a-2)}{6a\bigl(a(p^2+\eps p)+a-2\bigr)}.
\]
At the opposite extreme, a term $Z^{p^\nu}$ can be eliminated in every characteristic (Proposition~\ref{prop:ppower}).

\subsection{Relation to earlier work}
Han and Monsky \cite{HM93} introduced the ring $\Gamma$ and used it to show that the Hilbert--Kunz function of a diagonal hypersurface is the sum of a term $c\,p^{de}$ and a correction of a very restricted kind, and that its Hilbert--Kunz multiplicity is rational; further hypersurfaces were treated by Chiang and Hung \cite{CH98}. The self-similar structure of $\Gamma$ was formulated by Monsky and Teixeira \cite{MT06}, see also \cite{CZ25}; we quote it in Theorem~\ref{thm:theta}. The description of the first level by sine vectors is due to the author and Redner \cite{CSR26}, and it is the starting point of Sections~\ref{sec:HM}--\ref{sec:power}. For the quadric, Theorem~\ref{thm:oddintro} is not new: the quotient formula and the expression through secant sums are known \cite{CR25,CSR26,Men26,PSSY25}, and Meng \cite{Men26} and Pak, Shapiro, Smirnov and Yoshida \cite{PSSY25} give rational expressions for $\eHK(\Rpd)$ in every dimension and prove that it decreases with $p$. We prove it here because the same argument gives the $A_2$ hypersurface, for which the quotient formula is in \cite[Section~2]{CR25}, and, with one more idea, all diagonal hypersurfaces. The $F$-signature functions of diagonal hypersurfaces are studied in \cite{CSTZ24}. In view of the history of the subject we make no claim of priority for individual evaluations.

\subsection{Organization and computations}
Section~\ref{sec:prelim} contains the conventions and the standard facts about Hilbert--Kunz functions which we use. Section~\ref{sec:hyp} treats the two hypersurfaces in every characteristic and proves parts (1) and (2) of Theorem~\ref{thm:hypintro}, except for the strictness of the first inequality. Section~\ref{sec:reduction} contains the reduction to complete normal domains. Sections~\ref{sec:box} and~\ref{sec:small} prove Theorem~\ref{thm:boxintro} and parts (i) and (iii) of Theorem~\ref{thm:normal}. Sections~\ref{sec:ram}--\ref{sec:comparison} contain the comparison theorem, and Section~\ref{sec:proofs} deduces Theorems~\ref{thm:main} and~\ref{thm:normal} from it and from Theorem~\ref{thm:twoeqintro}. The latter is proved in Section~\ref{sec:quadrics}, after the representation ring has been recalled in Section~\ref{sec:HM} and Theorem~\ref{thm:oddintro} has been proved in Section~\ref{sec:odd}; Sections~\ref{sec:HM}--\ref{sec:quadrics} are independent of Sections~\ref{sec:reduction}--\ref{sec:proofs}. Section~\ref{sec:second} determines the hypersurfaces which attain the second value and proves Corollary~\ref{cor:swy}. Sections~\ref{sec:diag} and~\ref{sec:power} treat diagonal hypersurfaces.

Two steps of the proof of Theorem~\ref{thm:main} are numerical. The proof of Theorem~\ref{thm:normal}(i) ends with Table~\ref{tab:boxes}, whose $44$ endpoint inequalities between integers were verified in exact arithmetic; and the proof of Theorem~\ref{thm:twoeqintro} for odd $p$ ends with a comparison of two finite trigonometric sums, which is carried out by hand with explicit elementary estimates. The polynomial identities of Corollary~\ref{cor:closed} for $d=4$ were obtained by symbolic summation. Hilbert--Kunz functions and colengths quoted in examples and remarks without proof were computed with \textsc{Singular} \cite{DGPS} or by rank computations over finite fields; they illustrate the statements and are not used in the proofs.

\subsection{AI disclosure}
This paper was drafted largely with the help of artificial intelligence, followed by substantial revision. Artificial intelligence was also involved in checking the arguments, and it contributed substantially to the results. This project is the outcome of intense collaboration with AI tools over the course of several months; the models used were Astra~6.0 and Astra~6.2 of OpenAI and Claude Fable~5.2 of Anthropic. The basic mechanism behind the comparison with a complete intersection (Sections~\ref{sec:ram}--\ref{sec:comparison}) is due to AI, with intuitive motivation and extensive guidance from the author. The main result in dimensions up to eight (Sections~\ref{sec:box} and~\ref{sec:small}) was derived by the author before AI was involved, based on the techniques of \cite{CSA24}; working with the AI improved those arguments, the bounds and the exposition. Many of the results and ideas about the Hilbert--Kunz functions of diagonal hypersurfaces (Sections~\ref{sec:HM}, \ref{sec:odd}, \ref{sec:diag} and~\ref{sec:power}) were known to the author in one form or another and were foreshadowed at the end of \cite{CSR26}. The papers \cite{Men26} and \cite{CR25} also provided important ideas. For these sections, the AI contributed computational details and examples.

The present text is a provisional form of this research paper, released on Hexagon, and it is pending further heavy revision and rewriting by the author.

\section{Preliminaries}\label{sec:prelim}

\subsection{Conventions}
All rings are commutative and Noetherian, with the exception of the valuation rings of Section~\ref{sec:roots}; $p$ is a prime number, and $q=p^e$ always denotes a power of $p$. A local ring $(R,\fm,\kappa)$ has maximal ideal $\fm$ and residue field $\kappa$. For an ideal $I$ of a ring of characteristic $p$ we write $I^{[q]}=(u^q\mid u\in I)$; if $I=(u_1,\dots,u_s)$ then $I^{[q]}=(u_1^q,\dots,u_s^q)$. We write $\len_R(M)$, or $\len(M)$, for the length of an $R$-module $M$, and for a local ring of characteristic $p$ and dimension $d$ we put $h_q(R)=\len_R(R/\fm^{[q]})$, so that $\eHK(R)=\lim_{q\to\infty}h_q(R)/q^d$. The Hilbert--Samuel multiplicity of $R$ is denoted $e(R)$ and its embedding dimension $\edim R$. The ring $R$ is \emph{formally unmixed} if $\dim\widehat R/P=\dim R$ for every associated prime $P$ of its completion $\widehat R$. The conditions $(S_j)$ and $(R_j)$ are those of Serre; $R$ is normal if and only if it satisfies $(R_1)$ and $(S_2)$, and $R$ is \emph{regular in codimension two} if it satisfies $(R_2)$.

Let $R$ be a complete local ring with coefficient field $\kappa$, and let $x_1,\dots,x_d$ be a system of parameters. By Cohen's structure theorem the subring $A=\kappa\ps{x_1,\dots,x_d}\subseteq R$ is a power series ring over which $R$ is a finitely generated module \cite[\S29]{Mat86}. We call $A$ a \emph{parameter ring}. If $R$ is a domain, $E=\rank_AR=[\Frac R:\Frac A]$ is the degree of $R$ over $A$. The ideal $Q=(x_1,\dots,x_d)R$ is a \emph{reduction} of $\fm$ if $\fm^{r+1}=Q\fm^r$ for some $r$.

\subsection{Jordan types}\label{ss:jordan}
Let $T$ be a nilpotent endomorphism of a finite-dimensional vector space $W$ over a field. A \emph{Jordan basis} of $W$ for $T$ is a basis which is a disjoint union of \emph{Jordan chains} $v,Tv,\dots,T^{j-1}v$ with $T^jv=0$. The chains correspond to the Jordan blocks of $T$, and we call $j$ the size of the block. We write $m_j(T)$ for the number of blocks of size $j$; the partition of $\dim W$ with $m_j(T)$ parts equal to $j$ is the \emph{Jordan type} of $T$. For the Jordan types of multiplication maps on Artinian algebras we refer to \cite{IMM22}, whose terminology we follow. Since $T^i$ removes the first $\min(i,j)$ vectors of a chain of length $j$,
\begin{equation}\label{eq:jordan}
\dim W/T^iW=\sum_j m_j(T)\,\min(i,j)\qquad(i\ge0).
\end{equation}
In particular the number of Jordan blocks of $T$ is $\dim W/TW$, and the number of blocks of size at least $i$ is $\dim T^{i-1}W/T^iW$.

\subsection{Frobenius pushforwards}
For an $R$-module $M$ let $\Fe M$ denote $M$ with scalars restricted along the $e$th power of the Frobenius endomorphism, and write $\Fe u$ for the element of $\Fe M$ represented by $u\in M$; thus $r\cdot\Fe u=\Fe(r^qu)$. Multiplication by $r$ before applying $\Fe$ defines an $R$-linear endomorphism $T_r\colon\Fe u\mapsto\Fe(ru)$ of $\Fe M$, and
\begin{equation}\label{eq:Tr}
T_r^{\,q}=r\cdot\mathrm{id}.
\end{equation}
Assume that $R$ is complete with perfect coefficient field $\kappa$. On a parameter ring $A=\kappa\ps{x}$ the module $\Fe A$ is free of rank $q^d$ with basis $\Fe(x^a)$, $0\le a_i<q$; hence $\Fe R$ is a finitely generated $R$-module.

\begin{lemma}[{\cite[Proposition~2.3]{Kun76}}]\label{lem:kunz}
Let $R$ be a complete local domain of dimension $d$ with perfect coefficient field, and $P$ a prime of $R$ with residue field $\kappa(P)=\Frac(R/P)$. Then
\begin{equation}\label{eq:fielddeg}
[\kappa(P):\kappa(P)^q]=q^{\dim R/P}=q^{\,d-\hgt P}.
\end{equation}
In particular $\rank_R\Fe R=q^d$.
\end{lemma}

Indeed, for a power series ring $\kappa\ps{x_1,\dots,x_n}$ over a perfect field the monomials $x^a$ with $0\le a_i<q$ are a basis of its fraction field over the subfield of $q$th powers, and the degree $[K:K^q]$ of a field $K$ does not change under a finite extension; applied to a parameter ring of $R/P$ this gives \eqref{eq:fielddeg}. The last statement is the case $P=0$.

For a finitely generated module $M$ over a local ring $(C,\fb)$ let $\mu_C(M)=\dim M/\fb M$ be its minimal number of generators and $\frk_CM$ its free rank, the largest $a$ with $M\cong C^a\oplus N$. Restriction of scalars along Frobenius preserves the length of an $R$-module of finite length because $\kappa$ is perfect, and $\fm\cdot\Fe R=\Fe(\fm^{[q]}R)$; for modules of finite length over a localization $R_P$ it multiplies the length by the factor \eqref{eq:fielddeg}. Hence
\begin{equation}\label{eq:mufrk}
\mu_R(\Fe R)=h_q(R),\qquad \frk_R(\Fe R)\le q^d\le h_q(R)\quad\text{for a domain }R.
\end{equation}

\begin{lemma}\label{lem:freesummands}
For a finitely generated module $M$ over a local ring $(C,\fb)$ put
\[
V_C(M)=\{u\in M\mid\varphi(u)\in\fb\ \text{for all }\varphi\in\Hom_C(M,C)\}.
\]
Then $\dim_{C/\fb}M/V_C(M)=\frk_CM$, and every $C$-endomorphism of $M$ preserves $V_C(M)$.
\end{lemma}

\begin{proof}
Write $M=C^a\oplus N$ with $a$ maximal. A homomorphism $N\to C$ cannot take a unit value, since a surjection $N\to C$ would split and enlarge $a$. Hence $V_C(M)\supseteq\fb C^a\oplus N$, and the coordinate functions of $C^a$ give equality. If $\phi$ is an endomorphism and $\varphi\in\Hom_C(M,C)$, then $\varphi\circ\phi\in\Hom_C(M,C)$, so $\phi(V_C(M))\subseteq V_C(M)$.
\end{proof}

\subsection{Standard facts about Hilbert--Kunz functions}
Part (1) of the following lemma is due to Monsky \cite[Section~1]{Mon83}; see also \cite[Lemma~3.10]{Hun13}.

\begin{lemma}\label{lem:rank}
Let $(R,\fm)$ be a local domain of dimension $d$ and let $M,N$ be finitely generated torsion-free $R$-modules of the same rank.
\begin{enumerate}
\item[\textup{(1)}] For each $C>0$ there is a constant $c$ such that $\len(M/JM)-\len(N/JN)\le c\,n^{d-1}$ for every $n\ge1$ and every ideal $J\supseteq\fm^{Cn}$.
\item[\textup{(2)}] If $R$ is complete with perfect coefficient field, then $\mu(\Fe M)-\mu(\Fe N)=O(q^{d-1})$ and $\frk(\Fe M)-\frk(\Fe N)=O(q^{d-1})$.
\item[\textup{(3)}] If $R$ is complete, $A\subset R$ is a parameter ring with maximal ideal $\fn$, and $E=\rank_AR$, then $\len(R/\fn^nR)=E\binom{n+d-1}{d}+O(n^{d-1})$ and $\len(R/\fn^{[q]}R)=Eq^d+O(q^{d-1})$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Clearing denominators in an isomorphism $M\otimes\Frac R\cong N\otimes\Frac R$ gives an injection $M\to N$ whose cokernel $Y$ has dimension at most $d-1$. Then $\len(N/JN)\le\len(M/JM)+\len(Y/\fm^{Cn}Y)$, and the last term is $O(n^{d-1})$ by the theory of Hilbert--Samuel polynomials. Now exchange $M$ and $N$.

(2) We have $\mu(\Fe M)=\len(M/\fm^{[q]}M)$ and $\fm^{[q]}\supseteq\fm^{sq}$ for $s=\mu(\fm)$, so the first assertion is a case of (1). For the free rank, apply the exact functor $\Fe$ to $M\to N\to Y\to0$ and compose $\Fe M\to\Fe N$ with the projection onto a free summand $R^a$ of $\Fe N$ with $a=\frk(\Fe N)$. The cokernel of the composite is a quotient of $\Fe Y$, so modulo $\fm$ the composite has rank at least $a-\mu(\Fe Y)$. Choose that many coordinates of $R^a$ on which it is onto modulo $\fm$; by Nakayama's lemma it is onto, and a surjection onto a free module splits. Hence $\frk(\Fe M)\ge\frk(\Fe N)-\mu(\Fe Y)$, and $\mu(\Fe Y)=\len(Y/\fm^{[q]}Y)=O(q^{d-1})$. Exchange $M$ and $N$.

(3) Apply (1) over the domain $A$ to the torsion-free modules $R$ and $A^E$, with $J=\fn^n$ and with $J=\fn^{[q]}\supseteq\fn^{dq}$.
\end{proof}

\begin{proposition}\label{prop:limit}
Let $R$ be a complete local domain of dimension $d$ with perfect coefficient field. Then $h_q(R)=\eHK(R)\,q^d+O(q^{d-1})$, and for a finitely generated torsion-free $R$-module $M$ of rank $r$,
\[
\len(M/\fm^{[q]}M)=r\,\eHK(R)\,q^d+O(q^{d-1}).
\]
If $x_1,\dots,x_d$ generate a reduction of $\fm$ and $E$ is the degree of $R$ over $\kappa\ps{x_1,\dots,x_d}$, then $E=e(R)$ and $e(R)/d!\le\eHK(R)\le e(R)$.
\end{proposition}

\begin{proof}
The first statement is \cite[Theorem~1.8]{Mon83}; see also \cite[Theorem~3.12]{Hun13}. The statement about modules follows from it by Lemma~\ref{lem:rank}(1), applied to $M$ and $R^r$ with $J=\fm^{[q]}$ \cite[Corollary~3.15]{Hun13}. For the last sentence, $E=e(R)$ by Lemma~\ref{lem:rank}(3), because a reduction of $\fm$ has the same multiplicity as $\fm$; the two bounds are \cite[Lemma~3.1]{Hun13}.
\end{proof}

The next lemma goes back to Kunz \cite[Corollary~3.8]{Kun76}. We state it for each $q$, and for rings which need not be domains.

\begin{lemma}\label{lem:localization}
Let $R$ be a complete local ring with perfect coefficient field and $P$ a prime ideal. Then $h_q(R)\ge q^{\dim R/P}\,h_q(R_P)$ for every $q$. In particular, if $R$ is a domain of dimension $d$, then $\eHK(R)\ge\limsup_q h_q(R_P)/q^{\hgt P}$.
\end{lemma}

\begin{proof}
We have $h_q(R)=\mu_R(\Fe R)$, and localization does not increase the number of generators. Moreover $(\Fe R)_P=\Fe(R_P)$, and the number of generators of $\Fe(R_P)$ over $R_P$ is the dimension over $\kappa(P)$ of $\Fe(R_P/P^{[q]}R_P)$, which is $[\kappa(P):\kappa(P)^q]\,\len(R_P/P^{[q]}R_P)$. Now use \eqref{eq:fielddeg} for the domain $R/P$.
\end{proof}

\begin{proposition}[{\cite[Theorem~3.14]{Hun13}}]\label{prop:assoc}
Let $R$ be a complete, formally unmixed local ring of dimension $d$ with perfect coefficient field. Then
\[
\eHK(R)=\sum_{P\ \mathrm{minimal}}\len(R_P)\,\eHK(R/P),\qquad\eHK(R/P)\ge1.
\]
In particular, if $\eHK(R)<2$ then $R$ is a domain.
\end{proposition}

\begin{proof}
Every minimal prime $P$ of $R$ satisfies $\dim R/P=d$, so the formula is the one in \cite[Theorem~3.14]{Hun13}; see also \cite{WY00}. We have $h_q(R/P)\ge q^d$ by \eqref{eq:mufrk}. If $\eHK(R)<2$ there is just one minimal prime $P$, and $\len(R_P)=1$; as $R$ has no embedded primes, $R\to R_P$ is injective, and $R_P$ is a field.
\end{proof}

Finally we shall use the following consequence of the flatness of the Frobenius endomorphism of a regular ring \cite{Kun69}.

\begin{lemma}\label{lem:monotone}
Let $(T,\fn)$ be a regular local ring of characteristic $p$ and dimension $N$, and let $f_1,\dots,f_c\in\fn$. For every $\fn$-primary ideal $\fa$ and every power $b$ of $p$,
\[
b^N\,\len\bigl(T/(\fa,f_1,\dots,f_c)\bigr)=\len\bigl(T/(\fa^{[b]},f_1^b,\dots,f_c^b)\bigr)\le b^c\,\len\bigl(T/(\fa^{[b]},f_1,\dots,f_c)\bigr).
\]
In particular, for $R=T/(f_1,\dots,f_c)$ the sequence $h_q(R)/q^{N-c}$ is nondecreasing in $q$.
\end{lemma}

\begin{proof}
Base change along the $e$th power of the Frobenius endomorphism of $T$, where $b=p^e$, is exact \cite{Kun69}; it takes $T/J$ to $T/J^{[b]}$ for every ideal $J$, and it takes the residue field $T/\fn$ to $T/\fn^{[b]}$, which has length $b^N$. By induction on the length, $\len(T/J^{[b]})=b^N\len(T/J)$ for every $\fn$-primary ideal $J$. Applied to $J=(\fa,f_1,\dots,f_c)$ this is the equality. For the inequality, filter $T/(\fa^{[b]},f_1^b,\dots,f_c^b)$ successively by the powers of $f_1,\dots,f_c$: there are $b^c$ layers, generated by the monomials $f_1^{i_1}\cdots f_c^{i_c}$ with $0\le i_j<b$, and each layer is a homomorphic image of $T/(\fa^{[b]},f_1,\dots,f_c)$. Taking $\fa=\fn^{[q]}$ gives $b^Nh_q(R)\le b^ch_{bq}(R)$.
\end{proof}

\section{Jordan types and the hypersurfaces of type \texorpdfstring{$A_1$}{A1} and \texorpdfstring{$A_2$}{A2}}\label{sec:hyp}

In this section we collect what can be said about $\Rpd$ and $\Spd$ by elementary means, uniformly in the characteristic. Closely related statements can be found in \cite{HM93,ES05,CR25}.

\subsection{The Jordan type of an equation}
Fix a field $\kappa$ of characteristic $p$ and a power $q$ of $p$, and put
\[
W_q=\kappa[X_1,\dots,X_N]/(X_1^q,\dots,X_N^q),\qquad\dim_\kappa W_q=q^N.
\]
For a power series $f$ without constant term, multiplication by $f$ is a nilpotent endomorphism of $W_q$ with $f^q=0$, and
\begin{equation}\label{eq:blocks}
h_q\bigl(\kappa\ps{X}/(f)\bigr)=\dim W_q/fW_q=\text{the number of Jordan blocks of $f$ on $W_q$.}
\end{equation}
All blocks have size at most $q$. Since the numbers in \eqref{eq:jordan} are ranks of matrices, the Jordan type of $f$ on $W_q$ does not change when the field $\kappa$ is extended. We write $h_q(f)$ and $\eHK(f)$ for $h_q(\kappa\ps{X}/(f))$ and $\eHK(\kappa\ps{X}/(f))$. For the two hypersurfaces of the introduction we abbreviate
\[
\alpha_{p,d}=\eHK(\Rpd),\qquad\beta_{p,d}=\eHK(\Spd);
\]
by the preceding remark these numbers depend only on $p$ and $d$. For $d=1$ we obtain the node $R_{p,1}=\kappa\ps{X_0,X_1}/(X_0X_1)$, with $h_q(R_{p,1})=2q-1$.

\begin{lemma}\label{lem:twoops}
\begin{enumerate}
\item[\textup{(1)}] For integers $m,N\ge1$, multiplication by $Z^m$ on $\kappa[Z]/(Z^N)$ has $\min(m,N)$ Jordan blocks, of sizes $\lceil(N-i)/m\rceil$ for $0\le i<\min(m,N)$.
\item[\textup{(2)}] On $\kappa[U,V]/(U^q,V^q)$ multiplication by $UV$ has one Jordan block of size $q$ and two blocks of each of the sizes $1,2,\dots,q-1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The monomials $Z^j$ with $j\equiv i$ modulo $m$ form the Jordan chain starting at $Z^i$. (2) The monomials $U^aV^b$ with a fixed difference $a-b=c$ form one chain, of length $q-|c|$, for $-q<c<q$.
\end{proof}

If $F$ is a power series in variables $X$ and $G$ a power series in disjoint variables $Y$, then $F+G$ acts on $W_q(X)\otimes W_q(Y)$ as $T\otimes1+1\otimes S$, where $T$ and $S$ are the multiplications by $F$ and by $G$.

\begin{lemma}\label{lem:tensor}
Let $T$ and $S$ be nilpotent endomorphisms of finite-dimensional vector spaces $W$ and $W'$. Then
\[
\dim\coker(T\otimes1+1\otimes S)=\sum_{i,j}m_i(T)\,m_j(S)\,\min(i,j).
\]
More precisely, a Jordan block of size $j$ of $S$ contributes $\dim W/T^jW$.
\end{lemma}

\begin{proof}
Decompose both spaces into Jordan blocks. A pair of blocks of sizes $i$ and $j$ contributes the cokernel of $T+S$ on $\kappa[T,S]/(T^i,S^j)$, which is $\kappa[T,S]/(T^i,S^j,T+S)\cong\kappa[T]/(T^{\min(i,j)})$. For the second statement eliminate $S=-T$ in $W[S]/(S^j,T+S)=W/T^jW$.
\end{proof}

\begin{proposition}\label{prop:susp}
Let $F$ be a power series in $X_1,\dots,X_n$ without constant term, and let $m_j$ be the number of Jordan blocks of size $j$ of $F$ on $W_q$.
\begin{enumerate}
\item[\textup{(1)}] $h_q\bigl(\kappa\ps{X,U,V}/(F+UV)\bigr)=\sum_jm_j\,(2qj-j^2)=q^{n+1}+\sum_jm_j\,j(q-j)$.
\item[\textup{(2)}] For $m\ge1$, $h_q\bigl(\kappa\ps{X,Z}/(F+Z^m)\bigr)=\sum_{i=0}^{\min(m,q)-1}\dim W_q/F^{\lceil(q-i)/m\rceil}W_q$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) By Lemmas~\ref{lem:tensor} and~\ref{lem:twoops}(2) and by \eqref{eq:jordan}, a block of size $j\le q$ of $F$ contributes
\[
\min(j,q)+2\sum_{i=1}^{q-1}\min(j,i)=j+2\Bigl(\frac{j(j-1)}2+j(q-j)\Bigr)=2qj-j^2,
\]
and the second form follows from $\sum_jj\,m_j=q^n$. (2) Lemma~\ref{lem:tensor} and Lemma~\ref{lem:twoops}(1) with $N=q$.
\end{proof}

\begin{example}\label{ex:surfaces}
For $n=1$ and $F=Z^m$ write $q=am+r$ with $0\le r<m$. By Lemma~\ref{lem:twoops}(1) there are $r$ blocks of size $a+1$ and $m-r$ blocks of size $a$, and $r(a+1)^2+(m-r)a^2=(q^2+r(m-r))/m$. So Proposition~\ref{prop:susp}(1) gives, in every characteristic,
\begin{equation}\label{eq:An}
h_q\bigl(UV+Z^m\bigr)=\Bigl(2-\frac1m\Bigr)q^2-\frac{r(m-r)}m,\qquad\eHK\bigl(UV+Z^m\bigr)=2-\frac1m.
\end{equation}
For $m=2$ and $m=3$ this gives $\alpha_{p,2}=\frac32$ and $\beta_{p,2}=\frac53$. For $F=XY$, with the Jordan type of Lemma~\ref{lem:twoops}(2), the same proposition gives $h_q(UV+XY)=q^2+2\sum_{j=1}^{q-1}(2qj-j^2)=\frac13(4q^3-q)$, so that $\alpha_{p,3}=\frac43$.
\end{example}

\subsection{Equations of order two}
For an equation of multiplicity two the number of Jordan blocks of size less than $q$ is determined by the colength.

\begin{lemma}\label{lem:smallblocks}
Let $f$ be a polynomial in $n+1$ variables without constant or linear term which is monic of degree two in one of the variables. If $h$ denotes the number of Jordan blocks of $f$ on $W_q$, then exactly $2q^n-h$ of them have size $q$ and exactly $2(h-q^n)$ have size less than $q$.
\end{lemma}

\begin{proof}
Call the distinguished variable $y$, let $B$ be the truncated polynomial ring on the other $n$ variables, and let $\Lambda=\kappa[T]/(T^q)$ act on $B[y]$-modules through $T\mapsto f$. Since the coefficients of $f$ in $y$ other than the leading one lie in the maximal ideal of $B$, their $q$th powers vanish and $f^q=y^{2q}$ in $B[y]$. So $M=B[y]/(y^{2q})=B[y]/(f^q)$, and division by the monic polynomial $f(y)-T$ shows that $M$ is free over $\Lambda$ of rank $2q^n$. The module $M/y^qM$ is $W_q$, and there is an exact sequence of $\Lambda$-modules
\[
0\longrightarrow W_q\xrightarrow{\ \cdot y^q\ }M\longrightarrow W_q\longrightarrow0.
\]
Let $b$ be the number of blocks of size $q$ of $f$ on $W_q$. The kernel of a minimal free cover $\Lambda^h\to W_q$ needs $h-b$ generators, one for each block of size less than $q$. The kernel of the cover $M\to W_q$ by $2q^n$ generators is isomorphic to that kernel plus $\Lambda^{2q^n-h}$. But it is $W_q$, which needs $h$ generators. Hence $h=(h-b)+(2q^n-h)$, that is, $b=2q^n-h$ and $h-b=2(h-q^n)$.
\end{proof}

\begin{proposition}\label{prop:halving}
For $d\ge2$ and every $q$,
\[
\frac{h_q(R_{p,d+2})}{q^{d+2}}-1\le\frac12\Bigl(\frac{h_q(\Rpd)}{q^d}-1\Bigr),\qquad
\frac{h_q(S_{p,d+2})}{q^{d+2}}-1\le\frac12\Bigl(\frac{h_q(\Spd)}{q^d}-1\Bigr),
\]
and $h_q(\Spd)\le q\,h_q(R_{p,d-1})$, $h_q(\Rpd)\le q\,h_q(R_{p,d-1})$. Consequently
\begin{equation}\label{eq:halv}
\alpha_{p,d+2}-1\le\tfrac12(\alpha_{p,d}-1),\qquad\beta_{p,d+2}-1\le\tfrac12(\beta_{p,d}-1),\qquad\beta_{p,d}\le\alpha_{p,d-1},\qquad\alpha_{p,d}\le\alpha_{p,d-1},
\end{equation}
and, with the numbers $b_d$ of \eqref{eq:bd},
\begin{equation}\label{eq:bdbound}
\alpha_{p,d}-1\le b_{d+1},\qquad\beta_{p,d}-1\le b_d.
\end{equation}
\end{proposition}

\begin{proof}
Let $f$ be the equation of $\Rpd$ or of $\Spd$, a polynomial in $d+1$ variables, and let $h$ be the number of its Jordan blocks on $W_q$. As $d\ge2$, the equation contains a hyperbolic pair $UV$. The linear substitution $V\mapsto V+U$ preserves the ideal generated by the $q$th powers of the variables and makes $f$ monic of degree two in $U$, so by Lemma~\ref{lem:smallblocks} with $n=d$ exactly $2(h-q^d)$ blocks of $f$ have size less than $q$. The hypersurface of dimension $d+2$ is defined by $f+U'V'$ with a new hyperbolic pair. By Proposition~\ref{prop:susp}(1) its colength minus $q^{d+2}$ is
\[
\sum_jm_j\,j(q-j)\le\frac{q^2}4\sum_{j<q}m_j=\frac{q^2}4\cdot2\,(h-q^d).
\]
Dividing by $q^{d+2}$ gives the first two inequalities. For the third, filter $\Spd/\fm^{[q]}$ by the powers of $Z$: there are at most $q$ layers, each is a quotient of the first, and the first is $\kappa[X]/(X_1^q,\dots,X_d^q,Q_d)=R_{p,d-1}/\fm^{[q]}$. For the fourth we do the same with a linear form $y$ of $\Rpd$ such that $\Rpd/(y)\cong R_{p,d-1}$: if $d+1$ is odd, then $Q_{d+1}=Q_d+W^2$ and we take $y=W$; if $d+1$ is even, then $Q_{d+1}=Q_{d-1}+UV$, and we take $y=U-V$, modulo which $Q_{d+1}$ becomes $Q_{d-1}+U^2=Q_d$.

Passing to the limit gives \eqref{eq:halv}. Finally, by Example~\ref{ex:surfaces},
\[
\beta_{p,2}-1=\tfrac23=b_2,\qquad\beta_{p,3}-1\le\alpha_{p,2}-1=\tfrac12=b_3,\qquad\alpha_{p,3}-1=\tfrac13=b_4,
\]
and $b_{d+2}=\frac12b_d$; so \eqref{eq:halv} propagates both bounds of \eqref{eq:bdbound} to all $d\ge2$.
\end{proof}

\subsection{A concave function}\label{ss:concave}
Let $n\ge1$, $F=Q_n$ and $W_q=\kappa[X_1,\dots,X_n]/(X_1^q,\dots,X_n^q)$, and let $m_j$ be the number of Jordan blocks of size $j$ of $F$ on $W_q$. Define the polygon $P_q$ on $[0,1]$ by linear interpolation of the values $P_q(i/q)=q^{-n}\dim_\kappa W_q/F^iW_q$, $0\le i\le q$. By \eqref{eq:jordan},
\begin{equation}\label{eq:polygon}
P_q(t)=q^{-n}\sum_jm_j\,\min(qt,j)\qquad(0\le t\le1).
\end{equation}
All sizes are at most $q$ and $\sum_jj\,m_j=q^n$. Hence $P_q$ is concave, $P_q(0)=0$ and $P_q(1)=1$, and the second difference of $P_q$ at an interior grid point counts blocks:
\begin{equation}\label{eq:seconddiff}
2P_q\bigl(\tfrac iq\bigr)-P_q\bigl(\tfrac{i-1}q\bigr)-P_q\bigl(\tfrac{i+1}q\bigr)=q^{-n}\,m_i\qquad(0<i<q).
\end{equation}

\begin{lemma}\label{lem:grid}
If $q_0$ divides $q$, then $P_q(i/q_0)=P_{q_0}(i/q_0)$ for $0\le i\le q_0$. Consequently $P_q\ge P_{q_0}$ on $[0,1]$, the polygons increase to a concave function $P=P^{(n)}$ with $P(i/q_0)=P_{q_0}(i/q_0)$ for every $q_0$, and $P(0)=0$, $P(1)=1$.
\end{lemma}

\begin{proof}
Let $q=bq_0$. Raising the generators of the ideal $(X_1^{q_0},\dots,X_n^{q_0},F^i)$ of the polynomial ring to the $b$th power gives the ideal $(X_1^q,\dots,X_n^q,F^{bi})$ and multiplies the colength by $b^n$ (Lemma~\ref{lem:monotone}). This is the first statement. A concave function lies above the polygon through its values on any grid, so $P_q\ge P_{q_0}$; as $0\le P_q\le1$, the limit along $q=p^e$ exists and is concave.
\end{proof}

\begin{proposition}\label{prop:slopes}
Let $F=Q_d$ and $P=P^{(d)}$. For every $m\ge1$ and every $q\ge m$,
\[
h_q\bigl(\kappa\ps{X,Z}/(F+Z^m)\bigr)=q^d\cdot m\,P_q(1/m),\qquad\text{so}\qquad\eHK\bigl(\kappa\ps{X,Z}/(F+Z^m)\bigr)=m\,P(1/m).
\]
In particular $\beta_{p,d}=3P(\frac13)$.
\end{proposition}

\begin{proof}
Write $q=am+r$ with $0\le r<m$. By Proposition~\ref{prop:susp}(2) the colength is the sum over $i=0,\dots,m-1$ of $\dim W_q/F^{\lceil(q-i)/m\rceil}W_q$, and the exponent is $a+1$ for $i<r$ and $a$ for $i\ge r$. Hence the normalized colength is
\[
r\,P_q\bigl(\tfrac{a+1}q\bigr)+(m-r)\,P_q\bigl(\tfrac aq\bigr)=m\,P_q\bigl(\tfrac1m\bigr),
\]
because $P_q$ is linear on $[a/q,(a+1)/q]$ and $1/m$ divides this interval in the ratio $r:(m-r)$. Now let $q\to\infty$.
\end{proof}

Thus the Hilbert--Kunz multiplicities of the hypersurfaces $Q_d+Z^m=0$, $m\ge2$, are the slopes
\begin{equation}\label{eq:Hm}
H_m=H_m(p,d):=m\,P^{(d)}(1/m)
\end{equation}
of the chords from the origin of one concave function. They do not decrease with $m$, because $P(t)/t$ is nonincreasing for a concave function with $P(0)=0$. For $d=2$, where $P(t)=2t-t^2$, this is \eqref{eq:An}.

\begin{proposition}\label{prop:compared}
For every prime $p$ and every $d\ge2$,
\[
\eHK(\Rpd)\le\eHK(\Spd)\le\eHK(R_{p,d-1}).
\]
More precisely:
\begin{enumerate}
\item[\textup{(1)}] if $p$ is odd or $d$ is even, then $\eHK(\Rpd)=2P^{(d)}(\frac12)$ and $\eHK(\Spd)=3P^{(d)}(\frac13)$;
\item[\textup{(2)}] if $p=2$ and $d$ is odd, then $h_q(S_{2,d})=q\,h_q(R_{2,d-1})$ for every $q\ge2$, and so $\eHK(S_{2,d})=\eHK(R_{2,d-1})$.
\end{enumerate}
\end{proposition}

\begin{proof}
The second inequality is part of \eqref{eq:halv}.

(1) The form $Q_d+Z^2$ is equivalent to $Q_{d+1}$: for even $d$ this is the definition, and for odd $d$ and odd $p$ the two squares $W^2+Z^2$ split as a hyperbolic pair over an algebraically closed field. So Proposition~\ref{prop:slopes} with $m=2$ and $m=3$ gives the two formulas, and $P(\frac13)\ge\frac23P(\frac12)$ because $P$ is concave with $P(0)=0$.

(2) Let $p=2$ and $d=2s+1$, and write $Q_d=Q_{2s}+W^2$, where $Q_{2s}$ involves the variables $X=(X_1,\dots,X_{2s})$. Thus
\[
S_{2,d}=\kappa\ps{X,W,Z}/(Q_{2s}+W^2+Z^3),\qquad R_{2,d-1}=\kappa\ps{X,W}/(Q_{2s}+W^2).
\]
The first ring is free over $\kappa\ps{X,Z}$ with basis $1,W$, and the second is free over $\kappa\ps{X}$ with the same basis. Let $q\ge2$ be a power of two. In $S_{2,d}$ we have $W^q=(Q_{2s}+Z^3)^{q/2}=Q_{2s}^{q/2}+Z^{3q/2}\in Q_{2s}^{q/2}+(Z^q)$, because $q/2$ is a power of the characteristic. Hence $\fm^{[q]}S_{2,d}=(X_1^q,\dots,X_{2s}^q,Z^q,Q_{2s}^{q/2})S_{2,d}$ is extended from $\kappa\ps{X,Z}$, and
\[
h_q(S_{2,d})=2\,\len\Bigl(\frac{\kappa\ps{X,Z}}{(X_1^q,\dots,X_{2s}^q,Z^q,Q_{2s}^{q/2})}\Bigr)=2q\,\len\Bigl(\frac{\kappa\ps{X}}{(X_1^q,\dots,X_{2s}^q,Q_{2s}^{q/2})}\Bigr).
\]
The same computation in $R_{2,d-1}$, without the variable $Z$, shows that $h_q(R_{2,d-1})$ is twice the last length. This proves (2), and then $\eHK(R_{2,d})\le\eHK(R_{2,d-1})=\eHK(S_{2,d})$ by \eqref{eq:halv}.
\end{proof}

The first inequality of Proposition~\ref{prop:compared} is strict \cite[Theorem~A]{CR25}; see Corollary~\ref{cor:separation}.

\subsection{An exponent which is a power of the characteristic}
A term $Z^{p^\nu}$ can be eliminated, in every characteristic and for an arbitrary equation in the remaining variables.

\begin{proposition}\label{prop:ppower}
Let $\kappa$ be a field of characteristic $p>0$, let $g\in\kappa\ps{X_1,\dots,X_d}$ be a nonzero power series without constant term, $d\ge1$, let $q_0=p^\nu$ with $\nu\ge1$, and put
\[
U=\kappa\ps{X_1,\dots,X_d}/(g),\qquad T=\kappa\ps{X_1,\dots,X_d,Z}/(g+Z^{q_0}).
\]
Then $h_q(T)=h_{q_0}(U)\,q_0^{\,1-d}\,q^d$ for every power $q\ge q_0$ of $p$, and hence $\eHK(T)=h_{q_0}(U)/q_0^{\,d-1}$.
\end{proposition}

\begin{proof}
The ring $T$ is free over $\kappa\ps{X}$ with basis $1,Z,\dots,Z^{q_0-1}$, and for $q\ge q_0$ we have $Z^q=(-g)^{q/q_0}$ in $T$. So $\fm_T^{[q]}=(X_1^q,\dots,X_d^q,g^{q/q_0})T$ is extended from $\kappa\ps{X}$, and
\[
h_q(T)=q_0\,\len\Bigl(\frac{\kappa\ps{X}}{(X_1^q,\dots,X_d^q,g^{q/q_0})}\Bigr)=q_0\Bigl(\frac q{q_0}\Bigr)^d\len\Bigl(\frac{\kappa\ps{X}}{(X_1^{q_0},\dots,X_d^{q_0},g)}\Bigr)=q_0\Bigl(\frac q{q_0}\Bigr)^dh_{q_0}(U),
\]
the second equality by Lemma~\ref{lem:monotone}.
\end{proof}

\begin{example}\label{ex:char3}
Let $p=3$. For $d\ge2$ let $s$ be the number of Jordan blocks of $Q_d$ on $W_3=\kappa[X_1,\dots,X_d]/(X_i^3)$, and $m_1,m_2,m_3$ the numbers of blocks of sizes $1,2,3$. As in the proof of Proposition~\ref{prop:halving}, Lemma~\ref{lem:smallblocks} gives $m_3=2\cdot3^{d-1}-s$ and $m_1+m_2=2(s-3^{d-1})$, and $m_1+2m_2+3m_3=3^d$ then forces $m_1=m_2=s-3^{d-1}$. By Proposition~\ref{prop:susp}(1) the number of blocks of $Q_{d+2}$ is $5m_1+8m_2+9m_3=4s+5\cdot3^{d-1}$. Starting from $s=5$ for $d=2$ and $s=13$ for $d=3$ we find
\[
s=h_3(R_{3,d-1})=3^{d-1}+2^{d-1},\qquad m_1=m_2=2^{d-1},\qquad m_3=3^{d-1}-2^{d-1}.
\]
Proposition~\ref{prop:ppower}, applied to $S_{3,d}$ with $q_0=3$ and $U=R_{3,d-1}$, therefore gives
\begin{equation}\label{eq:beta3}
\beta_{3,d}=1+\bigl(\tfrac23\bigr)^{d-1},\qquad h_q(S_{3,d})=\beta_{3,d}\,q^d\quad\text{for all }q\ge3.
\end{equation}
The Hilbert--Kunz functions of both hypersurfaces in characteristic three were determined in \cite[Section~3]{CR25}; for the quadrics see Example~\ref{ex:quadrics35}.
\end{example}

\begin{example}\label{ex:char2}
Let $p=2$ and let $d=2m$ be even. Then $Q_{d+1}=Q_d+W^2$, so Proposition~\ref{prop:ppower} applies to $R_{2,d}$ with $q_0=2$ and $U=R_{2,d-1}$. The number $s_m=h_2(R_{2,2m-1})$ of Jordan blocks of $Q_{2m}$ on $\kappa[X_1,\dots,X_{2m}]/(X_i^2)$ is found as in Example~\ref{ex:char3}: by Lemma~\ref{lem:smallblocks}, $4^m-s_m$ of the blocks have size two and $2s_m-4^m$ have size one, and Proposition~\ref{prop:susp}(1) gives $s_{m+1}=4(4^m-s_m)+3(2s_m-4^m)=2s_m+4^m$. With $s_1=3$ this yields $s_m=2^{m-1}(2^m+1)$, and therefore
\begin{equation}\label{eq:alpha2}
\alpha_{2,2m}=1+2^{-m},\qquad h_q(R_{2,2m})=(1+2^{-m})\,q^{2m}\quad(q\ge2).
\end{equation}
The Hilbert--Kunz functions of both hypersurfaces in characteristic two, for every $d$, are given in \cite[Section~3]{CR25}.
\end{example}

Table~\ref{tab:values} lists the two multiplicities in small dimensions; none of the proofs uses it. For odd $p$ the entries are the values given by Theorem~\ref{thm:HKtwo} below, and for $p=2$ they are taken from \eqref{eq:alpha2}, Proposition~\ref{prop:compared}(2) and \cite{CR25}. In dimension eight the difference $\beta_{p,d}-\alpha_{p,d}$ is $0.0020$ for $p=2$, $0.0190$ for $p=3$, and about $0.011$ for $p\ge5$.

\begin{table}[ht]
\centering
\small
\begin{tabular}{c|cccc|c|cccc|c}
 & \multicolumn{4}{c|}{$\alpha_{p,d}-1$} & & \multicolumn{4}{c|}{$\beta_{p,d}-1$} & \\
$d$ & $p=2$ & $3$ & $5$ & $7$ & $c_d$ & $p=2$ & $3$ & $5$ & $7$ & $b_d$\\
\midrule
2 & .50000 & .50000 & .50000 & .50000 & .50000 & .66667 & .66667 & .66667 & .66667 & .66667\\
3 & .33333 & .33333 & .33333 & .33333 & .33333 & .50000 & .44444 & .42623 & .42604 & .50000\\
4 & .25000 & .21053 & .20915 & .20875 & .20833 & .28571 & .29630 & .27362 & .27250 & .33333\\
5 & .14286 & .13793 & .13506 & .13423 & .13333 & .25000 & .19753 & .17605 & .17435 & .25000\\
6 & .12500 & .09040 & .08680 & .08579 & .08472 & .13333 & .13169 & .11348 & .11169 & .16667\\
7 & .06667 & .05970 & .05604 & .05502 & .05397 & .12500 & .08779 & .07326 & .07160 & .12500\\
8 & .06250 & .03953 & .03618 & .03528 & .03435 & .06452 & .05853 & .04733 & .04593 & .08333\\
9 & .03226 & .02624 & .02339 & .02264 & .02187 & .06250 & .03902 & .03060 & .02947 & .06250\\
\end{tabular}
\caption{The numbers $\alpha_{p,d}-1=\eHK(\Rpd)-1$ and $\beta_{p,d}-1=\eHK(\Spd)-1$, rounded to five places, the coefficient $c_d$ of Conjecture~\ref{conj:WY}, and the bound $b_d$ of \eqref{eq:bd}.}\label{tab:values}
\end{table}

\section{Reduction to complete normal domains}\label{sec:reduction}

In this section we show that Theorem~\ref{thm:main} follows from the case of complete normal local domains with algebraically closed residue field. The reduction follows the pattern of \cite[Section~2.1]{CSA24}; the point which requires an argument is that the normalization of a ring which is not a hypersurface may be a hypersurface.

For a local ring $R$ of characteristic $p$ with a chosen coefficient field $\kappa\subset\widehat R$, write $\widehat R=\kappa\ps{X}/I$ and put $R^{\mathrm{geom}}=\ol\kappa\ps{X}/I\,\ol\kappa\ps{X}$, where $\ol\kappa$ is an algebraic closure of $\kappa$. The following reduction was first observed by Kunz \cite[Section~3]{Kun69}.

\begin{proposition}\label{prop:geom}
Let $(R,\fm)$ be a formally unmixed local ring of characteristic $p$. Then $R^{\mathrm{geom}}$ is a complete local ring with residue field $\ol\kappa$, formally unmixed, of the same dimension and embedding dimension as $R$, and $h_q(R^{\mathrm{geom}})=h_q(R)$ for all $q$. Moreover $I$ and $I\,\ol\kappa\ps{X}$ have the same minimal number of generators. In particular $R$ is regular if and only if $R^{\mathrm{geom}}$ is, and $R$ is a hypersurface if and only if $R^{\mathrm{geom}}$ is.
\end{proposition}

\begin{proof}
Completion changes none of the quotients $R/\fm^{[q]}$. The homomorphism $\kappa\ps{X}\to\ol\kappa\ps{X}$ is a flat local homomorphism of regular local rings which carries the maximal ideal onto the maximal ideal; so it is faithfully flat, and $M\otimes_{\kappa\ps{X}}\ol\kappa\ps{X}=M\otimes_\kappa\ol\kappa$ for a module $M$ of finite length. Applied to $\widehat R/\fm^{[q]}$, to $\fm/\fm^2$ and to $I/(X)I$, this gives the equality of the functions $h_q$, of the embedding dimensions, and of the numbers of generators of $I$ and $I\,\ol\kappa\ps{X}$. Finally, $\widehat R$ is a finitely generated torsion-free module over a parameter ring $A=\kappa\ps{x}$, because every associated prime of $\widehat R$ has dimension $d$. The ring $R^{\mathrm{geom}}$ is a finitely generated module over $\ol\kappa\ps{x}$ and is isomorphic to $\widehat R\otimes_A\ol\kappa\ps{x}$, since the two agree modulo every power of the ideal $(x)$. By the flatness of $\kappa\ps{x}\to\ol\kappa\ps{x}$ it is torsion-free over $\ol\kappa\ps{x}$, and all its associated primes have dimension $d$. For the last statement take $X=X_1,\dots,X_n$ with $n=\edim R$.
\end{proof}

Let now $R$ be a complete local domain with algebraically closed coefficient field $\kappa$. Its normalization $T$ is a finitely generated $R$-module, is local because $R$ is complete, and has residue field $\kappa$. Let $\fn$ be its maximal ideal. By Lemma~\ref{lem:rank}(1), applied to the torsion-free $R$-modules $T$ and $R$ of rank one with $J=\fm^{[q]}$,
\begin{equation}\label{eq:normalization}
\eHK(R)=\lim_{q\to\infty}\frac{\len_T\bigl(T/(\fm T)^{[q]}\bigr)}{q^d}\ \ge\ \eHK(T),
\end{equation}
the inequality because $\fm T\subseteq\fn$. If $T\ne R$ then $\fm T\subsetneq\fn$, since otherwise $T=R+\fm T$ and Nakayama's lemma would give $T=R$.

\begin{lemma}\label{lem:missing}
Let $T$ be a complete regular local ring or a complete singular hypersurface, of dimension $d\ge1$, with algebraically closed coefficient field of characteristic $p$ and maximal ideal $\fn$. For every $\fn$-primary ideal $I\subsetneq\fn$ and every $q$,
\[
\len_T\bigl(T/I^{[q]}\bigr)\ \ge\ 2q^d.
\]
\end{lemma}

\begin{proof}
If $T$ is regular, the length is $q^d\,\len(T/I)\ge2q^d$ by Lemma~\ref{lem:monotone}. Let $T=\kappa\ps{X_0,\dots,X_d}/(F)$ with $m=\ord F\ge2$. The image of $I$ in $\fn/\fn^2$ is a proper subspace; enlarge it to a hyperplane and let $J$ be the ideal generated by $\fn^2$ and independent linear forms $L_1,\dots,L_d$ spanning that hyperplane. Then $I\subseteq J$, and it suffices to treat $J$.

Suppose first that the initial form of $F$ does not vanish on the line $L_1=\dots=L_d=0$. Complete the $L_i$ to linear coordinates by a form $v$. Then $T/(L_1,\dots,L_d)=\kappa\ps{v}/(v^m)$, so $T$ is generated over the parameter ring $\kappa\ps{L_1,\dots,L_d}$ by $1,v,\dots,v^{m-1}$; as $T$ is Cohen--Macaulay, it is free on them. Put $Q=(L_1,\dots,L_d)T$. Then $J=Q+(v^2)$ and $v^m\in Q$. On the space $T/Q^{[q]}$, of dimension $mq^d$, multiplication by $v^q$ is nilpotent with Jordan blocks of sizes $j\le m$, since $v^{qm}\in Q^{[q]}$. By \eqref{eq:jordan}, passing to the quotient by $v^{2q}$ retains $\min(2,j)\ge2j/m$ from each block, so $\len(T/J^{[q]})\ge(2/m)\cdot mq^d$.

For an arbitrary hyperplane, interpolate linearly between an ordered basis $(L_i)$ of its forms and a basis for which the preceding condition holds. The condition is the nonvanishing of a polynomial in the parameter $s$ of the interpolation, so it holds for all but finitely many $s$. Now $T/J^{[q]}$ is the cokernel of the map $(T/(\fn^2)^{[q]})^d\to T/(\fn^2)^{[q]}$ given by the $q$th powers of the forms, a matrix with entries polynomial in $s$; its cokernel at $s=0$ is at least as large as at a general $s$.
\end{proof}

\begin{corollary}\label{cor:normalization}
Let $R$ be a complete local domain with algebraically closed coefficient field whose normalization $T$ is regular or a hypersurface. If $R\ne T$ then $\eHK(R)\ge2$.
\end{corollary}

\begin{proof}
Lemma~\ref{lem:missing} for $I=\fm T$ and \eqref{eq:normalization}.
\end{proof}

\begin{proposition}\label{prop:reduction}
Let $(R,\fm,\kappa)$ be a formally unmixed Noetherian local ring of characteristic $p>0$ and dimension $d\ge1$ which is not a hypersurface. Then either $\eHK(R)\ge2$, or there is a complete normal local domain $T$ of characteristic $p$ and dimension $d$, with algebraically closed residue field, which is not a hypersurface and satisfies $\eHK(T)\le\eHK(R)$.
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:geom} the ring $R^{\mathrm{geom}}$ is complete and formally unmixed, with algebraically closed residue field, it is not a hypersurface, and $\eHK(R^{\mathrm{geom}})=\eHK(R)$. Suppose that $\eHK(R)<2$. Then $R^{\mathrm{geom}}$ is a domain by Proposition~\ref{prop:assoc}. Let $T$ be its normalization, a complete normal local domain of dimension $d$ with the same residue field; by \eqref{eq:normalization}, $\eHK(T)\le\eHK(R)$. If $T=R^{\mathrm{geom}}$, then $T$ is not a hypersurface. If $T\ne R^{\mathrm{geom}}$, then $T$ is neither regular nor a hypersurface, since otherwise Corollary~\ref{cor:normalization} would give $\eHK(R)\ge2$.
\end{proof}

\begin{example}\label{ex:nonnormal}
The ring $R=\kappa\ps{x,xy,y^2,y^3}$ has dimension two and embedding dimension four, so it is not a hypersurface. Its normalization $T=\kappa\ps{x,y}$ is regular, $\fm T=(x,y^2)$, and \eqref{eq:normalization} gives $\eHK(R)=\lim\len(T/(x^q,y^{2q}))/q^2=2$. Thus normalization can turn a ring which is not a hypersurface into a regular ring, but only at the price stated in Corollary~\ref{cor:normalization}; on the quadric cone $T=\kappa\ps{a,b,c}/(ac-b^2)$ the ideal $J=(a,c)+\fn^2$ has $\len(T/J^{[q]})=2q^2$, so the lemma is sharp.
\end{example}

\section{Growth in a box of parameters}\label{sec:box}

Throughout Sections~\ref{sec:box} and~\ref{sec:small}, $R$ is a complete local domain of dimension $d$ with algebraically closed coefficient field $\kappa$ of characteristic $p$. In this section we prove Theorem~\ref{thm:boxintro}, and a variant for boxes with two short sides whose parameters are prescribed, which is used in Section~\ref{sec:roots}.

\subsection{Jordan blocks of size \texorpdfstring{$q$}{q}}
Let $T$ be an endomorphism of a finite-dimensional vector space $W$ with $T^q=0$. The dimension of $T^{q-1}W$ is the number of Jordan blocks of size $q$, and each of them contributes one to $\dim T^aW/T^{a+1}W$ for every $0\le a<q$. The following lemma finds blocks of size $q$ from information at primes other than the maximal ideal.

\begin{lemma}\label{lem:fullblocks}
Let $(C,\fb)$ be a local ring of characteristic $p$, $M$ a finitely generated $C$-module, and $T$ a $C$-endomorphism of $M$ with $T^q=x\cdot\mathrm{id}$ for some $x\in\fb$. Put $\ol M=M/\fb M$ and $n=\dim_{C/\fb}T^{q-1}\ol M$.
\begin{enumerate}
\item[\textup{(1)}] For $0\le a<q$, $\dim\bigl(T^a\ol M/T^{a+1}\ol M\bigr)\ge n$.
\item[\textup{(2)}] There are $m_1,\dots,m_n\in M$ with the following property. Let $P$ be a prime of $C$ and $v$ a valuation of $\kappa(P)$ such that $0<v(x)<\infty$ and $v(b)\ge v(x)$ for all $b\in\fb$. Then $m_1,\dots,m_n$ generate $M_P$ as a module over $C_P[\tau]/(\tau^q-x)$, where $\tau$ acts as $T$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Since $T^q=0$ on $\ol M$, the map $T^{q-1-a}$ sends $T^a\ol M$ onto $T^{q-1}\ol M$ and kills $T^{a+1}\ol M$.

(2) Choose $m_1,\dots,m_n\in M$ whose images under $T^{q-1}$ span $T^{q-1}\ol M$, and let $Y$ be the quotient of $M$ by the submodule generated by the $m_i$ over $\Lambda=C[\tau]/(\tau^q-x)$. Then $T^{q-1}Y\subseteq\fb Y$. Writing the images under $T^{q-1}$ of generators $y_1,\dots,y_l$ of $Y$ as combinations of the $y_i$ with coefficients in $\fb$, the determinant trick gives an element
\[
\Theta=T^{(q-1)l}+\sum_{j=1}^lc_j\,T^{(q-1)(l-j)},\qquad c_j\in\fb^j,
\]
which annihilates $Y$. Let $\kappa'$ be a residue field of the finite $C_P$-algebra $\Lambda_P$. It is generated over $\kappa(P)$ by an element $\theta$ with $\theta^q=x$, the image of $\tau$; so $a^q\in\kappa(P)$ for every $a\in\kappa'$, and $v'(a)=v(a^q)/q$ extends $v$ to $\kappa'$. We have $v'(\theta)=v(x)/q$, hence for $j\ge1$
\[
v'\bigl(c_j\,\theta^{(q-1)(l-j)}\bigr)\ge j\,v(x)+\tfrac{(q-1)(l-j)}q\,v(x)>\tfrac{(q-1)l}q\,v(x)=v'\bigl(\theta^{(q-1)l}\bigr).
\]
So the image of $\Theta$ in $\kappa'$ is not zero, while it annihilates $Y\otimes\kappa'$. Hence $Y\otimes\kappa'=0$ for every residue field of $\Lambda_P$, and $Y_P=0$ by Nakayama's lemma. The elements $m_i$ were chosen before $P$ and $v$.
\end{proof}

\subsection{The growth estimate}
\begin{lemma}\label{lem:genpos}
There are $x_1,\dots,x_d\in\fm$, linear combinations of a minimal system of generators, such that $Q=(x_1,\dots,x_d)R$ is a reduction of $\fm$ and, with $A=\kappa\ps{x_1,\dots,x_d}$, the localization $R_{\fp_i}$ is a free $A_{\fp_i}$-module for each of the primes $\fp_i=(x_j\mid j\ne i)A$, $1\le i\le d$. A general choice of the coefficients has these properties.
\end{lemma}

\begin{proof}
For a general choice of the coefficients the ideal $Q$ is a reduction of $\fm$; see \cite[Theorem~14.14]{Mat86} or \cite[Theorem~8.6.6]{HS06}. Next, $R$ is torsion-free over $A$, so $R_s$ is free over $A_s$ for some nonzero $s\in A$. Let $s_0$ be the initial form of $s$. After a linear change of $x_1,\dots,x_d$, which changes neither $Q$ nor $A$, the form $s_0$ does not vanish at any of the $d$ coordinate vectors. Then the image of $s$ in $A/\fp_i=\kappa\ps{x_i}$ is a nonzero power series, that is, $s\notin\fp_i$.
\end{proof}

\begin{proposition}\label{prop:box}
Let $x_1,\dots,x_d\in\fm$ generate a reduction of $\fm$, let $A=\kappa\ps{x_1,\dots,x_d}$, and put $\fp_i=(x_j\mid j\ne i)A$ for $1\le i\le d$. For integers $1\le u_j\le q$ write $\len(u)=\len\bigl(R/(\fm^{[q]},x_1^{u_1},\dots,x_d^{u_d})\bigr)$.
\begin{enumerate}
\item[\textup{(1)}] Let $i$ be an index such that $R_{\fp_i}$ is a free $A_{\fp_i}$-module, and let $u_i<q$. Then raising $u_i$ by one raises $\len(u)$ by at least $\prod_{j\ne i}u_j$.
\item[\textup{(2)}] If $R_{\fp_i}$ is a free $A_{\fp_i}$-module for every index $i$ with $u_i<q$, then
\begin{equation}\label{eq:box}
\len(u)-\prod_iu_i\ \le\ h_q(R)-q^d.
\end{equation}
In particular, \eqref{eq:box} holds for all $u$ if $x_1,\dots,x_d$ are as in Lemma~\ref{lem:genpos}.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Put $x=x_i$, and let
\[
C=R/(x_j\mid j\ne i),\qquad M=\Fe\bigl(R/(x_j^{u_j}\mid j\ne i)\bigr).
\]
Since $u_j\le q$, the element $x_j$ annihilates $M$, so $M$ is a $C$-module; let $T=T_x$ be the endomorphism of \eqref{eq:Tr}, so that $T^q=x\cdot\mathrm{id}$. As $\kappa$ is perfect, $\dim_\kappa\ol M/T^a\ol M$ is the colength of the box with side $a$ in direction $i$ and sides $u_j$ in the other directions. By Lemma~\ref{lem:fullblocks}(1) it suffices to show that $n=\dim T^{q-1}\ol M\ge\prod_{j\ne i}u_j$.

We compare ranks over $\kappa\ps{x}$. The ring $A/(x_j^{u_j}\mid j\ne i)$ becomes, after inverting $x$, an Artinian local ring of length $\prod_{j\ne i}u_j$ over $\kappa\ls{x}$, namely a quotient of $A_{\fp_i}$; over it $R$ is free of rank $E=\rank_AR$, because $R_{\fp_i}$ is free over $A_{\fp_i}$. So $R/(x_j^{u_j}\mid j\ne i)$ has rank $E\prod_{j\ne i}u_j$ over $\kappa\ps{x}$, the ring $C$ has rank $E$, and restriction along Frobenius multiplies ranks over $\kappa\ps{x}$ by $q$:
\[
\rank_{\kappa\ps{x}}M=qE\prod_{j\ne i}u_j,\qquad\rank_{\kappa\ps{x}}C[\tau]/(\tau^q-x)=qE.
\]
The primes $P$ of $C$ which do not contain $x$ are its minimal primes. For each of them, the normalization of the one-dimensional complete local domain $C/P$ is a discrete valuation ring, whose valuation $v$ is positive and finite on the image of the maximal ideal $\fb$ of $C$. Moreover $v(x)$ is the least value on $\fb$: the image of $Q$ in $C$ is $(x)$, so $\fb^{l+1}=x\fb^l$ for some $l$, and comparing least values gives $(l+1)v(\fb)=v(x)+l\,v(\fb)$. By Lemma~\ref{lem:fullblocks}(2) there are $n$ elements of $M$ which generate $M_P$ over $C_P[\tau]/(\tau^q-x)$ for every such $P$. These $P$ are all the primes of $C[1/x]$, so the same elements generate $M[1/x]$ over $C[\tau]/(\tau^q-x)[1/x]$. Comparing ranks over $\kappa\ps{x}$ gives $qE\prod_{j\ne i}u_j\le n\cdot qE$.

(2) Enlarge the sides which are shorter than $q$, one at a time and in steps of one, until all sides are equal to $q$. By (1) the colength increases at each step by at least the increase of the volume, and $\len(q,\dots,q)=h_q(R)$.
\end{proof}

\begin{example}\label{ex:boxcone}
Let $R=\kappa\ps{a,b,c}/(ac-b^2)$, $p=q=3$, $x_1=a$, $x_2=c$. Then $R$ is free over $\kappa\ps{a,c}$ on $1,b$, and $b^3=abc$. The colengths $\len(u_1,u_2)$ and the differences $\len(u)-u_1u_2$, for $u_1,u_2\in\{1,2,3\}$, are
\[
\begin{pmatrix}2&4&6\\4&7&10\\6&10&13\end{pmatrix},\qquad\begin{pmatrix}1&2&3\\2&3&4\\3&4&4\end{pmatrix};
\]
the differences are at most $h_3-9=4$, and every increment along a row or column is at least the other side.
\end{example}

For $u_2=\dots=u_d=q$ the proposition says that $u\mapsto\len(R/(\fm^{[q]},x_1^u))-u\,q^{d-1}$ is nondecreasing for $1\le u\le q$; in the limit $q\to\infty$ with $u/q\to t$ this is the form in which this case appears in \cite[Lemma~3.11]{CSA24}.

\subsection{Two prescribed parameters}
By Proposition~\ref{prop:box}(2), the estimate for a box with two sides shorter than $q$ requires that $R$ be free over the parameter ring at two primes only. This can be arranged by the choice of the remaining parameters.

\begin{lemma}\label{lem:prescribed}
Let $d\ge2$, let $x_1,\dots,x_d$ be a system of parameters of $R$ with parameter ring $A=\kappa\ps{x_1,\dots,x_d}$, and let $f,g$ be linearly independent elements of the $\kappa$-vector space $X=\kappa x_1+\dots+\kappa x_d$. Then $X$ has a basis $y_1,\dots,y_d$ with $y_1=f$ and $y_2=g$ such that $R$ is free over $A$ at the two primes $\fq_1=(y_2,y_3,\dots,y_d)A$ and $\fq_2=(y_1,y_3,\dots,y_d)A$.
\end{lemma}

\begin{proof}
We first consider one nonzero element $h\in X$. The ring $A_{hA}$ is a discrete valuation ring and $R$ is a finitely generated torsion-free $A$-module, so $R_{hA}$ is free. Choose $r_1,\dots,r_E\in R$ which form a basis of $R_{hA}$ over $A_{hA}$. The homomorphism $A^E\to R$ which they define is injective, and its cokernel is annihilated by an element $s\in A\smallsetminus hA$; so $R$ is free over $A$ at every prime of $A$ which does not contain $s$.

Complete $h$ by elements $v_1,\dots,v_{d-1}$ to a basis of $X$, so that $A/hA=\kappa\ps{v_1,\dots,v_{d-1}}$, and let $s_h\in\kappa[v_1,\dots,v_{d-1}]$ be the initial form of the image of $s$ in $A/hA$, a nonzero form of degree $m$, say. Let $\varepsilon\colon X\to\kappa$ be a nonzero $\kappa$-linear form with $\varepsilon(h)=0$, and let $\fp_\varepsilon$ be the ideal of $A$ generated by the kernel of $\varepsilon$. It is the kernel of the homomorphism of $\kappa$-algebras $A\to\kappa\ps{T}$ which sends $x\in X$ to $\varepsilon(x)T$. This homomorphism factors through $A/hA$, and it sends $s$ to $s_h\bigl(\varepsilon(v_1),\dots,\varepsilon(v_{d-1})\bigr)T^m$ plus terms of higher degree. Therefore
\begin{equation}\label{eq:freeat}
\text{if }s_h\bigl(\varepsilon(v_1),\dots,\varepsilon(v_{d-1})\bigr)\ne0,\text{ then }s\notin\fp_\varepsilon\text{ and $R$ is free over $A$ at }\fp_\varepsilon.
\end{equation}
The condition in \eqref{eq:freeat} excludes the zero set of a nonzero polynomial in the coordinates $\varepsilon(v_i)$, $1\le i\le d-1$, of $\varepsilon$.

We apply this twice. For $h=g$ we obtain a linear form $\varepsilon_1$ with $\varepsilon_1(g)=0$ which satisfies the condition of \eqref{eq:freeat} and has $\varepsilon_1(f)\ne0$; this is possible because $f\notin\kappa g$ and $\kappa$ is infinite. In the same way, for $h=f$, we obtain $\varepsilon_2$ with $\varepsilon_2(f)=0$ which satisfies the condition of \eqref{eq:freeat} and has $\varepsilon_2(g)\ne0$. The intersection of the kernels of $\varepsilon_1$ and $\varepsilon_2$ is a subspace of dimension $d-2$ which contains no nonzero element of $\kappa f+\kappa g$. Let $y_3,\dots,y_d$ be a basis of it, and put $y_1=f$, $y_2=g$. Then $y_1,\dots,y_d$ is a basis of $X$, the kernel of $\varepsilon_1$ is spanned by $y_2,y_3,\dots,y_d$, and the kernel of $\varepsilon_2$ by $y_1,y_3,\dots,y_d$. So $\fq_1=\fp_{\varepsilon_1}$ and $\fq_2=\fp_{\varepsilon_2}$.
\end{proof}

\begin{corollary}\label{cor:twosides}
Let $d\ge2$, let $x_1,\dots,x_d\in\fm$ generate a reduction of $\fm$, and let $f,g$ be linearly independent $\kappa$-linear combinations of $x_1,\dots,x_d$. Then for every $q$ and all integers $1\le\alpha,\beta\le q$,
\begin{equation}\label{eq:twosides}
\len\bigl(R/(\fm^{[q]},f^\alpha,g^\beta)\bigr)-\alpha\beta\,q^{d-2}\ \le\ h_q(R)-q^d.
\end{equation}
\end{corollary}

\begin{proof}
Let $y_1,\dots,y_d$ be the basis of Lemma~\ref{lem:prescribed}. It generates the same ideal and the same parameter ring as $x_1,\dots,x_d$. Apply Proposition~\ref{prop:box}(2) to the parameters $y_1,\dots,y_d$ and to the box $u=(\alpha,\beta,q,\dots,q)$: its sides which are shorter than $q$ are among the first two, and for $i=1,2$ the ring $R$ is free over $A$ at the prime $(y_j\mid j\ne i)A=\fq_i$. Since $y_j^q\in\fm^{[q]}$, the colength $\len(u)$ is the length on the left of \eqref{eq:twosides}.
\end{proof}

No assumption on the depth of $R$ or on its singular locus is made in Proposition~\ref{prop:box} and Corollary~\ref{cor:twosides}.

\section{Dimensions two through eight}\label{sec:small}

We now prove parts (i) and (iii) of Theorem~\ref{thm:normal}. The ring $R$ is as in Section~\ref{sec:box}.

\subsection{The evaluation ideal}
In the classical volume estimates the ring is assumed to be Cohen--Macaulay, so that it is free over a parameter ring. We replace this hypothesis by an ideal which measures the free part of $R$ over the parameter ring. Fix $x_1,\dots,x_d$ as in Lemma~\ref{lem:genpos}, with $A=\kappa\ps{x}$, $\fn$ its maximal ideal, $Q=\fn R$ and $E=\rank_AR=e(R)$ (Proposition~\ref{prop:limit}). Define
\[
I=V_A(R)=\{z\in R\mid\varphi(z)\in\fn\text{ for every }\varphi\in\Hom_A(R,A)\}.
\]

\begin{lemma}\label{lem:evalideal}
\begin{enumerate}
\item[\textup{(1)}] $I$ is an ideal of $R$ with $Q\subseteq I\subsetneq R$, and $L=\len(R/I)=\frk_AR\le E$.
\item[\textup{(2)}] $\len(I^{[q]}/Q^{[q]})=O(q^{d-1})$.
\item[\textup{(3)}] The number $c=\mu_R(\fm/I)$ satisfies $c\le L-1\le E-1$.
\item[\textup{(4)}] If $R$ is normal and $E\le2$, then $R$ is regular or a hypersurface.
\item[\textup{(5)}] If $c=E-1$, then $R$ is free over $A$, $I=Q$ and $\fm^2\subseteq Q$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Composing a homomorphism $R\to A$ with multiplication by $r\in R$ gives such a homomorphism, so $I$ is an ideal; clearly $\fn R\subseteq I$. By Lemma~\ref{lem:freesummands}, $R/I$ is a vector space of dimension $\frk_AR$ over $\kappa$, and $I\ne R$ will follow from (2).

(2) Let $\psi\colon\Fe R\to A$ be $A$-linear and $m\in\Fe R$. The map $z\mapsto\psi(z\cdot m)$ is an $A$-linear map $R\to A$. Hence $I\cdot\Fe R\subseteq V_A(\Fe R)$, and $\Fe R/V_A(\Fe R)$ is a quotient of $\Fe(R/I^{[q]})$. By Lemmas~\ref{lem:freesummands} and~\ref{lem:rank}(2) over $A$, applied to $R$ and $A^E$,
\[
\len(R/I^{[q]})\ \ge\ \frk_A(\Fe R)=Eq^d+O(q^{d-1}),
\]
while $\len(R/Q^{[q]})=Eq^d+O(q^{d-1})$ by Lemma~\ref{lem:rank}(3).

(3) The module $\fm/I$ has length $L-1$.

(4) The $A$-module $R$ is reflexive: it is torsion-free, and since primes of height one of $R$ contract to primes of height one of $A$, the intersection of the localizations of $R$ at the primes of height one of $A$ is $R$, by normality. By (1), $R$ has a free summand. If $E=1$ then $R=A$. If $E=2$ the complementary summand is reflexive of rank one, hence free because $A$ is factorial; so $R$ is free of rank two, $R/Q$ has a basis $1,y$, and $R=A[y]$ is defined by a monic quadratic equation.

(5) Then $L=E$, so $R$ has $E$ free summands and is free, and $V_A(R)=\fn R$ for a free module. Finally $\mu(\fm/Q)=\len(\fm/Q)$ means $\fm\cdot(\fm/Q)=0$.
\end{proof}

If $R$ is Cohen--Macaulay then $R$ is free over $A$, $I=Q$ and $c=\edim R-d$. In general $I$ may be larger than $Q$, and $c$ smaller.

\begin{proposition}\label{prop:squarezero}
Suppose that $R$ is free over $A$ and $\fm^2\subseteq Q$. Then $E\le2\,\eHK(R)$.
\end{proposition}

\begin{proof}
Let $X=R/Q^{[q]}$, of length $Eq^d$, and $D=\fm^{[q]}X$. Then $D^2=(\fm^2)^{[q]}X=0$, so $D\subseteq0:_XD$. Let $\omega=\Hom_A(R,A)$ and $A_q=A/\fn^{[q]}$. Since $R$ is free, $\omega/\fn^{[q]}\omega=\Hom_{A_q}(X,A_q)$. Composing evaluation with the map $A_q\to\kappa$ which extracts the coefficient of $\prod_ix_i^{q-1}$ gives a $\kappa$-bilinear pairing $X\times\omega/\fn^{[q]}\omega\to\kappa$ with $\langle rx,\varphi\rangle=\langle x,r\varphi\rangle$. It is perfect, because $X$ is free over the Gorenstein ring $A_q$, whose socle is spanned by this monomial. So the orthogonal complement of $D\cdot(\omega/\fn^{[q]}\omega)$ is $0:_XD$. Therefore
\[
\len(D)\le\len(0:_XD)=\len(\omega/\fm^{[q]}\omega).
\]
Now $\omega$ is a torsion-free $R$-module of rank one, since $\omega\otimes_A\Frac A$ is the dual of the $\Frac A$-vector space $\Frac R$; so $\len(\omega/\fm^{[q]}\omega)=\eHK(R)\,q^d+O(q^{d-1})$ by Proposition~\ref{prop:limit}. Adding $\len(X/D)=h_q(R)$ gives $Eq^d\le2\,\eHK(R)\,q^d+O(q^{d-1})$.
\end{proof}

For example, the Veronese ring $R=\kappa\ps{u,v,w}^{(2)}$ with $x=(u^2,v^2,w^2)$ has $E=4$ and $\fm^2\subseteq Q$, so $\eHK(R)\ge2$; in fact $\eHK(R)=2$ by the formula of \cite{WY00} for module-finite extensions. For the cone over the $2\times n$ matrices of rank at most one, $E=n$ and $\eHK(R)\ge n/2$.

\subsection{A volume inequality}
For real $t$ let
\[
V_d(t)=\frac1{d!}\sum_{i=0}^d(-1)^i\binom di(t-i)_+^d
\]
be the volume of the part of the unit cube $[0,1]^d$ below total degree $t$.

\begin{proposition}\label{prop:cutbox}
With $E$ and $c$ as above, for all real $a>0$ and $b\ge1$,
\begin{equation}\label{eq:cutbox}
\eHK(R)-1\ \ge\ b^{-d}\Bigl\{E\,\bigl(V_d(a)-c\,V_d(a-b)\bigr)-1\Bigr\}.
\end{equation}
\end{proposition}

\begin{proof}
Let $u=\lfloor q/b\rfloor\le q$ and $l=\lceil aq/b\rceil$, and work in $Y=R/(x_1^u,\dots,x_d^u,Q^l)$. The monomials in $x$ with exponents below $u$ and degree below $l$ number $u^dV_d(l/u)+O(u^{d-1})$, so by Lemma~\ref{lem:rank}(1) over $A$
\[
\len(Y)=E\,b^{-d}\,V_d(a)\,q^d+o(q^d).
\]
Write $\fm=I+(z_1,\dots,z_c)$. The image of $I^{[q]}$ in $Y$ is a quotient of $I^{[q]}/Q^{[q]}$, because $Q^{[q]}\subseteq(x_i^u)$; its length is $O(q^{d-1})$ by Lemma~\ref{lem:evalideal}(2). Let $\fm^{r_0+1}=Q\fm^{r_0}$ and $q\ge r_0$. Then $z_j^q\in\fm^q\subseteq Q^{q-r_0}$, so $z_j^q$ kills $Q^{l-q+r_0}Y$ and
\[
\len(z_j^qY)\le\len\bigl(Y/Q^{l-q+r_0}Y\bigr)=E\,b^{-d}\,V_d(a-b)\,q^d+o(q^d),
\]
the left side being zero when $l-q+r_0\le0$. Hence
\[
\len\bigl(R/(\fm^{[q]},x_1^u,\dots,x_d^u)\bigr)\ge\len(Y)-\len(\fm^{[q]}Y)\ge E\,b^{-d}\bigl(V_d(a)-c\,V_d(a-b)\bigr)q^d-o(q^d).
\]
Subtract the volume $u^d=b^{-d}q^d+o(q^d)$ of the box, apply \eqref{eq:box}, divide by $q^d$ and let $q\to\infty$.
\end{proof}

For $b=1$ this is the kind of inequality used in \cite{AE13,CSA24}. It is sharp in some cases: for the quadric cone ($d=2$, $E=2$, $c=1$) the choice $b=1$, $a=\frac32$ gives $\eHK(R)-1\ge2(\frac78-\frac18)-1=\frac12$, and for the quadric threefold ($d=3$, $E=2$, $c=1$) the choice $b=1$, $a=2$ gives $\eHK(R)-1\ge2(\frac56-\frac16)-1=\frac13$.

The following corollary is due to Watanabe and Yoshida \cite{WY00,WY01}.

\begin{corollary}\label{cor:surfaces}
Let $(R,\fm,\kappa)$ be a formally unmixed Noetherian local ring of characteristic $p>0$ and dimension two. If $R$ is not regular, then $\eHK(R)\ge\frac32$. Consequently, if $R$ is a complete normal local domain of dimension $d\ge3$ with algebraically closed coefficient field, and $R_P$ is not regular for some prime $P$ of height two, then $\eHK(R)\ge\frac32$.
\end{corollary}

\begin{proof}
Suppose first that $R$ is a complete local domain of dimension two with algebraically closed coefficient field, and that $R$ is not regular. Choose $x_1,x_2$ as in Lemma~\ref{lem:genpos}, and let $E$, $I$ and $c$ be as above. If $E=1$, then $R$ is integral over the normal ring $A$ with the same fraction field, and $R=A$ would be regular. If $E\ge3$, then $\eHK(R)\ge E/2\ge\frac32$ by Proposition~\ref{prop:limit}. Let $E=2$. Then $c\le1$ by Lemma~\ref{lem:evalideal}(3). The right-hand side of \eqref{eq:cutbox} does not increase with $c$, so we may put $c=1$; with $a=\frac32$ and $b=1$ we get $\eHK(R)-1\ge2\bigl(V_2(\tfrac32)-V_2(\tfrac12)\bigr)-1=\frac12$.

Now let $R$ be as in the first statement, and suppose that $\eHK(R)<2$. By Proposition~\ref{prop:geom} the ring $R^{\mathrm{geom}}$ is complete and formally unmixed of dimension two, with algebraically closed residue field; it is not regular, and $\eHK(R^{\mathrm{geom}})=\eHK(R)<2$. By Proposition~\ref{prop:assoc} it is a domain, and the first part of the proof applies.

For the second statement, the local ring $R_P$ is normal and excellent, so its completion is a normal domain, and $R_P$ is formally unmixed of dimension two. By the first statement $\eHK(R_P)\ge\frac32$, and Lemma~\ref{lem:localization} gives $\eHK(R)\ge\eHK(R_P)$.
\end{proof}

\subsection{The theorem in dimensions two through eight}

\begin{theorem}\label{thm:small}
Let $2\le d\le8$, and let $R$ be a complete normal local domain of dimension $d$ with algebraically closed coefficient field of characteristic $p>0$. If $R$ is not a hypersurface, then $\eHK(R)>1+b_d$, with $b_d$ as in \eqref{eq:bd}. In particular $\eHK(R)>\eHK(\Spd)\ge\eHK(\Rpd)$, and for $d\ge3$ also $\eHK(R)>\eHK(R_{p,d-1})$.
\end{theorem}

\begin{proof}
The last sentence follows from the first by Propositions~\ref{prop:halving} and~\ref{prop:compared}. Choose $x_1,\dots,x_d$ as in Lemma~\ref{lem:genpos}, and let $E$, $I$ and $c$ be as above. By Lemma~\ref{lem:evalideal}(4), $E\ge3$.

Suppose first that $c=E-1$. Then $R$ is free over $A$ and $\fm^2\subseteq Q$ by Lemma~\ref{lem:evalideal}(5), so $\eHK(R)\ge E/2$ by Proposition~\ref{prop:squarezero}. This exceeds $1+b_d\le\frac53$ if $E\ge4$, and also if $E=3$ and $d\ge4$, where $1+b_d\le\frac43$. For $E=3$ and $d=2$ or $3$ we have $c=2$, and \eqref{eq:cutbox} with $b=1$ and $a=\frac43$, respectively $a=\frac74$, gives
\[
\eHK(R)\ge3\bigl(\tfrac79-2\cdot\tfrac1{18}\bigr)=2>1+b_2,\qquad\text{respectively}\qquad\eHK(R)\ge3\bigl(\tfrac{131}{192}-2\cdot\tfrac9{128}\bigr)=\tfrac{13}8>1+b_3,
\]
since $V_2(\frac43)=\frac79$, $V_2(\frac13)=\frac1{18}$, $V_3(\frac74)=\frac{131}{192}$ and $V_3(\frac34)=\frac9{128}$.

Now let $c\le E-2$. If $E>(1+b_d)\,d!$, then $\eHK(R)\ge E/d!>1+b_d$ by Proposition~\ref{prop:limit}. So let $3\le E\le\lfloor(1+b_d)d!\rfloor$; these upper ends are $3,9,32,150,840,5670,43680$ for $d=2,\dots,8$. The right-hand side of \eqref{eq:cutbox} does not increase with $c$, so we may put $c=E-2$; for fixed $a$ and $b$ it is then a concave quadratic function of $E$. Each row of Table~\ref{tab:boxes} gives an interval $E_{\min}\le E\le E_{\max}$ and integers $10a$, $10b$ for which the right-hand side of \eqref{eq:cutbox} exceeds $b_d$ at both endpoints, and hence on the whole interval; for each $d$ the intervals cover $3\le E\le\lfloor(1+b_d)d!\rfloor$.
\end{proof}

\begin{table}[ht]
\centering
\small
\begin{tabular}{rrrrr@{\hspace{3em}}rrrrr}
$d$ & $E_{\min}$ & $E_{\max}$ & $10a$ & $10b$ & $d$ & $E_{\min}$ & $E_{\max}$ & $10a$ & $10b$\\
\midrule
2 & 3 & 3 & 20 & 12 & 7 & 13 & 54 & 29 & 14\\
3 & 3 & 9 & 22 & 14 & 7 & 55 & 1237 & 26 & 17\\
4 & 3 & 14 & 22 & 12 & 7 & 1238 & 5670 & 25 & 18\\
4 & 15 & 32 & 22 & 14 & 8 & 3 & 5 & 41 & 12\\
5 & 3 & 9 & 27 & 12 & 8 & 6 & 7 & 37 & 12\\
5 & 10 & 150 & 24 & 16 & 8 & 8 & 9 & 37 & 13\\
6 & 3 & 7 & 30 & 11 & 8 & 10 & 14 & 35 & 13\\
6 & 8 & 45 & 27 & 14 & 8 & 15 & 27 & 32 & 13\\
6 & 46 & 840 & 23 & 16 & 8 & 28 & 82 & 30 & 14\\
7 & 3 & 5 & 37 & 12 & 8 & 83 & 735 & 26 & 15\\
7 & 6 & 12 & 33 & 13 & 8 & 736 & 43680 & 24 & 18\\
\end{tabular}
\caption{Parameters for \eqref{eq:cutbox} with $c=E-2$. The right half continues the left half.}\label{tab:boxes}
\end{table}

The table is checked as follows. Put
\[
F_d(j)=10^d\,d!\,V_d(j/10)=\sum_{i=0}^d(-1)^i\binom di(j-10i)_+^d,
\]
an integer for every integer $j$. After multiplication by $d!\,(10b)^d$, the inequality to be checked at an endpoint $E$ is the positivity of
\[
E\,\bigl(F_d(10a)-(E-2)\,F_d(10a-10b)\bigr)-d!\,\bigl(10^d+b_d\,(10b)^d\bigr).
\]
For the first row, $F_2(20)=200$, $F_2(8)=64$, and this number is $3\,(200-64)-2\,(100+\frac23\cdot12^2)=16$. All $44$ endpoint values are positive integers; the smallest ones in dimensions $2,\dots,8$ are
\[
16,\quad 696,\quad 18336,\quad 438018,\quad 15840975,\quad 1642277250,\quad 26650812342.
\]

\begin{remark}\label{rem:small}
Normality was used only to exclude $E\le2$, and no depth condition was needed: if $R$ is not Cohen--Macaulay, then $c\le E-2$, and only the second case of the proof occurs. The inequality \eqref{eq:cutbox} is obtained in the limit $q\to\infty$, so Theorem~\ref{thm:small} is a statement about $\eHK(R)$ only, whereas \eqref{eq:box} holds at each level $q$. In dimension nine and beyond the thresholds $\beta_{p,d}-1$, which for large $p$ are of the order of $(2/\pi)^d$, are too small for these volumes. We do not know the minimum of $\eHK(R)$ over the rings of a given dimension which are not hypersurfaces.
\end{remark}

\section{Ramification at a regular prime}\label{sec:ram}

Let $A\subset R$ be a parameter ring and let $y\in\fm$. If $R=A[y]$, then $R$ is a hypersurface. In this section we show that if $R\ne A[y]$, then $R$ is ramified over the subring $A[y]$ at a prime ideal at which $R$ is regular. At such a prime the differentials $dx_1,\dots,dx_d,dy$ satisfy two independent linear relations, and these relations are the source of the two equations of the complete intersection of Theorem~\ref{thm:compintro}.

\begin{theorem}\label{thm:ram}
Let $(R,\fm,\kappa)$ be a complete normal local domain of characteristic $p>0$ and dimension $d\ge3$ with algebraically closed residue field, and suppose that $R$ is regular in codimension two. Let $A=\kappa\ps{x_1,\dots,x_d}\subseteq R$ be a parameter ring such that $\Frac R$ is separable over $\Frac A$, and let $y\in\fm$. If $R\ne A[y]$, then there is a prime ideal $P$ of $R$ such that
\begin{enumerate}
\item[\textup{(i)}] $\dim R/P=1$ and $R_P$ is regular;
\item[\textup{(ii)}] the images of $dx_1,\dots,dx_d,dy$ in the $\kappa(P)$-vector space $\Omega_R\otimes_R\kappa(P)$ span a subspace of dimension at most $d-1$.
\end{enumerate}
\end{theorem}

Here $\Omega_R$ is the module of differentials of $R$ over $\kappa$; the space $\Omega_R\otimes_R\kappa(P)$ has dimension at most $d$ when $R_P$ is regular (Lemma~\ref{lem:diff}). Geometrically, the inclusion $A[y]\subseteq R$ corresponds to a finite map from the $d$-dimensional germ $\Spec R$ to a smooth germ of dimension $d+1$, and the theorem is a local analogue of the theorem of Fulton and Hansen \cite{FH79} that an unramified morphism from an irreducible projective variety of dimension $d$ to a projective space of dimension less than $2d$ is a closed embedding. Like that theorem, it is a consequence of a connectedness theorem.

\subsection{Differentials}
We recall the facts about differentials which we need; our references are \cite[\S\S25--26]{Mat86} and \cite[Chapter~16]{Eis95}. For a ring homomorphism $C\to R$ the module of K\"ahler differentials $\Omega_{R/C}$ is the target of the universal $C$-linear derivation $d\colon R\to\Omega_{R/C}$. If $\cK$ denotes the kernel of the multiplication map $R\otimes_CR\to R$, then
\begin{equation}\label{eq:conormal}
\Omega_{R/C}\cong\cK/\cK^2,\qquad dr\longleftrightarrow\text{the class of }1\otimes r-r\otimes1
\end{equation}
\cite[Tag~00RW]{Stacks}. For a complete local ring $R$ with coefficient field $\kappa$ we write $\Omega_R=\Omega_{R/\kappa}$.

\begin{lemma}\label{lem:diff}
Let $(R,\fm,\kappa)$ be a complete local domain of dimension $d$ with perfect coefficient field $\kappa$ of characteristic $p$.
\begin{enumerate}
\item[\textup{(1)}] If $l_1,\dots,l_n$ generate $\fm$, then $dl_1,\dots,dl_n$ generate the $R$-module $\Omega_R$. The $\Frac R$-vector space $\Omega_R\otimes_R\Frac R$ has dimension $d$.
\item[\textup{(2)}] If $P$ is a prime ideal such that $R_P$ is regular, then $\dim_{\kappa(P)}\Omega_R\otimes_R\kappa(P)\le d$.
\item[\textup{(3)}] Let $A=\kappa\ps{x_1,\dots,x_d}\subseteq R$ be a parameter ring, $y\in\fm$ and $C=A[y]$. Then
\[
\Omega_{R/C}=\Omega_R\big/\bigl(R\,dx_1+\dots+R\,dx_d+R\,dy\bigr).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Since $\kappa$ is perfect, every power series in $l_1,\dots,l_n$ over $\kappa$ is a polynomial in $l_1,\dots,l_n$ whose coefficients are $p$th powers of power series; that is, $R=R^p[l_1,\dots,l_n]$. A derivation vanishes on $p$th powers, so $\Omega_R=\Omega_{R/R^p}$, and this module is generated by the differentials of generators of the $R^p$-algebra $R$. For $K=\Frac R$ we have $\Omega_R\otimes_RK=\Omega_{K/K^p}$, and $[K:K^p]=p^d$ by Lemma~\ref{lem:kunz}. A $p$-basis of $K$ over $K^p$ therefore has $d$ elements, and its differentials are a basis of $\Omega_{K/K^p}$ \cite[Theorem~26.5]{Mat86}.

(2) The second fundamental exact sequence \cite[Theorem~25.2]{Mat86} for $R_P\to\kappa(P)$ reads
\[
PR_P/P^2R_P\longrightarrow\Omega_R\otimes_R\kappa(P)\longrightarrow\Omega_{\kappa(P)/\kappa}\longrightarrow0.
\]
The first term has dimension $\hgt P$ because $R_P$ is regular. The last term is $\Omega_{\kappa(P)/\kappa(P)^p}$, of dimension $d-\hgt P$ by Lemma~\ref{lem:kunz} and \cite[Theorem~26.5]{Mat86} again.

(3) By the first fundamental exact sequence \cite[Theorem~25.1]{Mat86}, $\Omega_{R/C}$ is the quotient of $\Omega_R$ by the image of $\Omega_{C/\kappa}\otimes_CR$, and by (1) for the complete local domain $C$, whose maximal ideal is generated by $x_1,\dots,x_d,y$, this image is generated by $dx_1,\dots,dx_d,dy$.
\end{proof}

\begin{lemma}\label{lem:choose}
Let $(R,\fm,\kappa)$ be a complete local domain of dimension $d$ with algebraically closed residue field of characteristic $p$, and let $l_1,\dots,l_n$ be a minimal system of generators of $\fm$. Then there are $\kappa$-linear combinations $x_1,\dots,x_d$ of $l_1,\dots,l_n$ such that
\begin{enumerate}
\item[\textup{(a)}] $x_1,\dots,x_d$ are part of a minimal system of generators of $\fm$;
\item[\textup{(b)}] $x_1,\dots,x_d$ is a system of parameters, and $(x_1,\dots,x_d)R$ is a reduction of $\fm$;
\item[\textup{(c)}] $\Frac R$ is separable over the fraction field of $A=\kappa\ps{x_1,\dots,x_d}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $x_i=\sum_ja_{ij}l_j$ with $a_{ij}\in\kappa$. Each of the three properties holds when the matrix $(a_{ij})$ avoids the zero set of a nonzero polynomial over $\kappa$, and $\kappa$ is infinite. For (a) this is clear. For (b) it is the theorem on the existence of reductions generated by general elements; see \cite[Theorem~14.14]{Mat86} or \cite[Theorem~8.6.6]{HS06}. For (c), let $K=\Frac R$. By Lemma~\ref{lem:diff}(1) the elements $dl_1,\dots,dl_n$ span the $d$-dimensional space $\Omega_R\otimes_RK$; so $dx_1,\dots,dx_d$ is a basis of it when a certain determinant, which is a nonzero polynomial in the $a_{ij}$ with coefficients in $K$, does not vanish. Expanding these finitely many coefficients in a basis of their $\kappa$-linear span gives finitely many polynomials over $\kappa$, not all zero, and it suffices that one of them does not vanish. If $dx_1,\dots,dx_d$ is a basis, then $\Omega_{K/\Frac A}=0$ by the first fundamental exact sequence, so that $K=(\Frac A)(K^p)$ by \cite[Theorem~26.5]{Mat86}. A finite extension with this property is separable, because it is then generated over $\Frac A$ by the elements $\xi^{p^m}$, $\xi\in K$, for every $m$, and these are separable for large $m$.
\end{proof}

\subsection{Two copies of \texorpdfstring{$R$}{R}}
Let $R$ and $A=\kappa\ps{x_1,\dots,x_d}$ be as in Theorem~\ref{thm:ram}. Let $A'=\kappa\ps{x_1',\dots,x_d'}$ be a second copy of $A$, in new variables, and let $R'$ be the corresponding copy of $R$, an $A'$-algebra. We put
\[
Z=R\ps{x_1',\dots,x_d'}\otimes_{A'}R'.
\]
The ring $Z$ is the completed tensor product of $R$ with itself over $\kappa$, in the sense of \cite[Section~V.B.2]{Ser00}. Since $R$ is a finitely generated $A$-module, $R\ps{x'}=R\otimes_AA\ps{x'}$, and therefore
\begin{equation}\label{eq:diagonal}
Z/(x_1-x_1',\dots,x_d-x_d')Z\cong R\otimes_AR.
\end{equation}

\begin{lemma}\label{lem:Z}
The ring $Z$ is a complete local domain of dimension $2d$.
\end{lemma}

\begin{proof}
The ring $R\ps{x'}$ is a complete local domain of dimension $2d$, and it is normal because $R$ is \cite[Tag~0BI0]{Stacks}. The sequence $x_1',\dots,x_d'$ is regular on $R\ps{x'}$, so $R\ps{x'}$ is flat over the regular local ring $A'$ by the local criterion of flatness \cite[Theorem~22.3]{Mat86}. The finitely generated torsion-free $A'$-module $R'$ embeds in a free module $A'^E$; hence $Z$ embeds in $R\ps{x'}^E$, and $Z$ is a finitely generated torsion-free $R\ps{x'}$-module. It follows that $Z$ is a subring of
\[
Z\otimes_{R\ps{x'}}\Frac R\ps{x'}=\Frac R\ps{x'}\otimes_{\Frac A'}\Frac R'.
\]
By separability $\Frac R'=(\Frac A')(\vth)$ for some $\vth\in R'$. Its minimal polynomial $m(X)$ over $\Frac A'$ is monic with coefficients in $A'$, because $A'$ is normal, and the ring displayed above is $(\Frac R\ps{x'})[X]/(m(X))$. We claim that $m$ is irreducible over $\Frac R\ps{x'}$. Suppose that $m=m_1m_2$ with monic polynomials $m_1,m_2$ of positive degree over $\Frac R\ps{x'}$. Their coefficients are integral over $R\ps{x'}$, hence lie in $R\ps{x'}$. Now apply the homomorphism $R\ps{x'}\to\kappa\ps{x'}=A'$ which is induced by $R\to R/\fm=\kappa$. It is the identity on $A'$, so it fixes $m$, and it yields a factorization of $m$ into monic polynomials of positive degree over $A'$. This is impossible. So $Z\otimes_{R\ps{x'}}\Frac R\ps{x'}$ is a field, and $Z$ is a domain. Finally $Z$ is a finitely generated $R\ps{x'}$-module, so it is complete and $\dim Z=2d$; and it is local, because $Z/(\fm,x_1',\dots,x_d')Z=R'/(x_1',\dots,x_d')R'$ is a local ring.
\end{proof}

We shall use Grothendieck's connectedness theorem in the following form; see \cite[Expos\'e~XIII, Th\'eor\`eme~2.1]{SGA2}, \cite[Chapter~19]{BS13} and \cite[Tag~0ECR]{Stacks}.

\begin{theorem}[Grothendieck]\label{thm:connected}
Let $Z$ be a complete local domain of dimension $n$, let $\fa$ be an ideal generated by $r$ elements of its maximal ideal, and let $\fb\supseteq\fa$ be an ideal with $\dim Z/\fb\le n-r-2$. Then the topological space $\Spec(Z/\fa)\smallsetminus V(\fb)$ is connected.
\end{theorem}

\subsection{Proof of the theorem}
\begin{proof}[Proof of Theorem~\ref{thm:ram}]
Put $C=A[y]$ and $D=R\otimes_CR$, and let $\cK$ be the kernel of the multiplication map $D\to R$; it is a prime ideal of $D$. The ring $R$ is $F$-finite, hence excellent \cite[Theorem~2.5]{Kun76}, so the primes $\fq$ of $R$ for which $R_\fq$ is not regular form a closed subset of $\Spec R$. Let $J$ be the radical ideal of $R$ such that $V(J)$ is the union of this subset and $\{\fm\}$. Since $R$ is regular in codimension two and $d\ge3$,
\begin{equation}\label{eq:dimJ}
\dim R/J\le d-3.
\end{equation}

We first show: \emph{if $(\Omega_{R/C})_\fq=0$ for every prime $\fq$ of $R$ with $J\not\subseteq\fq$, then $R=C$.} By \eqref{eq:diagonal},
\[
D=Z/\fa,\qquad\fa=(x_1-x_1',\dots,x_d-x_d',\,y-y')Z,
\]
where $y'\in R'$ is the copy of $y$. Thus $D$ is the quotient of the complete local domain $Z$ of dimension $2d$ by an ideal generated by $d+1$ elements (Lemma~\ref{lem:Z}). Let $J_C=J\cap C$; it is not zero, because $J\ne0$ and $R$ is integral over $C$. The ring $D/J_CD$ is a finitely generated module over $C/J_C$, and $C/J_C\subseteq R/J$ is an integral extension, so $\dim D/J_CD\le d-3$ by \eqref{eq:dimJ}. By Theorem~\ref{thm:connected}, with $n=2d$ and $r=d+1$, the set
\[
U=\Spec D\smallsetminus V(J_CD)
\]
is connected. Let $\fQ\in U$ with $\cK\subseteq\fQ$, and let $\fq$ be the image of $\fQ$ in $D/\cK=R$. Then $J_C\not\subseteq\fq$, so $J\not\subseteq\fq$, and $(\Omega_{R/C})_\fq=0$ by hypothesis. By \eqref{eq:conormal} this means $\cK_\fQ=\cK_\fQ^2$, and then $\cK_\fQ=0$ by Nakayama's lemma. Conversely, if $\fQ$ is any prime of $D$ with $\cK_\fQ=0$, then $(D/\cK)_\fQ=D_\fQ\ne0$, and so $\cK\subseteq\fQ$. Hence
\[
U\cap V(\cK)=U\smallsetminus\Supp_D(\cK),
\]
and this set is both closed and open in $U$. It is not empty: it contains the prime $\cK$ itself, since the image of $J_C$ in $D/\cK=R$ is not zero. As $U$ is connected, we conclude that $\cK_\fQ=0$ for every $\fQ\in U$.

Let $\fc$ be a prime of $C$ which does not contain $J_C$. Every prime of $D$ whose contraction to $C$ is contained in $\fc$ belongs to $U$, so $\cK\otimes_CC_\fc=0$, and multiplication $R_\fc\otimes_{C_\fc}R_\fc\to R_\fc$ is an isomorphism. Put $\Lambda=R\otimes_C\kappa(\fc)$. Then $\Lambda\otimes_{\kappa(\fc)}\Lambda\cong\Lambda$ and $0<\dim_{\kappa(\fc)}\Lambda<\infty$; comparing dimensions gives $\dim_{\kappa(\fc)}\Lambda=1$, and $R_\fc=C_\fc$ by Nakayama's lemma. This applies to every prime $\fc$ of $C$ with $\dim C/\fc\ge d-2$, in particular to the zero ideal and to all primes lying over a prime of height one of $A$. So $\Frac R=\Frac C$, and $R_\fp=C_\fp$ for every prime $\fp$ of height one of $A$. The ring $C$ is a free $A$-module: the minimal polynomial of $y$ over $\Frac A$ is monic with coefficients in the normal domain $A$, and division by it shows that the powers of $y$ below its degree are a basis. A free module over a Noetherian normal domain is the intersection of its localizations at the primes of height one \cite[Theorem~11.5]{Mat86}. Therefore
\[
R\subseteq\bigcap_{\hgt\fp=1}R_\fp=\bigcap_{\hgt\fp=1}C_\fp=C.
\]

Next: \emph{if $\fq$ is a prime of $R$ with $J\not\subseteq\fq$, then there is a prime $P\supseteq\fq$ with $\dim R/P=1$ and $J\not\subseteq P$.} The ring $R/\fq$ is a complete local domain of dimension $l\ge1$. If $l=1$ take $P=\fq$. Let $l\ge2$, and choose $a_0\in J$ with $a_0\notin\fq$. The image of $a_0$ in $R/\fq$ is a nonzero element of the maximal ideal, so it is part of a system of parameters $a_0,b_2,\dots,b_l$ of $R/\fq$. Let $P$ be a prime of $R$ which is minimal over $\fq+(b_2,\dots,b_l)$. Then $\hgt(P/\fq)\le l-1$ by Krull's theorem, so $\dim R/P\ge1$, and $P+(a_0)$ is $\fm$-primary, so $\dim R/P\le1$ and $a_0\notin P$.

Now suppose that $R\ne C$. The module $\Omega_{R/C}$ is finitely generated, so its support is closed. By the first statement the support contains a prime $\fq$ with $J\not\subseteq\fq$, and by the second it contains a prime $P$ with $\dim R/P=1$ and $J\not\subseteq P$. Then $R_P$ is regular, which is (i). Since $(\Omega_{R/C})_P\ne0$ and $\Omega_{R/C}$ is finitely generated, $\Omega_{R/C}\otimes_R\kappa(P)\ne0$; by Lemma~\ref{lem:diff}(3) this means that $dx_1,\dots,dx_d,dy$ do not span $\Omega_R\otimes_R\kappa(P)$, a space of dimension at most $d$ by Lemma~\ref{lem:diff}(2). This is (ii).
\end{proof}

\begin{remark}\label{rem:ramhyp}
Neither of the hypotheses $d\ge3$ and $(R_2)$ of Theorem~\ref{thm:ram} can be omitted. Let $R_0=\kappa\ps{s^3,s^2t,st^2,t^3}$, a normal domain of dimension two which is not a hypersurface. For general $\kappa$-linear combinations $x_1,x_2,y$ of the four generators, $A[y]$ is the completed coordinate ring of the cone over a plane cubic curve with a node, and $R_0$ is its normalization. The module $\Omega_{R_0/A[y]}$ is supported at $\fm$ only, because a general projection of the twisted cubic curve to the plane is unramified; so there is no prime $P$ as in the theorem. The ring $R=R_0\ps{x_3}$ is a normal domain of dimension three which is not a hypersurface and is not regular at the prime of height two generated by the four monomials; with the same $x_1,x_2,y$ the support of $\Omega_{R/A[y]}$ is the closed set defined by this prime, so that $R\ne A[y]$, and yet $R$ is unramified over $A[y]$ at every prime at which it is regular.
\end{remark}

\section{Adjoining two square roots}\label{sec:roots}

Let $(R,\fm,\kappa)$ be a local ring and let $f,g\in\fm$. We put
\[
C=R[t]/(t^2-f),\qquad B=C[z]/(z^2-g)=R[t,z]/(t^2-f,\ z^2-g).
\]
The ring $C$ is a free $R$-module with basis $1,t$, and $B$ is a free $R$-module with basis $1,t,z,tz$. Both are local rings with residue field $\kappa$; their maximal ideals are $\fm_C=\fm C+tC$ and $\fm_B=\fm B+tB+zB$. If $R$ has characteristic $p$ and dimension $d$, then $\fm^{[q]}B\subseteq\fm_B^{[q]}$ gives $h_q(B)\le4\,h_q(R)$. In this section we prove the sharper inequality
\begin{equation}\label{eq:excess4}
h_q(B)-q^d\ \le\ 4\bigl(h_q(R)-q^d\bigr)
\end{equation}
in two situations: when $f$ and $g$ are two members of a system of parameters which generates a reduction of $\fm$ (Proposition~\ref{prop:twoparams}), and when there are two homomorphisms from $C$ to a valuation ring which agree on $t$, give it a smaller value than every element of $\fm$, and differ on $g$ at least as early as on any other element of $R$ (Theorem~\ref{thm:tworoots} and Corollary~\ref{cor:tworootsHK}). These are the two cases which occur in Section~\ref{sec:comparison}. If $R$ is regular and $f,g$ are part of a regular system of parameters, then $B$ is regular and both sides of \eqref{eq:excess4} are zero; for arbitrary $f$ and $g$ the inequality is false (Remark~\ref{rem:mean}).

\subsection{Two parameters}
For an integer $q\ge1$ we write $q_0=\lfloor q/2\rfloor$ and $q_1=\lceil q/2\rceil$, so that $q_0+q_1=q$.

\begin{lemma}\label{lem:fourboxes}
Let $(R,\fm,\kappa)$ be a local ring of characteristic $p$, let $f,g\in\fm$, and let $C$ and $B$ be as above. Then for every $q=p^e$,
\[
h_q(C)=\sum_{i\in\{0,1\}}\len\bigl(R/(\fm^{[q]},f^{q_i})\bigr)\qquad\text{and}\qquad h_q(B)=\sum_{i,j\in\{0,1\}}\len\bigl(R/(\fm^{[q]},f^{q_i},g^{q_j})\bigr).
\]
\end{lemma}

\begin{proof}
Put $\ol R=R/\fm^{[q]}$ and $\ol B=B/\fm^{[q]}B$, a free $\ol R$-module with basis $1,t,z,tz$. Since $\fm_B^{[q]}=(\fm^{[q]},t^q,z^q)B$, the ring $B/\fm_B^{[q]}$ is the quotient of $\ol B$ by the ideal generated by $t^q$ and $z^q$. Let $q$ be odd. Then $t^q=f^{q_0}t$ and $z^q=g^{q_0}z$. The products of $f^{q_0}t$ with the basis elements $1,t,z,tz$ are $f^{q_0}t$, $f^{q_1}$, $f^{q_0}tz$ and $f^{q_1}z$, and those of $g^{q_0}z$ are $g^{q_0}z$, $g^{q_0}tz$, $g^{q_1}$ and $g^{q_1}t$. Hence
\[
(t^q,z^q)\,\ol B=(f^{q_1},g^{q_1})\ol R\ \oplus\ (f^{q_0},g^{q_1})\ol R\,t\ \oplus\ (f^{q_1},g^{q_0})\ol R\,z\ \oplus\ (f^{q_0},g^{q_0})\ol R\,tz,
\]
and the length of the quotient is the sum of the four lengths in the statement. If $q$ is even, then $t^q=f^{q/2}$ and $z^q=g^{q/2}$ are elements of $R$, and $(t^q,z^q)\ol B$ is the direct sum of four copies of the ideal $(f^{q/2},g^{q/2})\ol R$. The formula for $C$ is proved in the same way.
\end{proof}

\begin{proposition}\label{prop:twoparams}
Let $(R,\fm,\kappa)$ be a complete local domain of characteristic $p$ and dimension $d\ge2$ with algebraically closed residue field. Let $x_1,\dots,x_d\in\fm$ generate a reduction of $\fm$, and let $f,g$ be linearly independent $\kappa$-linear combinations of $x_1,\dots,x_d$. Then for every $q=p^e$,
\begin{equation}\label{eq:twoparams}
h_q(C)-q^d\le2\bigl(h_q(R)-q^d\bigr)\qquad\text{and}\qquad h_q(B)-q^d\le4\bigl(h_q(R)-q^d\bigr).
\end{equation}
\end{proposition}

\begin{proof}
For $q=1$ both inequalities are trivial. Let $q>1$; then $q_0\ge1$. By Lemma~\ref{lem:fourboxes} and by \eqref{eq:twosides} for the four boxes with sides $\alpha=q_i$ and $\beta=q_j$,
\[
h_q(B)-q^d=\sum_{i,j\in\{0,1\}}\Bigl(\len\bigl(R/(\fm^{[q]},f^{q_i},g^{q_j})\bigr)-q_iq_j\,q^{d-2}\Bigr)\le4\bigl(h_q(R)-q^d\bigr),
\]
since $\sum_{i,j}q_iq_j=q^2$. The inequality for $C$ follows in the same way from the two boxes with sides $\alpha=q_i$ and $\beta=q$.
\end{proof}

\subsection{Lattices over a valuation ring}
The rest of this section does not involve the Frobenius endomorphism, except in two corollaries. We recall what we need about valuation rings from \cite[\S10]{Mat86}. A valuation ring is an integral domain $V$ such that $x\in V$ or $x^{-1}\in V$ for every nonzero element $x$ of its field of fractions $L$. It is a local ring; we write $\fn$ for its maximal ideal, $k=V/\fn$ for its residue field, and $\res\colon V^n\to k^n$ for the residue map. The group $L^\times/V^\times$, written additively, is totally ordered by the rule that the class of $x$ is at most the class of $y$ if $y/x\in V$, and the canonical map $v\colon L^\times\to L^\times/V^\times$ is the valuation of $V$; we put $v(0)=\infty$. Thus $V=\{v\ge0\}$ and $\fn=\{v>0\}$. Valuation rings are not assumed to be Noetherian, and nothing is assumed about the value group. For a homomorphism $\sigma\colon S\to V$ from a ring $S$, which need not be injective, the value of $x\in S$ under $\sigma$ is $v(\sigma(x))$.

\begin{lemma}\label{lem:vfree}
A finitely generated torsion-free module $P$ over a valuation ring $V$ is free. If $p_1,\dots,p_s\in P$ and the classes of the $p_i$ are a basis of the $k$-vector space $P/\fn P$, then $p_1,\dots,p_s$ is a basis of $P$.
\end{lemma}

\begin{proof}
By Nakayama's lemma the $p_i$ generate $P$. Suppose that $\sum_ic_ip_i=0$ with $c_i\in V$ not all zero, and choose $j$ such that $v(c_j)$ is least. Then $c_i/c_j\in V$ for all $i$, and $c_j\cdot\sum_i(c_i/c_j)p_i=0$. As $P$ is torsion-free, $\sum_i(c_i/c_j)p_i=0$, a relation in which the coefficient of $p_j$ is one. This contradicts the independence of the classes of the $p_i$ in $P/\fn P$.
\end{proof}

A submodule $Y$ of $V^n$ has a \emph{saturation} $\Sat(Y)=LY\cap V^n$, where $LY\subseteq L^n$ is the $L$-vector space spanned by $Y$.

\begin{lemma}\label{lem:sat}
Let $Y$ be a submodule of $V^n$. Then $\Sat(Y)$ is a direct summand of $V^n$, free of rank $\dim_LLY$, and its image $\res(\Sat(Y))$ in $k^n$ is a $k$-subspace of dimension $\dim_LLY$.
\end{lemma}

\begin{proof}
The module $V^n/\Sat(Y)$ is a submodule of $L^n/LY$, so it is torsion-free; it is finitely generated, hence free by Lemma~\ref{lem:vfree}, of rank $n-\dim_LLY$. So the sequence $0\to\Sat(Y)\to V^n\to V^n/\Sat(Y)\to0$ splits, $\Sat(Y)$ is free of rank $\dim_LLY$, and the map $\Sat(Y)\otimes_Vk\to k^n$, whose image is $\res(\Sat(Y))$, is injective.
\end{proof}

\begin{lemma}\label{lem:lattice}
Let $S$ be a ring, $N$ a finitely generated $S$-module, and $\sigma\colon S\to V$ a homomorphism to a valuation ring with field of fractions $L$. Put $N_L=N\otimes_SL$, let $\iota\colon N\to N_L$ be the canonical map, and let $P\subseteq N_L$ be the $V$-submodule generated by $\iota(N)$. Then $P$ is a free $V$-module of rank $s=\dim_LN_L$, and there are $n_1,\dots,n_s\in N$ such that $\iota(n_1),\dots,\iota(n_s)$ is a basis of $P$. For $c\in S$ and $n\in N$ we have $\iota(cn)=\sigma(c)\,\iota(n)$.
\end{lemma}

\begin{proof}
If a finite set generates $N$ over $S$, its image generates $P$ over $V$, because $\iota(cn)=\sigma(c)\iota(n)$. So $P$ is finitely generated, it is torsion-free as a submodule of an $L$-vector space, and it spans $N_L$ over $L$; by Lemma~\ref{lem:vfree} it is free of rank $s$. The vector space $P/\fn P$ is spanned by the classes of the elements of $\iota(N)$; choose $n_1,\dots,n_s\in N$ whose classes form a basis and apply Lemma~\ref{lem:vfree} again.
\end{proof}

In a basis of $P$ taken from $N$ every element of $N$ has coordinates in $V$, and the least value of its coordinates plays the part of a valuation on the module $N$. The idea of computing dimensions by means of the values of a valuation is that of Kaveh and Khovanskii \cite[Section~2]{KK12}; the proof of the next theorem is an argument of this kind.

\subsection{One square root}
For a finitely generated $C$-module $N$ we have
\begin{equation}\label{eq:muC}
\mu_C(N)=\dim_\kappa N/\fm_CN=\mu_R(N)-\dim_\kappa t\cdot(N/\fm N),
\end{equation}
where $t\cdot(N/\fm N)$ is the image of multiplication by $t$ on the $\kappa$-vector space $N/\fm N$.

\begin{theorem}\label{thm:oneroot}
Let $(R,\fm,\kappa)$ be a local ring, $f\in\fm$ and $C=R[t]/(t^2-f)$. Let $\sigma\colon C\to V$ be a homomorphism to a valuation ring with field of fractions $L$, such that
\begin{equation}\label{eq:hypone}
\sigma(t)\ne0\qquad\text{and}\qquad v(\sigma(c))>v(\sigma(t))\ \text{ for all }c\in\fm.
\end{equation}
Then for every finitely generated $C$-module $N$,
\[
\dim_\kappa t\cdot(N/\fm N)\ge\dim_L(N\otimes_CL),\qquad\text{that is,}\qquad\mu_C(N)\le\mu_R(N)-\dim_L(N\otimes_CL).
\]
\end{theorem}

\begin{proof}
Let $P$ be the $V$-submodule of $N\otimes_CL$ generated by the image of $N$, and choose $n_1,\dots,n_s\in N$ as in Lemma~\ref{lem:lattice}, so that $p_i=\iota(n_i)$ is a basis of $P$ and $s=\dim_L(N\otimes_CL)$. Put $u=\sigma(t)$. We claim that the classes of $tn_1,\dots,tn_s$ in $N/\fm N$ are linearly independent over $\kappa$. Let $c_1,\dots,c_s\in R$ with $\sum_ic_itn_i\in\fm N$. Applying $\iota$ we get
\[
\sum_i\sigma(c_i)\,u\,p_i\in\sum_{c\in\fm}\sigma(c)P,
\]
and the right side consists of elements all of whose coordinates in the basis $p_1,\dots,p_s$ are finite sums of multiples of elements $\sigma(c)$, $c\in\fm$. By \eqref{eq:hypone} such a coordinate has a value greater than $v(u)$. Hence $v(\sigma(c_i))+v(u)>v(u)$, so $\sigma(c_i)$ is not a unit of $V$, and therefore $c_i\in\fm$ for all $i$. This proves the claim, and the theorem follows from \eqref{eq:muC}.
\end{proof}

Let $\gamma\colon C\to C$ be the automorphism of $R$-algebras with $\gamma(t)=-t$. If $\sigma$ satisfies \eqref{eq:hypone}, so does $\sigma\circ\gamma$.

\begin{lemma}\label{lem:quadalg}
Let $F\subseteq L$ be fields, $\phi\in F$, and $u\in L$ with $u^2=\phi$. Put $F_1=F(u)$ and $\Lambda=F[t]/(t^2-\phi)$, and let $\pi_+,\pi_-\colon\Lambda\to F_1$ be the homomorphisms of $F$-algebras with $t\mapsto u$ and $t\mapsto-u$. For every finite-dimensional $\Lambda$-module $N_0$,
\[
\dim_{F_1}(N_0\otimes_{\Lambda,\pi_+}F_1)+\dim_{F_1}(N_0\otimes_{\Lambda,\pi_-}F_1)\ \ge\ \dim_FN_0.
\]
\end{lemma}

\begin{proof}
If $u\notin F$, then $t^2-\phi$ is irreducible over $F$, the maps $\pi_\pm$ are isomorphisms, and both dimensions are $\dim_\Lambda N_0=\frac12\dim_FN_0$. If $u\in F$ and $u\ne-u$, then $\Lambda=F\times F$ by $(\pi_+,\pi_-)$, so $N_0=N_+\times N_-$, the two tensor products are $N_+$ and $N_-$, and their dimensions add up to $\dim_FN_0$. If $u\in F$ and $u=-u$, then $\Lambda=F[\epsilon]$ with $\epsilon=t-u$ and $\epsilon^2=0$, and both tensor products are $N_0/\epsilon N_0$, of dimension at least $\frac12\dim_FN_0$ because $\epsilon N_0$ is contained in the kernel of $\epsilon$.
\end{proof}

\begin{lemma}\label{lem:ranks}
Suppose that $R$ is a domain, and let $N$ be a finitely generated $C$-module with $r=\rank_RN$. For every homomorphism $\sigma\colon C\to V$ to a valuation ring with field of fractions $L$,
\[
\dim_L(N\otimes_{C,\sigma}L)+\dim_L(N\otimes_{C,\sigma\circ\gamma}L)\ \ge\ r.
\]
\end{lemma}

\begin{proof}
Let $\fq$ be the kernel of $R\to V$ and $F\subseteq L$ the field of fractions of $R/\fq$. The $F$-vector space $N_F=N\otimes_RF$ has dimension $\mu_{R_\fq}(N_\fq)\ge r$. It is a module over $\Lambda=C\otimes_RF=F[t]/(t^2-\bar f)$, where $\bar f$ is the image of $f$ in $F$, and with $u=\sigma(t)$ and the notation of Lemma~\ref{lem:quadalg} we have $N\otimes_{C,\sigma}L=(N_F\otimes_{\Lambda,\pi_+}F_1)\otimes_{F_1}L$ and $N\otimes_{C,\sigma\circ\gamma}L=(N_F\otimes_{\Lambda,\pi_-}F_1)\otimes_{F_1}L$.
\end{proof}

\begin{corollary}\label{cor:oneroot}
Let $R$ be a domain, and suppose that there is a homomorphism $\sigma\colon C\to V$ to a valuation ring which satisfies \eqref{eq:hypone}. Then $\mu_C(N)\le\mu_R(N)-\frac12\rank_RN$ for every finitely generated $C$-module $N$. If moreover $R$ is complete of dimension $d$ with perfect residue field of characteristic $p$, then $h_q(C)-q^d\le2\,(h_q(R)-q^d)$ for every $q=p^e$.
\end{corollary}

\begin{proof}
Apply Theorem~\ref{thm:oneroot} to $\sigma$ and to $\sigma\circ\gamma$; by Lemma~\ref{lem:ranks} one of the two dimensions is at least $\frac12\rank_RN$. For the second statement take $N=\Fe C$. As an $R$-module it is isomorphic to $(\Fe R)^2$, so $\mu_R(N)=2\,h_q(R)$ and $\rank_RN=2q^d$ by \eqref{eq:mufrk} and Lemma~\ref{lem:kunz}, and $\mu_C(N)=h_q(C)$ because the residue field of $C$ is perfect.
\end{proof}

\subsection{Two square roots}
In the rest of this section $(R,\fm,\kappa)$ is a local ring which contains a field mapping isomorphically onto its residue field; we identify this field with $\kappa$.

\begin{theorem}\label{thm:tworoots}
Let $V$ be a valuation ring with field of fractions $L$, and let $\sigma_1,\sigma_2\colon C\to V$ be homomorphisms which agree on $\kappa$, such that
\begin{align}
&\sigma_1(t)=\sigma_2(t)=:u\ne0\quad\text{and}\quad v(\sigma_i(c))>v(u)\ \text{ for all }c\in\fm,\ i=1,2;\label{eq:hyp1}\\
&\delta:=\sigma_1(g)-\sigma_2(g)\ne0\quad\text{and}\quad\sigma_1(c)-\sigma_2(c)\in\delta V\ \text{ for all }c\in R.\label{eq:hyp2}
\end{align}
Then for every finitely generated $B$-module $M$,
\[
2\,\mu_B(M)\le\mu_C(M)+\mu_R(M)-m_1-m_2,\qquad\text{where}\quad m_i=\dim_L(M\otimes_{C,\sigma_i}L).
\]
If $R$ is a domain, then
\[
2\,\mu_B(M)\le\mu_C(M)+\mu_R(M)-\rank_RM\qquad\text{and}\qquad\mu_B(M)\le\mu_R(M)-\tfrac34\rank_RM.
\]
\end{theorem}

Nothing is assumed about the values of $\sigma_i(g)$, the rings $C$ and $B$ need not be domains, and the $\sigma_i$ need not be injective.

\begin{corollary}\label{cor:tworootsHK}
Suppose in addition that $R$ is a complete domain of dimension $d$ with perfect residue field of characteristic $p>0$. Then for every $q=p^e$,
\[
h_q(B)-q^d\le h_q(C)-q^d+2\bigl(h_q(R)-q^d\bigr)\qquad\text{and}\qquad h_q(B)-q^d\le4\bigl(h_q(R)-q^d\bigr).
\]
\end{corollary}

\begin{proof}
Apply the theorem to the $B$-module $M=\Fe B$. Since $1,t,z,tz$ is a basis of $B$ over $R$ and $1,z$ is a basis of $B$ over $C$, we have $M\cong(\Fe R)^4$ as an $R$-module and $M\cong(\Fe C)^2$ as a $C$-module. So $\mu_R(M)=4\,h_q(R)$ and $\rank_RM=4q^d$ by \eqref{eq:mufrk} and Lemma~\ref{lem:kunz}. The rings $C$ and $B$ are local with the perfect residue field $\kappa$, so $\mu_C(M)=2\,h_q(C)$ and $\mu_B(M)=h_q(B)$.
\end{proof}

The proof of Theorem~\ref{thm:tworoots} occupies the rest of this subsection. We fix a finitely generated $B$-module $M$ and put $a=\mu_C(M)$, $b=\mu_B(M)$ and $h=\mu_R(M)$. Choose a surjection $\pi\colon C^a\to M$ of $C$-modules and let $W$ be its kernel. Since $a$ is minimal, $W\subseteq\fm_CC^a$. As a $\kappa$-vector space $C=\kappa\oplus\kappa t\oplus\fm C$, so every $w\in\fm_CC^a$ can be written uniquely as
\[
w=t\,d(w)+r(w),\qquad d(w)\in\kappa^a,\quad r(w)\in\fm C^a.
\]
Let $D=\{d(w)\mid w\in W\}\subseteq\kappa^a$, $e=\dim_\kappa D$, and $W_\fm=W\cap\fm C^a$. Then
\begin{equation}\label{eq:hae}
h=2a-e,
\end{equation}
because $M/\fm M=C^a/(W+\fm C^a)$, and the image of $W$ in $C^a/\fm C^a=\kappa^a\oplus t\kappa^a$ is $tD$. Let $Z$ be an $a\times a$ matrix over $C$ which lifts multiplication by $z$, that is, $\pi(Zx)=z\,\pi(x)$ for $x\in C^a$. Then the matrix $F=Z^2-g\cdot1$ maps $C^a$ into $W$, because $z^2=g$ on $M$. Write
\[
Z=Z_0+tZ_1+Z_\fm,\qquad Z_0,Z_1\in\Mat_a(\kappa),\quad Z_\fm\in\Mat_a(\fm C).
\]

\begin{lemma}\label{lem:Z0}
\begin{enumerate}
\item[\textup{(1)}] $Z_0^2=0$ and $b=\dim_\kappa\ker Z_0$.
\item[\textup{(2)}] For $\xi\in\kappa^a$ we have $F\xi\equiv t\,(Z_0Z_1+Z_1Z_0)\,\xi$ modulo $\fm C^a$.
\item[\textup{(3)}] Let $H=\{\xi\in\ker Z_0\mid Z_0Z_1\xi=0\}$. Then $F\xi\in W_\fm$ for $\xi\in H$, and $\dim_\kappa H\ge b-\dim_\kappa(Z_0\kappa^a\cap D)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $Z_0$ is the matrix of multiplication by $z$ on $M/\fm_CM=\kappa^a$. Its square is the matrix of multiplication by $g\in\fm$, which is zero, and $b=\dim_\kappa M/\fm_BM=a-\rank Z_0$. (2) Expand $Z^2$; all terms other than $Z_0^2=0$ and $t\,(Z_0Z_1+Z_1Z_0)$ have entries in $\fm C$, since $t^2=f\in\fm$, and so has $g\cdot1$. (3) Let $\xi\in\ker Z_0$. By (2), and because $F\xi\in W$, we have $d(F\xi)=Z_0Z_1\xi$, a vector in $Z_0\kappa^a\cap D$. So $H$ is the kernel of the linear map $\xi\mapsto Z_0Z_1\xi$ from $\ker Z_0$ to $Z_0\kappa^a\cap D$, and for $\xi\in H$ we have $d(F\xi)=0$, that is, $F\xi\in W_\fm$.
\end{proof}

\begin{lemma}\label{lem:count}
Let $k$ be an extension field of $\kappa$ and let $X\subseteq k^a$ be a $k$-subspace such that $D\subseteq X$ and $H\subseteq Z_0k^a+X$. Then $2b-a\le\dim_kX$.
\end{lemma}

\begin{proof}
Let $n=\dim_\kappa(Z_0\kappa^a\cap D)$. The space $Z_0k^a$ has dimension $a-b$ and meets $X$ in a space of dimension at least $n$. Hence, by Lemma~\ref{lem:Z0}(3), $b-n\le\dim_\kappa H\le\dim_k(Z_0k^a+X)\le(a-b)+\dim_kX-n$.
\end{proof}

So the theorem will follow once we have found a space $X$ as in the lemma, of dimension at most $h-m_1-m_2$. We apply $\sigma_1$ and $\sigma_2$ to vectors and matrices entry by entry, and write $\partial x=\sigma_1(x)-\sigma_2(x)$. By \eqref{eq:hyp1} we have $\partial t=0$, so \eqref{eq:hyp2} gives $\partial c\in\delta V$ for every $c\in C$. The value of $u$ is positive, because $v(u^2)=v(\sigma_i(f))>v(u)$. So the elements $\sigma_i(c)$, $c\in\fm_C$, lie in $\fn$, and the elements $\sigma_i(c)$, $c\in\fm C$, lie in $u\fn$. The field $\kappa$ is embedded in $V$ and in $k=V/\fn$ by $\sigma_1=\sigma_2$, and we regard vectors and matrices over $\kappa$ as vectors and matrices over $V$ and over $k$. For $i=1,2$ let $W_i\subseteq V^a$ be the $V$-submodule generated by $\sigma_i(W)$, and put
\[
\rho_i=\dim_LLW_i=a-m_i;
\]
the second equality holds because $M\otimes_{C,\sigma_i}L=L^a/L\sigma_i(W)$.

\begin{lemma}\label{lem:DinSat}
$D\subseteq\res(\Sat(W_i))$ for $i=1,2$.
\end{lemma}

\begin{proof}
For $w\in W$ the vector $\sigma_i(w)/u=d(w)+\sigma_i(r(w))/u$ lies in $V^a$, hence in $\Sat(W_i)$, and its residue is $d(w)$.
\end{proof}

For $w\in W_\fm$ the vector $\partial w/\delta$ lies in $V^a$. Let $X\subseteq k^a$ be the $k$-subspace spanned by $D$ and by the vectors $\res(\partial w/\delta)$, $w\in W_\fm$.

\begin{lemma}\label{lem:dimX}
$\dim_kX\le\rho_1+\rho_2-e$.
\end{lemma}

\begin{proof}
After a $\kappa$-linear change of the generators of $M$ we may assume that $D=\kappa^e\oplus0\subseteq\kappa^e\oplus\kappa^{a-e}$. We write vectors with $a$ entries accordingly as $x=(x_I,x_{II})$, where $x_I$ consists of the first $e$ entries. Then there is an $a\times e$ matrix $\Omega$ whose columns lie in $W$ and which has the form
\[
\Omega=\begin{pmatrix}A\\ \Omega_\fm\end{pmatrix},\qquad A=t\cdot1+A_\fm,\quad A_\fm\in\Mat_e(\fm C),\quad\Omega_\fm\in\Mat_{(a-e)\times e}(\fm C).
\]
The matrix $\sigma_i(A)=u\,(1+\sigma_i(A_\fm)/u)$ is the product of $u$ and a matrix which is invertible over $V$; so it is invertible over $L$, and $u\,\sigma_i(A)^{-1}$ has entries in $V$. Hence the matrix $\Theta_i=\sigma_i(\Omega_\fm)\,\sigma_i(A)^{-1}$ has entries in $\fn$, and the columns of $\sigma_i(\Omega)\,\sigma_i(A)^{-1}=\binom{1}{\Theta_i}$ lie in $LW_i\cap V^a=\Sat(W_i)$.

Let $Y_i=\{x_{II}\in V^{a-e}\mid(0,x_{II})\in\Sat(W_i)\}$. The space $LW_i$ contains $0\oplus LY_i$ and the span of the $e$ columns of $\binom1{\Theta_i}$, and these two spaces meet in zero; so $\dim_LLY_i\le\rho_i-e$. For $x=(x_I,x_{II})\in\Sat(W_i)$ we have $(0,x_{II}-\Theta_ix_I)=x-\binom1{\Theta_i}x_I\in\Sat(W_i)$, so that $x_{II}-\Theta_ix_I\in Y_i$.

Now let $w=(w_I,w_{II})\in W_\fm$ and put $y_i=\sigma_i(w_{II})-\Theta_i\,\sigma_i(w_I)\in Y_i$ for $i=1,2$. Then
\begin{equation}\label{eq:y1y2}
y_1-y_2=\partial w_{II}-(\Theta_1-\Theta_2)\,\sigma_1(w_I)-\Theta_2\,\partial w_I.
\end{equation}
The last term has entries in $\delta\fn$. Further
\[
\Theta_1-\Theta_2=\partial\Omega_\fm\cdot\sigma_1(A)^{-1}-\Theta_2\cdot\partial A\cdot\sigma_1(A)^{-1},
\]
and here $\partial\Omega_\fm$ and $\partial A$ have entries in $\delta V$, the matrix $\sigma_1(A)^{-1}$ has entries in $u^{-1}V$, and $\Theta_2$ has entries in $V$. So $\Theta_1-\Theta_2$ has entries in $(\delta/u)V$. The entries of $\sigma_1(w_I)$ lie in $u\fn$, because $w\in\fm C^a$. Hence the middle term of \eqref{eq:y1y2} has entries in $\delta\fn$ as well, and
\[
\res\bigl((y_1-y_2)/\delta\bigr)=\res(\partial w_{II}/\delta).
\]
The vector $(y_1-y_2)/\delta$ lies in $\Sat(Y_1+Y_2)$, and by Lemma~\ref{lem:sat} the residues of the elements of this module form a subspace of $k^{a-e}$ of dimension at most $(\rho_1-e)+(\rho_2-e)$. This subspace contains the image of $X$ under the projection $k^a\to k^{a-e}$, whose kernel $k^e\oplus0$ is the span of $D$. Therefore $\dim_kX\le e+(\rho_1-e)+(\rho_2-e)$.
\end{proof}

\begin{lemma}\label{lem:HinX}
$H\subseteq Z_0k^a+X$.
\end{lemma}

\begin{proof}
Let $\xi\in H$. Then $w=F\xi\in W_\fm$ by Lemma~\ref{lem:Z0}(3), so $\res(\partial w/\delta)\in X$. Since $\sigma_1$ and $\sigma_2$ agree on $\kappa$, we have $\sigma_1(\xi)=\sigma_2(\xi)=\xi$ and
\[
\partial w=\bigl(\sigma_1(Z)^2-\sigma_2(Z)^2\bigr)\xi-\delta\,\xi=\sigma_1(Z)\,(\partial Z)\,\xi+(\partial Z)\,\sigma_2(Z)\,\xi-\delta\,\xi.
\]
The matrix $\partial Z/\delta$ has entries in $V$. The matrix $\sigma_1(Z)$ is congruent to $Z_0$ modulo $\fn$, and the vector $\sigma_2(Z)\xi=\sigma_2(tZ_1+Z_\fm)\xi$ has entries in $\fn$, because $Z_0\xi=0$. Dividing by $\delta$ and taking residues we get $\res(\partial w/\delta)=Z_0\xi'-\xi$ with $\xi'=\res\bigl((\partial Z/\delta)\,\xi\bigr)\in k^a$. Hence $\xi=Z_0\xi'-\res(\partial w/\delta)\in Z_0k^a+X$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:tworoots}]
The space $X$ contains $D$, and $H\subseteq Z_0k^a+X$ by Lemma~\ref{lem:HinX}. By Lemmas~\ref{lem:count} and~\ref{lem:dimX} and by \eqref{eq:hae},
\[
2b-a\le\dim_kX\le\rho_1+\rho_2-e=(a-m_1)+(a-m_2)-(2a-h)=h-m_1-m_2.
\]
This is the first statement. Let $R$ be a domain and $r=\rank_RM$. The hypotheses also hold for $\sigma_1\circ\gamma$ and $\sigma_2\circ\gamma$, with $-u$ in place of $u$; let $\tilde m_1,\tilde m_2$ be the corresponding dimensions. By Lemma~\ref{lem:ranks}, $m_i+\tilde m_i\ge r$ for $i=1,2$. So $m_1+m_2\ge r$ or $\tilde m_1+\tilde m_2\ge r$, and $2b\le a+h-r$. Finally $a\le h-\frac r2$ by Corollary~\ref{cor:oneroot}, and the two inequalities together give $b\le h-\frac34r$.
\end{proof}

\subsection{Remarks and examples}

\begin{remark}\label{rem:mean}
Let $R$ be a domain. For a finitely generated $B$-module $M$ write
\[
\epsilon_R=\mu_R(M)-\rank_RM,\qquad\epsilon_C=\mu_C(M)-\tfrac12\rank_RM,\qquad\epsilon_B=\mu_B(M)-\tfrac14\rank_RM.
\]
Corollary~\ref{cor:oneroot} says that $\epsilon_C\le\epsilon_R$, and Theorem~\ref{thm:tworoots} says that $\epsilon_B\le\frac12(\epsilon_C+\epsilon_R)$. By the valuative criterion of integral dependence \cite[Section~6.8]{HS06}, a homomorphism $\sigma$ as in Theorem~\ref{thm:oneroot} exists if and only if $f$ is not integral over $\fm^2$. In the same way, the theorem can be applied to the extension $C\subset B$, with $z$ in place of $t$, if and only if $g$ is not integral over the ideal $fR+\fm^2$ of $R$: the ideals $\fm_C^2$ and $(fR+\fm^2)C$ have the same integral closure, because $(tc)^2=fc^2$ for $c\in\fm$. If both conditions hold and $C$ is a domain, then two applications of Corollary~\ref{cor:oneroot} give $\epsilon_B\le\epsilon_C\le\epsilon_R$. This simpler argument is not available for the pairs $f,g$ which occur in Section~\ref{sec:comparison} (Example~\ref{ex:needstwo}), and the inequality $\epsilon_B\le\epsilon_C$ can fail under the hypotheses of Theorem~\ref{thm:tworoots} (Example~\ref{ex:secondfails}). Some hypothesis on $f$ and $g$ is needed for \eqref{eq:excess4}: for $R=\kappa\ps{x,y}$, $f=xy$ and $g=x+y$ the ring $B\cong\kappa\ps{y,t,z}/(t^2-y(z^2-y))$ is not regular, so that $h_q(B)>q^2$ for $q>1$ by the theorem of Kunz \cite{Kun69}.
\end{remark}

\begin{example}\label{ex:conetworoots}
Let $p$ be odd and $R=\kappa\ps{x_1,x_2,y}/(y^2-x_1x_2)$, and take $f=x_1$ and $g=y$. Then $C=\kappa\ps{t,x_2,y}/(y^2-t^2x_2)$ and $B=\kappa\ps{t,x_2,z}/(z^4-t^2x_2)$. Let $V$ be the valuation ring of the order valuation of the field of fractions of $\kappa\ps{s_1,s_2}$, and let $\sigma_1,\sigma_2\colon C\to V$ be the two homomorphisms with $t\mapsto s_1$, $x_2\mapsto s_2^2$, $y\mapsto\pm s_1s_2$. Then $u=s_1$ has value one and every element of $\fm$ has value at least two, so \eqref{eq:hyp1} holds. An element of $R$ has the form $c_0(x)+c_1(x)\,y$, and the difference of its two images is $2c_1(s_1^2,s_2^2)\,s_1s_2$, a multiple of $\delta=2s_1s_2$; so \eqref{eq:hyp2} holds. Since $h_q(R)=\frac12(3q^2-1)$ by \eqref{eq:An}, Corollary~\ref{cor:tworootsHK} gives $h_q(B)\le3q^2-2$. In fact $\eHK(B)=\frac52$: the ring $B$ is isomorphic to the subring $\kappa\ps{a^2,b^4,ab}$ of $T=\kappa\ps{a,b}$, over which $T$ has rank two, and $\len(T/\fm_B^{[q]}T)=5q^2$.
\end{example}

\begin{example}\label{ex:secondfails}
Let $p$ be odd, $R=\kappa\ps{x_1,x_2,y}/(y^2-x_1^4-x_2^4)$, $f=x_1$ and $g=y$. Here $g$ is integral over $\fm^2$, and
\[
C=\kappa\ps{t,x_2,y}/(y^2-t^8-x_2^4),\qquad B=\kappa\ps{t,x_2,z}/(z^4-t^8-x_2^4).
\]
The two homomorphisms $\sigma_1,\sigma_2\colon C\to\kappa\ps{s}$ with $t\mapsto s$, $x_2\mapsto0$ and $y\mapsto\pm s^4$ satisfy \eqref{eq:hyp1} and \eqref{eq:hyp2}, with $u=s$ and $\delta=2s^4$. The numbers $h_q-q^2$ for the three rings are
\[
\begin{array}{c|cccc}
q&5&7&9&11\\\hline
R&24&49&81&121\\
C&25&49&81&121\\
B&60&126&207&300
\end{array}
\]
For each of these $q$ the number for $B$ is more than twice the number for $C$, so $\epsilon_B\le\epsilon_C$ fails for $M=\Fe B$; and it is at most the sum of the number for $C$ and twice the number for $R$, as Corollary~\ref{cor:tworootsHK} asserts. For the modules $M=\fm_B^k$ with $3\le k\le7$ and $p=5$ one finds $\mu_B(M)=\mu_C(M)=4k-2$ and $\mu_R(M)=4k+2$, so that $\epsilon_B=4k-3$ is equal to $\frac12(\epsilon_C+\epsilon_R)$: the inequality of Theorem~\ref{thm:tworoots} cannot be improved.
\end{example}

\section{Comparison with a complete intersection}\label{sec:comparison}

\begin{theorem}\label{thm:comparison}
Let $(R,\fm,\kappa)$ be a complete normal local domain of characteristic $p>0$ and dimension $d\ge3$ with algebraically closed residue field, and suppose that $R$ is regular in codimension two and is not a hypersurface. Put $K=\kappa\ls{w}$. Then there are elements $f_0,g_0\in\fm$, and elements $f,g$ in the square of the maximal ideal of the power series ring $K\ps{s_1,\dots,s_d}$, such that the rings
\[
B_0=R[t,z]/(t^2-f_0,\ z^2-g_0)\qquad\text{and}\qquad B'=K\ps{s_1,\dots,s_d,t,z}/(t^2-f,\ z^2-g)
\]
satisfy, for every $q=p^e$,
\begin{equation}\label{eq:sandwich}
h_q(B')\ \le\ h_q(B_0)\ \le\ q^d+4\bigl(h_q(R)-q^d\bigr).
\end{equation}
Consequently, for every $q$,
\[
\frac{h_q(R)}{q^d}-1\ge\frac14\Bigl(\frac{h_q(B')}{q^d}-1\Bigr),\qquad\text{and}\qquad\eHK(R)-1\ge\frac14\bigl(\eHK(B')-1\bigr).
\]
\end{theorem}

The ring $B'$ is a complete intersection of dimension $d$ and embedding dimension $d+2$ over the field $K$. We fix $R$ as in the theorem for the rest of this section. The elements $f_0$ and $g_0$ are constructed in \S\S\ref{ss:embeddings}--\ref{ss:fg}; the order of the choices matters.

\subsection{A parameter ring, two embeddings, and the element \texorpdfstring{$y$}{y}}\label{ss:embeddings}
Choose $x_1,\dots,x_d\in\fm$ as in Lemma~\ref{lem:choose}: they are part of a minimal system of generators of $\fm$, they generate a reduction $Q=(x_1,\dots,x_d)R$ of $\fm$, and $\Frac R$ is separable over the fraction field of the parameter ring $A=\kappa\ps{x_1,\dots,x_d}$. Let $v$ be the order valuation of $\Frac A$: the value of a nonzero power series is the degree of its initial form. Let $L$ be an algebraic closure of $\Frac A$. The valuation ring of $v$ is dominated by a valuation ring of $L$ \cite[Theorem~10.2]{Mat86}, so $v$ extends to a valuation of $L$, which we also denote by $v$. In an equation of algebraic dependence of a nonzero element $\xi\in L$ over $\Frac A$ two terms must have the same least value, and so some positive multiple of $v(\xi)$ is an integer. Thus $v$ has values in $\QQ$. We write $\cO$ for the valuation ring of $v$ in $L$.

\begin{lemma}\label{lem:orderone}
Let $\tau\colon\Frac R\to L$ be an embedding of fields which restricts to the inclusion on $A$. Then $\tau(R)\subseteq\cO$, and $\min_{a\in\fm}v(\tau(a))=1$.
\end{lemma}

\begin{proof}
The ring $A$ is contained in $\cO$, and $\tau(R)$ is integral over it; a valuation ring is integrally closed. For a nonzero ideal $J$ of $R$ let $v(J)$ be the least value of $v\circ\tau$ on a finite set of generators of $J$. It is the least value on all of $J$, and $v(JJ')=v(J)+v(J')$. Since $v(Q)=1$, applying $v$ to the equation $\fm^{l+1}=Q\,\fm^l$ gives $(l+1)\,v(\fm)=1+l\,v(\fm)$, that is, $v(\fm)=1$.
\end{proof}

The degree $[\Frac R:\Frac A]$ is at least two: otherwise $R=A$, because $R$ is integral over the normal domain $A$, and $R$ would be regular. By separability there are two distinct embeddings
\[
\tau_1,\tau_2\colon\Frac R\longrightarrow L
\]
which restrict to the inclusion on $\Frac A$. Complete $x_1,\dots,x_d$ to a minimal system of generators of $\fm$ by elements $y_1,\dots,y_c$; here $c\ge1$ because $R$ is not regular.

\begin{lemma}\label{lem:leastdiff}
Put $\Delta=\min_jv(\tau_1y_j-\tau_2y_j)$. Then $\Delta<\infty$, and $v(\tau_1a-\tau_2a)\ge\Delta$ for every $a\in R$. Moreover, there is a proper $\kappa$-subspace of $\kappa^c$ such that $v(\tau_1y-\tau_2y)=\Delta$ for every $y=\sum_jb_jy_j$ whose coefficient vector $(b_1,\dots,b_c)$ lies outside it.
\end{lemma}

\begin{proof}
Write $a=G(x,y)$ with a power series $G$ over $\kappa$ in $d+c$ variables. If $G$ is a polynomial, then $G(x,\tau_1y)-G(x,\tau_2y)$ is a linear combination of the differences $\tau_1y_j-\tau_2y_j$ with coefficients in $\cO$, since $\tau_1$ and $\tau_2$ agree on the $x_i$ and $\tau_i(R)\subseteq\cO$. In general, the part of $G$ of degree at least $m$ gives an element of $\fm^m$, whose image under either embedding has value at least $m$ by Lemma~\ref{lem:orderone}. Hence $v(\tau_1a-\tau_2a)\ge\min(\Delta,m)$ for every $m$. If $\Delta$ were infinite, the two embeddings would agree on $R$; so $\Delta$ is finite, and the inequality follows. For the last statement, let $\varepsilon_j=\tau_1y_j-\tau_2y_j$, choose $j_0$ with $v(\varepsilon_{j_0})=\Delta$, and let $\bar\varepsilon_j$ be the image of $\varepsilon_j/\varepsilon_{j_0}\in\cO$ in the residue field of $\cO$, which contains $\kappa$. Then $v(\tau_1y-\tau_2y)=\Delta$ unless $\sum_jb_j\bar\varepsilon_j=0$, and this is a nontrivial $\kappa$-linear condition on $(b_j)$ because $\bar\varepsilon_{j_0}=1$.
\end{proof}

We fix an element $y=\sum_jb_jy_j$ with $v(\tau_1y-\tau_2y)=\Delta$. Then $x_1,\dots,x_d,y$ are part of a minimal system of generators of $\fm$. The element $y$ has been chosen using only $A$ and the two embeddings; it must be chosen before the prime ideal of the next step, which depends on it.

\subsection{A prime of dimension one}\label{ss:prime}
The minimal polynomial of $y$ over $\Frac A$ is monic with coefficients in the normal domain $A$, and its other coefficients lie in the maximal ideal of $A$, because $A[y]$ is a local ring whose maximal ideal contains $y$. So $A[y]$ is the quotient of the regular ring $A\ps{Y}$ by one element. Since $R$ is not a hypersurface, $R\ne A[y]$. By Theorem~\ref{thm:ram} there is a prime ideal $P$ of $R$ such that $\dim R/P=1$, the ring $R_P$ is regular, and the images of $dx_1,\dots,dx_d,dy$ in $\Omega_R\otimes_R\kappa(P)$ span a subspace of dimension at most $d-1$. The ring $R/P$ is a complete local domain of dimension one with residue field $\kappa$. Its normalization is a finitely generated $R/P$-module \cite[Tag~032W]{Stacks}, and it is local; so it is a complete discrete valuation ring whose residue field is a finite extension of the algebraically closed field $\kappa$. The image of $\kappa\subset R$ is therefore a coefficient field of this discrete valuation ring, which is then the power series ring $\kappa\ps{w}$ in a uniformizing parameter $w$. Let
\[
a\colon R\longrightarrow R/P\subseteq\kappa\ps{w}
\]
be the resulting homomorphism. It is a local homomorphism of $\kappa$-algebras with kernel $P$.

\subsection{The elements \texorpdfstring{$f$}{f} and \texorpdfstring{$g$}{g}}\label{ss:fg}
Put $S=R\ps{w}$, a complete local domain of dimension $d+1$, and let
\[
\tilde a\colon S\longrightarrow\kappa\ps{w},\qquad\sum_ir_iw^i\longmapsto\sum_ia(r_i)\,w^i,
\]
be the homomorphism of $\kappa\ps{w}$-algebras which extends $a$. Let $\fP$ be its kernel, and let $K=\kappa\ls{w}$.

\begin{lemma}\label{lem:primeP}
\begin{enumerate}
\item[\textup{(1)}] $S/\fP\cong\kappa\ps{w}$, and if $l_1,\dots,l_n$ generate $\fm$ then $\fP=\bigl(l_1-a(l_1),\dots,l_n-a(l_n)\bigr)S$.
\item[\textup{(2)}] $\hgt\fP=d$. The field $K$ is contained in $S_\fP$ and maps isomorphically onto the residue field of $S_\fP$.
\item[\textup{(3)}] The map $\partial\colon R\to\fP S_\fP/\fP^2S_\fP$ which sends $r$ to the class of $r-a(r)$ is a $\kappa$-derivation, where $R$ acts on the $K$-vector space $\fP S_\fP/\fP^2S_\fP$ through $a$. The induced $K$-linear map $\Omega_R\otimes_RK\to\fP S_\fP/\fP^2S_\fP$, $dr\otimes1\mapsto\partial(r)$, is surjective.
\item[\textup{(4)}] $S_\fP$ is a regular local ring of dimension $d$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The map $\tilde a$ is the identity on $\kappa\ps{w}\subset S$, so it is surjective. Let $\fP_0$ be the ideal generated by the elements $l_j-a(l_j)$; it is contained in $\fP$. Since $a$ is local, $a(l_j)\in w\,\kappa\ps{w}$, and therefore $S/(\fP_0+wS)=R/(l_1,\dots,l_n)=\kappa$. The ring $S/\fP_0$ is separated in the $w$-adic topology, so it is generated by $1$ as a module over the complete ring $\kappa\ps{w}$, by \cite[Theorem~8.4]{Mat86}. Thus the composite $\kappa\ps{w}\to S/\fP_0\to S/\fP=\kappa\ps{w}$, which is the identity, has a surjective first map; so both maps are isomorphisms and $\fP_0=\fP$.

(2) The ring $S$ is a complete local domain, so $\hgt\fP=\dim S-\dim S/\fP=d$. We have $\kappa\ps{w}\cap\fP=0$; hence the nonzero elements of $\kappa\ps{w}$ are units of $S_\fP$, and the composite $K\to S_\fP\to S_\fP/\fP S_\fP=\Frac(S/\fP)=K$ is the identity.

(3) For $r,r'\in R$,
\[
rr'-a(rr')=\bigl(r-a(r)\bigr)\,r'+a(r)\,\bigl(r'-a(r')\bigr),
\]
and $r'$ acts on $\fP S_\fP/\fP^2S_\fP$ as multiplication by its image $a(r')$ in the residue field. So $\partial$ is a derivation; it vanishes on $\kappa$ because $a$ is a homomorphism of $\kappa$-algebras. Its image contains the classes $\partial(l_j)$ of the elements $l_j-a(l_j)$, which span $\fP S_\fP/\fP^2S_\fP$ by (1).

(4) Since $R_P$ is regular, $\dim_{\kappa(P)}\Omega_R\otimes_R\kappa(P)\le d$ by Lemma~\ref{lem:diff}(2). The homomorphism $R\to K$ factors through $\kappa(P)$, so $\dim_K\Omega_R\otimes_RK\le d$, and the embedding dimension of $S_\fP$ is at most $d$ by (3). As $\dim S_\fP=d$, the ring $S_\fP$ is regular.
\end{proof}

Put $(l_1,\dots,l_{d+1})=(x_1,\dots,x_d,y)$, and let $\mathcal N\subseteq K^{d+1}$ be the kernel of the $K$-linear map
\[
K^{d+1}\longrightarrow\Omega_R\otimes_RK,\qquad(c_1,\dots,c_{d+1})\longmapsto\sum_ic_i\,(dl_i\otimes1).
\]
By the choice of $P$, $\dim_K\mathcal N\ge2$. Let $\Lambda=\mathcal N\cap\kappa\ps{w}^{d+1}$. The module $\kappa\ps{w}^{d+1}/\Lambda$ is a finitely generated torsion-free module over the discrete valuation ring $\kappa\ps{w}$, hence free; so $\Lambda$ is a direct summand of $\kappa\ps{w}^{d+1}$, of rank $\dim_K\mathcal N$, and its image $\ol\Lambda$ in $\kappa^{d+1}=\kappa\ps{w}^{d+1}/w\,\kappa\ps{w}^{d+1}$ is a $\kappa$-subspace of dimension at least two.

\begin{lemma}\label{lem:fg}
Choose a nonzero vector $\bar c^{(1)}\in\ol\Lambda$ whose last coordinate is zero, and a vector $\bar c^{(2)}\in\ol\Lambda$ which is not a multiple of $\bar c^{(1)}$; if the last coordinate of $\bar c^{(2)}$ is not zero, scale it to be $1$. Lift them to elements $c^{(1)},c^{(2)}$ of $\Lambda$, and put
\[
f=\sum_{i=1}^{d+1}c^{(1)}_i(w)\,\bigl(l_i-a(l_i)\bigr),\qquad g=\sum_{i=1}^{d+1}c^{(2)}_i(w)\,\bigl(l_i-a(l_i)\bigr).
\]
Let $f_0,g_0\in R$ be the images of $f,g$ under $S\to S/wS=R$. Then:
\begin{enumerate}
\item[\textup{(1)}] $f$ and $g$ lie in $\fP$ and in $\fP^2S_\fP$;
\item[\textup{(2)}] $f_0$ is a nonzero $\kappa$-linear combination of $x_1,\dots,x_d$;
\item[\textup{(3)}] $g_0$ is either of the form $y+\sum_ib_ix_i$ with $b_i\in\kappa$, or a $\kappa$-linear combination of $x_1,\dots,x_d$ which is not a multiple of $f_0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The elements $l_i-a(l_i)$ lie in $\fP$, and the class of $f$ in $\fP S_\fP/\fP^2S_\fP$ is $\sum_ic^{(1)}_i\partial(l_i)$, the image of $\sum_ic^{(1)}_i(dl_i\otimes1)=0$ under the map of Lemma~\ref{lem:primeP}(3). The same holds for $g$. (2), (3) Since $a(l_i)\in w\,\kappa\ps{w}$, we have $f_0=\sum_i\bar c^{(1)}_il_i$ and $g_0=\sum_i\bar c^{(2)}_il_i$, and the elements $l_1,\dots,l_{d+1}$ are linearly independent over $\kappa$ modulo $\fm^2$.
\end{proof}

\subsection{The lower bound}
With $f$ and $g$ as in Lemma~\ref{lem:fg} put
\[
B=S[t,z]/(t^2-f,\ z^2-g),\qquad B_0=B/wB=R[t,z]/(t^2-f_0,\ z^2-g_0).
\]

\begin{proposition}\label{prop:lower}
\begin{enumerate}
\item[\textup{(1)}] $B$ is a free $S$-module with basis $1,t,z,tz$, and it is a complete local ring with maximal ideal $(\fm,w,t,z)B$ and residue field $\kappa$.
\item[\textup{(2)}] $\fQ=(\fP,t,z)B$ is a prime ideal of $B$, with residue field $K$, and the completion of $B_\fQ$ is isomorphic to
\[
B'=K\ps{s_1,\dots,s_d,t,z}/(t^2-f,\ z^2-g),
\]
where $s_1,\dots,s_d$ is a regular system of parameters of $S_\fP$, and where $f,g$ now denote the images of $f,g$ in the completion $K\ps{s_1,\dots,s_d}$ of $S_\fP$; they lie in $(s_1,\dots,s_d)^2$.
\item[\textup{(3)}] For every $q=p^e$, $q\,h_q(B')\le h_q(B)\le q\,h_q(B_0)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) The equations are monic in $t$ and in $z$, so $B$ is free over $S$ on $1,t,z,tz$. It is complete because it is finite over $S$, and it is local with the stated maximal ideal because $f,g\in\fP\subseteq(\fm,w)S$, so that $B/(\fm,w)B=\kappa[t,z]/(t^2,z^2)$.

(2) A prime of $B$ lying over $\fP$ contains $t^2=f$ and $z^2=g$, hence $t$ and $z$; and $B/(\fP,t,z)B=S/\fP$ is a domain. So $\fQ$ is a prime ideal, the only one lying over $\fP$, with residue field $\Frac(S/\fP)=K$, and $B_\fQ=B\otimes_SS_\fP=S_\fP[t,z]/(t^2-f,z^2-g)$. The ring $S_\fP$ is regular of dimension $d$ with coefficient field $K$ (Lemma~\ref{lem:primeP}), so its completion is $K\ps{s_1,\dots,s_d}$ by Cohen's structure theorem \cite[\S29]{Mat86}. The completion of the finite $S_\fP$-algebra $B_\fQ$ is obtained by base change to it, and this gives $B'$. The elements of $\fP^2S_\fP$ have order at least two in $s_1,\dots,s_d$.

(3) The first inequality is Lemma~\ref{lem:localization} for the prime $\fQ$ of $B$: here $\dim B/\fQ=1$, and $h_q(B_\fQ)=h_q(B')$. For the second, let $\ol B=B/(\fm^{[q]},t^q,z^q)B$. Then $B/\fm_B^{[q]}=\ol B/w^q\ol B$, and each of the $q$ modules $w^i\ol B/w^{i+1}\ol B$, $0\le i<q$, is a homomorphic image of $\ol B/w\ol B=B_0/(\fm,t,z)^{[q]}B_0$, whose length is $h_q(B_0)$.
\end{proof}

Thus $h_q(B')\le h_q(B_0)$: the ring $B$ is a flat family over $\kappa\ps{w}$, the ring $B_0$ is its fiber at $w=0$, and $B'$ is the complete local ring of $B$ at a prime which does not contain $w$.

\subsection{The upper bound}
\begin{proof}[Proof of Theorem~\ref{thm:comparison}]
Let $f_0,g_0$ and $B_0,B'$ be as above. The left inequality of \eqref{eq:sandwich} is Proposition~\ref{prop:lower}(3). The right inequality is \eqref{eq:excess4} for the ring $R$ and the elements $f_0,g_0$. We distinguish the two cases of Lemma~\ref{lem:fg}(3).

Suppose first that $g_0=y+\sum_ib_ix_i$. We apply Theorem~\ref{thm:tworoots}, with the valuation ring $\cO$ of \S\ref{ss:embeddings}. Let $u\in L$ be a square root of the nonzero linear form $f_0$. It is integral over $A$, so $u\in\cO$, and $v(u)=\frac12$. The embeddings $\tau_1,\tau_2$ are the identity on $A$, and they map $R$ into $\cO$ by Lemma~\ref{lem:orderone}. So $\tau_i(f_0)=f_0=u^2$, and there are homomorphisms
\[
\sigma_1,\sigma_2\colon R[t]/(t^2-f_0)\longrightarrow\cO
\]
which restrict to $\tau_1,\tau_2$ on $R$ and send $t$ to $u$. They agree on $\kappa$. Condition \eqref{eq:hyp1} holds because $v(\tau_i(a))\ge1>\frac12$ for every $a\in\fm$, by Lemma~\ref{lem:orderone}. The element $\delta=\tau_1(g_0)-\tau_2(g_0)=\tau_1(y)-\tau_2(y)$ has the finite value $\Delta$, so it is not zero, and $\tau_1(a)-\tau_2(a)\in\delta\,\cO$ for every $a\in R$ by Lemma~\ref{lem:leastdiff} and the choice of $y$. This is condition \eqref{eq:hyp2}. Since $R$ is a complete domain with perfect residue field, Corollary~\ref{cor:tworootsHK} gives $h_q(B_0)-q^d\le4\,(h_q(R)-q^d)$.

Suppose now that $g_0$ is a $\kappa$-linear combination of $x_1,\dots,x_d$ which is not a multiple of $f_0$. Then $f_0$ and $g_0$ are linearly independent $\kappa$-linear combinations of $x_1,\dots,x_d$, and these elements generate a reduction of $\fm$. So Proposition~\ref{prop:twoparams} applies, and \eqref{eq:twoparams} gives the same inequality.

Dividing \eqref{eq:sandwich} by $q^d$ gives the inequality for $h_q(R)$, and the limit $q\to\infty$ gives the last statement, since $\dim B'=d$.
\end{proof}

Both inequalities of \eqref{eq:sandwich} hold for every $q$, and not only in the limit; this is why a bound found at the first Frobenius level of $B'$ gives a bound for $h_q(R)$ at every level in Theorem~\ref{thm:normal}(ii).

\subsection{Examples}

\begin{example}\label{ex:veronese}
Let $p$ be odd and let $R=\kappa\ps{u_1,u_2,u_3}^{(2)}$ be the ring of power series in the monomials of degree two, a normal domain of dimension three which is regular at every prime other than $\fm$ and is not a hypersurface. Put $x_i=u_i^2$ and $A=\kappa\ps{x_1,x_2,x_3}$. Then $\fm^2=Q\fm$, and the extension $\Frac A\subset\Frac R$ is Galois of degree four, generated by the sign changes of the $u_i$. The order valuation of $A$ extends by $v(u_i)=\frac12$. Let $\tau_1$ be the inclusion and let $\tau_2$ be induced by the sign change of $u_1$. The complementary generators of $\fm$ are $u_1u_2,u_1u_3,u_2u_3$, and the differences of their images are $2u_1u_2$, $2u_1u_3$ and $0$. So $\Delta=1$, and we may take $y=u_1u_2$. The differentials $dx_i=2u_i\,du_i$ and $dy=u_1\,du_2+u_2\,du_1$ span a space of dimension at most two exactly at the primes of $T=\kappa\ps{u_1,u_2,u_3}$ which contain $u_3$ or $(u_1,u_2)$. Take $P=(u_1-u_2,u_3)T\cap R$; then $R/P=\kappa\ps{w}$ with $w$ the image of $u_1^2$, the lattice $\Lambda$ is spanned by $(0,0,1,0)$ and $(-\frac12,-\frac12,0,1)$, and Lemma~\ref{lem:fg} gives
\[
f=f_0=x_3,\qquad g=g_0=y-\tfrac12(x_1+x_2)=-\tfrac12(u_1-u_2)^2.
\]
This is the first case of the proof, with $u=u_3$ and $\delta=2u_1u_2$. In $S_\fP$ the elements $f$ and $g$ are unit multiples of the squares of two members of a regular system of parameters, so $h_q(B')=q\,(2q-1)^2$. For $q=3$ the inequalities \eqref{eq:sandwich} read $75\le89\le131$, with $h_3(R)=53$ and $h_3(B_0)=89$. In the limit they give $\eHK(R)\ge\frac74$; the true value is $2$.
\end{example}

\begin{example}\label{ex:needstwo}
Let $p\ge5$ and
\[
R=\kappa\ps{x_1,x_2,x_3,y_1,y_2}/(y_1^2-F_1,\ y_2^2-F_2),\qquad F_1=x_1^4-x_2^4+x_3^4,\quad F_2=x_1^4+x_2^4+2x_3^4.
\]
The plane curves $F_1=0$ and $F_2=0$ are smooth and meet transversally, and by the Jacobian criterion $R$ is regular at every prime other than $\fm$. So $R$ is a normal complete intersection of dimension three which is not a hypersurface. We use it to show what kind of pair $f_0,g_0$ the construction can produce. The ring $R$ is free of rank four over $A=\kappa\ps{x_1,x_2,x_3}$, and $Q=(x_1,x_2,x_3)R$ is a reduction of $\fm$. Let $\tau_2$ be the composite of $\tau_1$ with the automorphism of $R$ over $A$ which fixes $y_1$ and sends $y_2$ to $-y_2$. Then $v(\tau_i(y_2))=2$, the differences of the two images of $y_1$ and $y_2$ are $0$ and $2\tau_1(y_2)$, so $\Delta=2$, and we may take $y=y_2$. Let $c\in\kappa$ with $c^2=2$, and let $a\colon R\to\kappa\ps{w}$ be the homomorphism with $x_1,x_2\mapsto w$, $x_3,y_1\mapsto0$ and $y_2\mapsto c\,w^2$, with kernel $P$. Then $R_P$ is regular, and in $\Omega_R\otimes_R\kappa(P)$ one finds the relations $dx_1-dx_2=0$ and $dy_2-c\,w\,(dx_1+dx_2)=0$. The lattice $\Lambda$ is spanned by $(1,-1,0,0)$ and $(-cw,-cw,0,1)$, and Lemma~\ref{lem:fg} gives $f_0=x_1-x_2$ and $g_0=y_2$. Here $g_0$ is integral over $\fm^2$, because $y_2^2\in\fm^4$, so by Remark~\ref{rem:mean} the two square roots cannot be adjoined one after the other, in either order. With $C_0=R[t]/(t^2-f_0)$, and for $p=5$, the modules $M=\fm_{B_0}^k$ with $k=3,4,5$ have $\mu_{B_0}(M)=\mu_{C_0}(M)=30,54,86$ and $\mu_R(M)=34,58,90$, so that the inequality $2\mu_{B_0}(M)\le\mu_{C_0}(M)+\mu_R(M)-4$ of Theorem~\ref{thm:tworoots} is an equality. Other primes $P$ lead to the second case of the proof; Theorem~\ref{thm:ram} does not tell us which kind of prime it provides.
\end{example}

\section{Proof of the main theorems}\label{sec:proofs}

The comparison theorem is complemented by the following estimate for the rings $B'$, which is Theorem~\ref{thm:twoeqintro} in a more precise form. Its proof is given in Section~\ref{sec:quadrics}; it does not depend on Sections~\ref{sec:reduction}--\ref{sec:comparison}.

\begin{theorem}\label{thm:twoeq}
Let $K$ be a field of characteristic $p>0$, let $d\ge8$, let $D=K\ps{s_1,\dots,s_d}$ with maximal ideal $\ft$, let $f,g\in\ft^2$, and put $B'=D\ps{t,z}/(t^2-f,\ z^2-g)$. Then $B'$ is a complete intersection of dimension $d$, and
\begin{equation}\label{eq:twoeq}
\eHK(B')-1\ \ge\ \frac{h_p(B')}{p^d}-1\ \ge\ 4\bigl(\eHK(\Spd)-1\bigr)\ \ge\ 4\bigl(\eHK(\Rpd)-1\bigr).
\end{equation}
If $d\ge9$ the second inequality is strict. More precisely, put $a_{p,d}=p^d\bigl(1+4(\beta_{p,d}-1)\bigr)$; then for $d\ge9$ the integer $h_p(B')$ is at least $\lfloor a_{p,d}\rfloor+1$, so that
\begin{equation}\label{eq:margin}
\frac{h_p(B')}{p^d}-1\ \ge\ 4(\beta_{p,d}-1)+\gamma_{p,d},\qquad\gamma_{p,d}:=\frac{\lfloor a_{p,d}\rfloor+1-a_{p,d}}{p^d}>0.
\end{equation}
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:normal}]
Let $R$ be a complete normal local domain of dimension $d\ge2$ with algebraically closed residue field which is not a hypersurface. Part (i) is Theorem~\ref{thm:small}. For (ii), let $d\ge9$, let $R$ be regular in codimension two, and let $B'$ be the complete intersection of Theorem~\ref{thm:comparison}. It is a quotient of a regular local ring of dimension $d+2$ by two elements, so $h_q(B')/q^d\ge h_p(B')/p^d$ for all $q\ge p$ by Lemma~\ref{lem:monotone}. By Theorem~\ref{thm:comparison} and \eqref{eq:margin},
\begin{equation}\label{eq:chain}
\frac{h_q(R)}{q^d}-1\ \ge\ \frac14\Bigl(\frac{h_q(B')}{q^d}-1\Bigr)\ \ge\ \frac14\Bigl(\frac{h_p(B')}{p^d}-1\Bigr)\ \ge\ \eHK(\Spd)-1+\frac{\gamma_{p,d}}4
\end{equation}
for every $q\ge p$. For (iii), a normal ring which is not regular in codimension two has a prime $P$ of height two such that $R_P$ is not regular, and $\eHK(R)\ge\frac32$ by Corollary~\ref{cor:surfaces}.

It remains to compare with the two hypersurfaces. In case (i) we have $1+b_d\ge\eHK(\Spd)\ge\eHK(\Rpd)$ by Propositions~\ref{prop:halving} and~\ref{prop:compared}. In case (ii) let $q\to\infty$ in \eqref{eq:chain}. In case (iii) we may assume that $d\ge9$, because for $d\le8$ the ring is covered by (i); then $\eHK(\Spd)\le1+b_d\le\frac{17}{16}<\frac32$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $R$ be a formally unmixed Noetherian local ring of characteristic $p$ and dimension $d\ge2$ which is not a hypersurface. By Proposition~\ref{prop:reduction}, either $\eHK(R)\ge2$, or there is a complete normal local domain $T$ of characteristic $p$ and dimension $d$, with algebraically closed residue field, which is not a hypersurface and satisfies $\eHK(T)\le\eHK(R)$. In the first case we are done, because $\eHK(\Rpd)\le\eHK(\Spd)\le1+b_d\le\frac53$. In the second case we apply Theorem~\ref{thm:normal} to $T$: part (i) if $d\le8$, part (ii) if $d\ge9$ and $T$ is regular in codimension two, and part (iii) otherwise. In each case $\eHK(R)\ge\eHK(T)>\eHK(\Spd)\ge\eHK(\Rpd)$.
\end{proof}

\begin{remark}\label{rem:mainproof}
The proof gives slightly more than Theorem~\ref{thm:main}. For $3\le d\le8$ a ring which is not a hypersurface satisfies $\eHK(R)>1+b_d\ge\eHK(R_{p,d-1})$, by \eqref{eq:bdbound}; for hypersurfaces nothing of this kind is true, since $\eHK(\Spd)\le\eHK(R_{p,d-1})$. For $d\ge9$ and a normal domain $T$ as in Theorem~\ref{thm:normal}(ii) the bound $h_q(T)\ge(\eHK(\Spd)+\gamma_{p,d}/4)\,q^d$ holds at every level $q\ge p$, with a margin which depends only on $p$ and $d$. The ring $R$ in Theorem~\ref{thm:main} is not assumed to be Cohen--Macaulay or Gorenstein, to be a domain, or to have an isolated singularity. Regularity in codimension two is needed for Theorem~\ref{thm:ram} (Remark~\ref{rem:ramhyp}), and the rings which fail it are those handled by the bound for surfaces. The comparison theorem holds in every dimension $d\ge3$; what restricts its use to $d\ge9$ is Theorem~\ref{thm:twoeq} (Remark~\ref{rem:boundary}).
\end{remark}

\section{The representation ring of Han and Monsky}\label{sec:HM}

A diagonal hypersurface is defined by an equation $X_1^{a_1}+\dots+X_n^{a_n}$. For odd $p$, over an algebraically closed field, the equations of $\Rpd$ and $\Spd$ can be written as $X_0^2+\dots+X_d^2$ and $X_1^2+\dots+X_d^2+Z^3$. Han and Monsky \cite{HM93} showed that the Hilbert--Kunz function of a diagonal hypersurface can be computed in a ring $\Gamma$ in which the bookkeeping with Jordan types of Section~\ref{sec:hyp} becomes multiplication, and in \cite{CSR26} the linear algebra of the first level of this ring was worked out. In this section we recall this calculus in the form we need. The first level is treated from scratch; the passage to the higher levels rests on the structure theorems of Han--Monsky \cite{HM93} and Monsky--Teixeira \cite{MT06}, which we quote.

From now on, and until the end of Section~\ref{sec:quadrics}, $p$ is an odd prime, and we put
\[
\eta=\frac{p-1}2,\qquad\zeta=\Bigl\lfloor\frac p3\Bigr\rfloor,\qquad\vth=\frac\pi{2p},\qquad t_k=\frac{k\pi}p=2k\vth\quad(k\in\ZZ),
\]
and $\epsilon_l=(-1)^{(l-1)/2}$ for odd integers $l$.

\subsection{The ring \texorpdfstring{$\Gamma$}{Gamma}}
Let $\kappa$ be a field of characteristic $p$. We consider pairs $(W,T)$ consisting of a finite-dimensional vector space $W$ over $\kappa$ and a nilpotent endomorphism $T$ of $W$. Such a pair is determined up to isomorphism by its Jordan type. Let $\Gamma$ be the free abelian group on symbols $\delta_1,\delta_2,\dots$, where $\delta_n$ stands for a single Jordan block of size $n$, and let
\[
[W,T]=\sum_{n\ge1}m_n(T)\,\delta_n\in\Gamma
\]
be the class of $(W,T)$. It is convenient to put $\delta_0=0$. Direct sums of pairs correspond to sums of classes, and the product
\[
[W,T]\cdot[W',T']:=\bigl[W\otimes_\kappa W',\ T\otimes1+1\otimes T'\bigr]
\]
makes $\Gamma$ a commutative ring with identity $\delta_1$. The product is well defined, and depends on $\kappa$ only through its characteristic, because the Jordan type of $T\otimes1+1\otimes T'$ is determined by ranks of matrices with entries in the prime field. This is the representation ring of Han and Monsky \cite{HM93}. Two additive functions on $\Gamma$ will be used, the dimension and the number of Jordan blocks:
\[
\dim\delta_n=n,\qquad\mu(\delta_n)=1,\qquad\text{so that}\qquad\dim[W,T]=\dim_\kappa W,\qquad\mu\bigl([W,T]\bigr)=\dim_\kappa W/TW.
\]
The dimension is a ring homomorphism; the function $\mu$ is denoted $\alpha$ in \cite{HM93,MT06}. For a power $q$ of $p$ let $\Gamma_q\subseteq\Gamma$ be the span of $\delta_1,\dots,\delta_q$, that is, the group of classes of pairs with $T^q=0$. It is a subring, because $(T\otimes1+1\otimes T')^q=T^q\otimes1+1\otimes T'^q$. We call $\Gamma_p$ the \emph{first level}.

For $a\ge1$ and a power $q$ of $p$ let
\[
[X^a]_q:=\bigl[\kappa[X]/(X^q),\,X^a\bigr]=\sum_{i=0}^{\min(a,q)-1}\delta_{\lceil(q-i)/a\rceil}
\]
be the class of multiplication by $X^a$ on $\kappa[X]/(X^q)$ (Lemma~\ref{lem:twoops}(1)). By \eqref{eq:blocks},
\begin{equation}\label{eq:hqdiag}
h_q\bigl(X_1^{a_1}+\dots+X_n^{a_n}\bigr)=\mu\bigl([X^{a_1}]_q\cdots[X^{a_n}]_q\bigr).
\end{equation}
We abbreviate $u_q:=[X^2]_q=\delta_{(q+1)/2}+\delta_{(q-1)/2}$ and $v_q:=[Z^3]_q$; both have dimension $q$. Since colengths do not change when the field is extended,
\begin{equation}\label{eq:hqtwo}
h_q(\Rpd)=\mu\bigl(u_q^{\,d+1}\bigr),\qquad h_q(\Spd)=\mu\bigl(u_q^{\,d}\,v_q\bigr)
\end{equation}
for every power $q$ of $p$.

\begin{lemma}\label{lem:products}
The following hold in $\Gamma$.
\begin{enumerate}
\item[\textup{(1)}] $\mu(\delta_i\delta_j)=\min(i,j)$ for all $i,j\ge1$. Consequently $\mu\bigl(\delta_i\cdot[W,T]\bigr)=\dim_\kappa W/T^iW$.
\item[\textup{(2)}] If $q$ is a power of $p$ and $1\le j\le q$, then $\delta_q\delta_j=j\,\delta_q$. Hence $\delta_q\,b=\dim(b)\,\delta_q$ for every $b\in\Gamma_q$.
\item[\textup{(3)}] $\delta_2\delta_j=\delta_{j-1}+\delta_{j+1}$ for $1\le j<p$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) This is Lemma~\ref{lem:tensor} together with \eqref{eq:jordan}. (2) The product is the class of multiplication by $X+Y$ on $\kappa[X,Y]/(X^q,Y^j)$. As $j\le q$, we have $(X+Y)^q=0$ in this algebra, and in the coordinates $X'=X+Y$ and $Y$ the algebra is $\kappa[X',Y]/(X'^q,Y^j)$, which is free over $\kappa[X']/(X'^q)$ with basis $1,Y,\dots,Y^{j-1}$. (3) Let $2\le j<p$. The product is the class of multiplication by $T=X+Y$ on $\kappa[X,Y]/(X^2,Y^j)$, a space of dimension $2j$. There $T^j=j\,XY^{j-1}\ne0$, because $j<p$, and $T^{j+1}=0$; so the largest block has size $j+1$. By (1) there are exactly two blocks, and the other one has size $j-1$.
\end{proof}

Put
\[
\lambda_i:=(-1)^i(\delta_{i+1}-\delta_i)\quad(i\ge0),\qquad\text{so that}\qquad\lambda_0=\delta_1=1,\qquad\delta_n=\sum_{i=0}^{n-1}(-1)^i\lambda_i.
\]
The elements $\lambda_0,\dots,\lambda_{q-1}$ form a basis of $\Gamma_q$, and since $\mu(\delta_n)=1$ for all $n\ge1$,
\begin{equation}\label{eq:mulambda}
\mu\Bigl(\sum_ic_i\lambda_i\Bigr)=c_0.
\end{equation}
These are the elements $\lambda_i$ of \cite{HM93,MT06}. In \cite{CSR26} they are denoted $\nu_i$.

\subsection{The first level and its characters}
By Lemma~\ref{lem:products}, multiplication by $\delta_2$ on the first level $\Gamma_p=\ZZ\delta_1\oplus\dots\oplus\ZZ\delta_p$ is given by
\begin{equation}\label{eq:delta2}
\delta_2\delta_j=\delta_{j-1}+\delta_{j+1}\quad(1\le j<p),\qquad\delta_2\delta_p=2\,\delta_p.
\end{equation}

\begin{proposition}\label{prop:characters}
Define linear maps $\chi_0,\chi_1,\dots,\chi_{p-1}\colon\Gamma_p\to\RR$ by
\[
\chi_0(\delta_j)=j,\qquad\chi_k(\delta_j)=\frac{\sin(jt_k)}{\sin(t_k)}\quad(1\le k\le p-1)\qquad\text{for }1\le j\le p.
\]
\begin{enumerate}
\item[\textup{(1)}] Each $\chi_k$ is a ring homomorphism.
\item[\textup{(2)}] If $b=\sum_{j=1}^pm_j\delta_j\in\Gamma_p$, then $m_j=\frac2p\sum_{k=1}^{p-1}\sin(jt_k)\sin(t_k)\,\chi_k(b)$ for $1\le j\le p-1$.
\item[\textup{(3)}] For every $b\in\Gamma_p$,
\[
\mu(b)=\frac1p\Bigl(\chi_0(b)+\sum_{k=1}^{p-1}\bigl(1+\cos t_k\bigr)\chi_k(b)\Bigr).
\]
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Let $\chi$ be one of the maps and put $c=\chi(\delta_2)$; thus $c=2$ for $\chi_0$ and $c=2\cos t_k$ for $\chi_k$. We claim that $\chi(\delta_2b)=c\,\chi(b)$ for all $b\in\Gamma_p$. It suffices to take $b=\delta_j$. For $j<p$ the claim follows from \eqref{eq:delta2} and the identity $\sin((j-1)t)+\sin((j+1)t)=2\cos t\sin(jt)$. For $j=p$ it reads $2\chi(\delta_p)=c\,\chi(\delta_p)$, which is true because either $c=2$ or $\chi(\delta_p)=0$. By induction on the degree, $\chi(g(\delta_2)\,b)=g(c)\,\chi(b)$ for every polynomial $g$ with integer coefficients. So $\chi$ is multiplicative on the subring $\ZZ[\delta_2]$. But \eqref{eq:delta2} gives $\delta_{j+1}=\delta_2\delta_j-\delta_{j-1}$ for $j<p$, so $\ZZ[\delta_2]=\Gamma_p$.

(2) Since $\sin(pt_k)=0$, we have $\sin(t_k)\,\chi_k(b)=\sum_{j=1}^{p-1}m_j\sin(jt_k)$ for $1\le k\le p-1$. The assertion follows from the orthogonality relations $\sum_{k=1}^{p-1}\sin(jt_k)\sin(j't_k)=\frac p2\,\delta_{jj'}$ for $1\le j,j'\le p-1$.

(3) Both sides are linear in $b$, so we may take $b=\delta_j$ with $1\le j\le p$. Then $\mu(b)=1$ and $\chi_0(b)=j$, and since $(1+\cos t)/\sin t=\cot(t/2)$ we have to show that $\sum_{k=1}^{p-1}\cot(t_k/2)\sin(jt_k)=p-j$. Now $\cot(t/2)\sin(jt)=1+2\sum_{i=1}^{j-1}\cos(it)+\cos(jt)$, and $\sum_{k=1}^{p-1}\cos(it_k)$ is $-1$ for even $i$ and $0$ for odd $i$, when $0<i<2p$. Summing over $k$ we get $(p-1)-(j-1)=p-j$, both for even and for odd $j$.
\end{proof}

Part (1) says that the operators of multiplication by the elements of $\Gamma_p$ on $\Gamma_p\otimes\RR$ are simultaneously diagonalizable. This is the starting point of \cite{CSR26}, where the common eigenvectors are determined in the basis $\lambda_0,\dots,\lambda_{p-1}$: they are the vectors $e_n=\bigl(\sin\frac{n\pi}{2p},\sin\frac{3n\pi}{2p},\dots,\sin\frac{(2p-1)n\pi}{2p}\bigr)^T$, $1\le n\le p$, and the eigenvalue of multiplication by $\lambda_m$ on $e_n$ is $\sin((2m+1)\frac{n\pi}{2p})/\sin(\frac{n\pi}{2p})$ \cite[Theorems~2.3, 2.4 and~3.1]{CSR26}. In our notation these eigenvalues are the numbers $\chi_{p-n}(\lambda_m)$, with $\chi_0$ for $n=p$, and part (3) is the expansion of the first basis vector in this orthogonal eigenbasis. We have included the short proof to fix the normalizations.

\begin{corollary}\label{cor:firstlevel}
Let $n\ge1$.
\begin{enumerate}
\item[\textup{(1)}] For $0\le j\le p-1$ we have $\chi_0(\lambda_j)=(-1)^j$ and
\begin{equation}\label{eq:chilambda}
\chi_k(\lambda_j)=(-1)^j\,\frac{\cos\bigl((2j+1)k\vth\bigr)}{\cos(k\vth)}\qquad(1\le k\le p-1).
\end{equation}
Moreover $\chi_0(u_p)=p$, $\chi_0(\lambda_\eta)=(-1)^\eta$, and for $1\le k\le p-1$
\begin{equation}\label{eq:chiu}
\chi_k(u_p)=\begin{cases}\epsilon_k/\sin(k\vth),&k\text{ odd},\\0,&k\text{ even},\end{cases}\qquad
\chi_k(\lambda_\eta)=\begin{cases}0,&k\text{ odd},\\(-1)^{\eta+k/2}/\cos(k\vth),&k\text{ even}.\end{cases}
\end{equation}
\item[\textup{(2)}] For $0\le i\le p$,
\begin{equation}\label{eq:mudeltau}
\mu\bigl(\delta_i\,u_p^{\,n}\bigr)=i\,p^{n-1}+\frac1p\sum_{\substack{1\le l<p\\ l\text{ odd}}}\cot(l\vth)\,\sin(it_l)\,\frac{\epsilon_l^{\,n}}{\sin^n(l\vth)}.
\end{equation}
\item[\textup{(3)}] For $1\le j\le p-1$ the multiplicity of $\delta_j$ in $u_p^{\,n}$, that is, the number of Jordan blocks of size $j$ of $X_1^2+\dots+X_n^2$ on $\kappa[X_1,\dots,X_n]/(X_i^p)$, is
\begin{equation}\label{eq:mj}
m_j=\frac2p\sum_{\substack{1\le l<p\\ l\text{ odd}}}\sin(jt_l)\,\sin(t_l)\,\frac{\epsilon_l^{\,n}}{\sin^n(l\vth)}.
\end{equation}
\item[\textup{(4)}] For $0\le j\le p-1$,
\begin{equation}\label{eq:mulambdaeta}
\mu\bigl(\lambda_\eta^{\,n}\lambda_j\bigr)=\frac{(-1)^{\eta n+j}}p\Bigl(1+2\sum_{i=1}^\eta(-1)^{in}\cos\bigl((2j+1)t_i\bigr)\sec^{n-1}(t_i)\Bigr),
\end{equation}
and $\bigl|\mu\bigl(\lambda_\eta^{\,n}\lambda_j\bigr)\bigr|\le\sin^{1-n}(\vth)\le(2p/3)^{n-1}$.
\end{enumerate}
\end{corollary}

\begin{proof}
(1) By definition $\chi_k(\lambda_j)=(-1)^j\bigl(\sin((j+1)t_k)-\sin(jt_k)\bigr)/\sin(t_k)$, and $\sin((j+1)t)-\sin(jt)=2\cos((2j+1)\frac t2)\sin\frac t2$, $\sin t=2\sin\frac t2\cos\frac t2$; with $t_k/2=k\vth$ this is \eqref{eq:chilambda}. For $j=\eta$ we have $(2j+1)k\vth=k\pi/2$, which gives the second half of \eqref{eq:chiu}. Similarly $\sin((\eta+1)t)+\sin(\eta t)=2\sin(\frac{pt}2)\cos\frac t2$, so that $\chi_k(u_p)=\sin(k\pi/2)/\sin(k\vth)$.

(2) Apply Proposition~\ref{prop:characters}(3) to $b=\delta_iu_p^{\,n}$. By \eqref{eq:chiu}, $\chi_0(b)=i\,p^n$, $\chi_k(b)=0$ for even $k\ge2$, and $\chi_l(b)=\bigl(\sin(it_l)/\sin(t_l)\bigr)\,\epsilon_l^{\,n}/\sin^n(l\vth)$ for odd $l$; finally $(1+\cos t_l)/\sin t_l=\cot(l\vth)$.

(3) This is Proposition~\ref{prop:characters}(2) for $b=u_p^{\,n}$, by \eqref{eq:chiu}; the interpretation of $m_j$ is \eqref{eq:hqdiag}.

(4) Apply Proposition~\ref{prop:characters}(3) to $b=\lambda_\eta^{\,n}\lambda_j$. Now only $\chi_0$ and the characters with even index $k=2i$, $1\le i\le\eta$, contribute. Since $2i\vth=t_i$, we have $1+\cos t_{2i}=2\cos^2(t_i)$, $\chi_{2i}(\lambda_\eta)=(-1)^{\eta+i}\sec(t_i)$ and $\chi_{2i}(\lambda_j)=(-1)^j\cos((2j+1)t_i)\sec(t_i)$, which gives \eqref{eq:mulambdaeta}. For the estimate, note that $1\le\sec(t_i)\le\sec(t_\eta)=1/\sin\vth$ for $1\le i\le\eta$, because $t_\eta=\frac\pi2-\vth$. So the absolute value of \eqref{eq:mulambdaeta} is at most $\frac1p(1+2\eta)\sin^{1-n}(\vth)=\sin^{1-n}(\vth)$, and $p\sin\frac\pi{2p}\ge\frac32$ for $p\ge3$.
\end{proof}

The characters also give a short proof of the multiplication rule of the basis $\lambda_0,\dots,\lambda_{p-1}$, which is due to Han and Monsky \cite{HM93}; see also \cite[Section~2]{MT06} and \cite{CSR26}.

\begin{proposition}\label{prop:multrule}
For $0\le i\le j\le p-1$,
\begin{equation}\label{eq:multrule}
\lambda_i\lambda_j=\sum_{k=j-i}^{\min(i+j,\,2p-2-i-j)}\lambda_k.
\end{equation}
Consequently:
\begin{enumerate}
\item[\textup{(1)}] every product $\lambda_{i_1}\cdots\lambda_{i_n}$ with $0\le i_1,\dots,i_n\le p-1$ is a combination of $\lambda_0,\dots,\lambda_{p-1}$ with nonnegative integer coefficients, and in particular $\mu(\lambda_{i_1}\cdots\lambda_{i_n})\ge0$;
\item[\textup{(2)}] $\mu(\lambda_i\lambda_j)=1$ if $i=j$ and $\mu(\lambda_i\lambda_j)=0$ otherwise; hence, for every $b\in\Gamma_p$, the number $\mu(b\lambda_j)$ is the coefficient of $\lambda_j$ in $b$;
\item[\textup{(3)}] $\lambda_{p-1}\lambda_j=\lambda_{p-1-j}$ for $0\le j\le p-1$, and $\lambda_\eta\lambda_j=\sum_{k=\eta-j}^{\eta+j}\lambda_k$ for $0\le j\le\eta$; in particular $\lambda_\eta^2=\lambda_0+\lambda_1+\dots+\lambda_{p-1}$.
\end{enumerate}
\end{proposition}

\begin{proof}
An element $b=\sum m_j\delta_j$ of $\Gamma_p\otimes\RR$ is determined by the numbers $\chi_0(b),\dots,\chi_{p-1}(b)$: by Proposition~\ref{prop:characters}(2) the characters $\chi_1,\dots,\chi_{p-1}$ determine $m_1,\dots,m_{p-1}$, and then $\chi_0(b)=\sum_jj\,m_j$ determines $m_p$. So it suffices to prove the rule after applying each character. Put $U_m(\phi):=\sin((m+1)\phi)/\sin\phi$ for $m\ge-1$. For $1\le k\le p-1$ and $l=p-k$ we have $k\vth=\frac\pi2-l\vth$, and \eqref{eq:chilambda} becomes $\chi_k(\lambda_j)=U_{2j}(l\vth)$; moreover $\chi_0(\lambda_j)=(-1)^j=U_{2j}(p\vth)$. Thus the $p$ characters of $\Gamma_p$ are the maps $\lambda_j\mapsto U_{2j}(l\vth)$ for $1\le l\le p$.

The identity $2\cos\phi\,\sin((a+1)\phi)=\sin((a+2)\phi)+\sin(a\phi)$ says that $U_1U_a=U_{a+1}+U_{a-1}$, and by induction on $b$ it gives the Clebsch--Gordan formula $U_aU_b=U_{a-b}+U_{a-b+2}+\dots+U_{a+b}$ for $0\le b\le a$. Hence $U_{2i}U_{2j}=\sum_{k=j-i}^{j+i}U_{2k}$ for $i\le j$. If $i+j\le p-1$, this is the rule. Now let $\phi=l\vth$ with $1\le l\le p$. Then $4p\phi=2l\pi$, and therefore $U_{4p-2-c}(\phi)=-U_c(\phi)$ for $0\le c\le4p-2$. If $i+j\ge p$, the terms of the sum with $2p-1-(i+j)\le k\le i+j$ cancel in pairs $\{k,2p-1-k\}$, and what remains is the sum over $j-i\le k\le2p-2-i-j$.

(1) follows by induction on $n$. (2) By \eqref{eq:mulambda}, $\mu(\lambda_i\lambda_j)$ is the coefficient of $\lambda_0$ in the product. (3) For the first formula the sum in \eqref{eq:multrule} runs from $p-1-j$ to $\min(p-1+j,p-1-j)=p-1-j$; for the second it runs from $\eta-j$ to $\min(\eta+j,3\eta-j)=\eta+j$.
\end{proof}

By part (2) the basis $\lambda_0,\dots,\lambda_{p-1}$ is orthonormal for the bilinear form $(a,b)\mapsto\mu(ab)$.

\begin{example}\label{ex:p35}
Let $p=3$. For $u_3=\delta_1+\delta_2$ and $\lambda_1=\delta_1-\delta_2$ the values of $(\chi_0,\chi_1,\chi_2)$ are $(3,2,0)$ and $(-1,0,2)$, and $\mu=\frac13\chi_0+\frac12\chi_1+\frac16\chi_2$. Hence
\[
\mu\bigl(u_3^{\,n}\bigr)=3^{n-1}+2^{n-1},\qquad\mu\bigl(\lambda_1^{\,n}\bigr)=\tfrac13\bigl(2^{n-1}+(-1)^n\bigr),
\]
the first in agreement with Example~\ref{ex:char3}. Let $p=5$. For $u_5=\delta_2+\delta_3$ the values of $(\chi_0,\dots,\chi_4)$ are $(5,1+\sqrt5,0,1-\sqrt5,0)$, and for $\lambda_2=\delta_3-\delta_2$ they are $(1,0,1-\sqrt5,0,1+\sqrt5)$. Evaluating Proposition~\ref{prop:characters}(3) one finds
\[
\mu\bigl(u_5^{\,n}\bigr)=5^{n-1}+2^{n-1}F_{n+1}\quad(n\ge1),\qquad\mu\bigl(\lambda_2^{\,n}\bigr)=\tfrac15\bigl(2^{n-1}L_{n-2}+1\bigr)\quad(n\ge2),
\]
where $F_1,F_2,F_3,\ldots=1,1,2,\dots$ are the Fibonacci numbers and $L_0,L_1,L_2,\ldots=2,1,3,\dots$ the Lucas numbers.
\end{example}

\subsection{Higher levels}
The higher levels of $\Gamma$ are built from the first one by a self-similarity which was discovered by Han and Monsky. We quote it in the form given by Monsky and Teixeira.

\begin{theorem}[Han--Monsky \cite{HM93}; Monsky--Teixeira \cite{MT06}]\label{thm:theta}
Let $q$ be a power of the odd prime $p$. There is a ring homomorphism $\theta_q\colon\Gamma_p\to\Gamma_{pq}$ with the following properties.
\begin{enumerate}
\item[\textup{(1)}] $\theta_q(\lambda_t)=\lambda_{tq}$ for even $t$, and $\theta_q(\lambda_t)=\lambda_{tq+q-1}$ for odd $t$ $(0\le t\le p-1)$.
\item[\textup{(2)}] For $0\le t\le p-1$ and $0\le v\le q-1$, $\theta_q(\lambda_t)\,\lambda_v=\lambda_{tq+v}$ if $t$ is even, and $\theta_q(\lambda_t)\,\lambda_v=\lambda_{tq+q-1-v}$ if $t$ is odd.
\end{enumerate}
Consequently the map $\Gamma_p\otimes_\ZZ\Gamma_q\to\Gamma_{pq}$, $a\otimes b\mapsto\theta_q(a)\,b$, is an isomorphism of rings, and
\begin{equation}\label{eq:mumult}
\mu\bigl(\theta_q(a)\,b\bigr)=\mu(a)\,\mu(b)\qquad(a\in\Gamma_p,\ b\in\Gamma_q).
\end{equation}
\end{theorem}

\begin{proof}
For $q=1$ let $\theta_1$ be the identity. In general, by \cite[Theorem~2.13]{MT06} the additive map $\theta\colon\Gamma\to\Gamma$ with $\theta(\lambda_i)=\lambda_{pi}$ for even $i$ and $\theta(\lambda_i)=\lambda_{pi+p-1}$ for odd $i$ is a ring homomorphism. Let $q=p^e$ and let $\theta_q$ be the restriction of $\theta^e$ to $\Gamma_p$. Since $p$ is odd, (1) follows by induction on $e$, because $p(tq+q-1)+p-1=tpq+pq-1$. Part (2) is the pair of product rules
\[
\lambda_v\lambda_{qj}=\lambda_{qj+v},\qquad\lambda_v\lambda_{qj-1}=\lambda_{qj-1-v}\qquad(0\le v<q,\ j\ge1)
\]
of Han and Monsky, which are formulas (3) and (4) of \cite[Section~2]{MT06}; we apply the first with $j=t$ for even $t\ge2$ and the second with $j=t+1$ for odd $t$. The map $a\otimes b\mapsto\theta_q(a)\,b$ is a ring homomorphism, and by (2) it maps the basis $\lambda_t\otimes\lambda_v$ of $\Gamma_p\otimes\Gamma_q$ bijectively onto the basis $\lambda_0,\dots,\lambda_{pq-1}$ of $\Gamma_{pq}$. By \eqref{eq:mulambda} it suffices to check \eqref{eq:mumult} for $a=\lambda_t$ and $b=\lambda_v$, and there it holds because the index of $\theta_q(\lambda_t)\lambda_v$ is zero if and only if $t=v=0$.
\end{proof}

Iterating, one obtains an isomorphism of $\Gamma_{p^e}$ with the $e$-fold tensor power of the first level, which is described in terms of $p$-adic digits by Meng \cite[Theorem~2.8]{Men26}.

\begin{lemma}\label{lem:digits}
Let $q$ be a power of $p$, let $0\le t\le p-1$ and $0\le s\le q$. Then
\[
\delta_{tq+s}=\begin{cases}\theta_q(\delta_t)\,\delta_q+\theta_q(\lambda_t)\,\delta_s,&t\text{ even},\\[2pt]\theta_q(\delta_{t+1})\,\delta_q+\theta_q(\lambda_t)\,\delta_{q-s},&t\text{ odd}.\end{cases}
\]
\end{lemma}

\begin{proof}
We write $\delta_{tq+s}=\sum_{i<tq+s}(-1)^i\lambda_i$ and $i=kq+v$ with $0\le v<q$. As $q$ is odd, $(-1)^i=(-1)^{k+v}$, so
\[
\delta_{tq+s}=\sum_{k=0}^{t-1}(-1)^k\sum_{v=0}^{q-1}(-1)^v\lambda_{kq+v}+(-1)^t\sum_{v=0}^{s-1}(-1)^v\lambda_{tq+v}.
\]
By Theorem~\ref{thm:theta}(2), for even $k$ the inner sum of the first term is $\theta_q(\lambda_k)\sum_{v<q}(-1)^v\lambda_v=\theta_q(\lambda_k)\,\delta_q$. For odd $k$ it is $\theta_q(\lambda_k)\sum_{v<q}(-1)^v\lambda_{q-1-v}$, and this is again $\theta_q(\lambda_k)\,\delta_q$, because $v$ and $q-1-v$ have the same parity. Hence the first term is $\theta_q(\delta_t)\,\delta_q$. If $t$ is even, the second term is $\theta_q(\lambda_t)\,\delta_s$. If $t$ is odd, it is
\[
-\theta_q(\lambda_t)\sum_{v=0}^{s-1}(-1)^v\lambda_{q-1-v}=-\theta_q(\lambda_t)\sum_{w=q-s}^{q-1}(-1)^w\lambda_w=-\theta_q(\lambda_t)\,(\delta_q-\delta_{q-s}),
\]
and $\delta_t-\lambda_t=\delta_{t+1}$ for odd $t$.
\end{proof}

\begin{lemma}\label{lem:carry}
Let $q$ be a power of $p$, let $a_1,\dots,a_n$ and $b_1,\dots,b_n$ be elements of $\Gamma_p$, and let $y_1,\dots,y_n$ be elements of $\Gamma_q$ whose dimensions are multiples of $q$, say $\dim y_i=c_iq$. Then the elements $w_i=\theta_q(a_i)\,\delta_q+\theta_q(b_i)\,y_i$ of $\Gamma_{pq}$ satisfy
\[
\mu(w_1\cdots w_n)=\mu(b_1\cdots b_n)\,\mu(y_1\cdots y_n)+q^{n-1}\Bigl(\mu\bigl((a_1+c_1b_1)\cdots(a_n+c_nb_n)\bigr)-c_1\cdots c_n\,\mu(b_1\cdots b_n)\Bigr).
\]
\end{lemma}

\begin{proof}
Expand the product $w_1\cdots w_n$ into $2^n$ terms, indexed by the set $I$ of those $i$ for which the first summand of $w_i$ is taken. The term belonging to $I$ is $\theta_q\bigl(\prod_{i\in I}a_i\prod_{i\notin I}b_i\bigr)\cdot\delta_q^{\,|I|}\prod_{i\notin I}y_i$. For $I\ne\emptyset$ the second factor is $q^{n-1}\prod_{i\notin I}c_i\,\delta_q$ by Lemma~\ref{lem:products}(2), because $\prod_{i\notin I}y_i$ is an element of $\Gamma_q$ of dimension $q^{n-|I|}\prod_{i\notin I}c_i$ and $\delta_q^{\,|I|}=q^{|I|-1}\delta_q$. Since $\sum_{I\ne\emptyset}\prod_{i\in I}a_i\prod_{i\notin I}c_ib_i=\prod_i(a_i+c_ib_i)-\prod_ic_ib_i$, we get
\[
w_1\cdots w_n=\theta_q\Bigl(\prod_ib_i\Bigr)\prod_iy_i+q^{n-1}\,\theta_q\Bigl(\prod_i(a_i+c_ib_i)-\prod_ic_ib_i\Bigr)\,\delta_q,
\]
and the lemma follows from \eqref{eq:mumult} and $\mu(\delta_q)=1$.
\end{proof}

The second term is a carry: it involves the elements $y_i$ only through their dimensions. In the applications $a_i+c_ib_i$ will be the first-level class of the same kind as $w_i$, so that the carry is computed at the first level.

\section{The hypersurfaces of type \texorpdfstring{$A_1$}{A1} and \texorpdfstring{$A_2$}{A2} in odd characteristic}\label{sec:odd}

In this section we compute the Hilbert--Kunz functions of $\Rpd$ and $\Spd$ for odd $p$, and derive the estimate for $\eHK(\Spd)$ which is needed in Section~\ref{sec:quadrics}.

\subsection{The Hilbert--Kunz functions}

\begin{theorem}\label{thm:HKtwo}
Let $p$ be an odd prime and $d\ge1$. Put
\[
\omega_{p,d}:=\mu\bigl(\lambda_\eta^{\,d+1}\bigr),\qquad\omega'_{p,d}:=\mu\bigl(\lambda_\eta^{\,d}\lambda_\zeta\bigr)\ \text{ for }p\ge5,\qquad\omega'_{3,d}:=0.
\]
Then $0\le\omega_{p,d}<p^d$ and $0\le\omega'_{p,d}<p^d$, and for every $q=p^e$, $e\ge0$, the following hold.
\begin{enumerate}
\item[\textup{(1)}] $h_{pq}(\Rpd)=\omega_{p,d}\,h_q(\Rpd)+\bigl(h_p(\Rpd)-\omega_{p,d}\bigr)q^d$. Consequently
\[
\eHK(\Rpd)=1+\frac{h_p(\Rpd)-p^d}{p^d-\omega_{p,d}}\qquad\text{and}\qquad h_q(\Rpd)=\alpha_{p,d}\,q^d-(\alpha_{p,d}-1)\,\omega_{p,d}^{\,e}.
\]
\item[\textup{(2)}] $h_{pq}(\Spd)=\omega'_{p,d}\,h_q(\Spd)+\bigl(h_p(\Spd)-\omega'_{p,d}\bigr)q^d$. Consequently
\[
\eHK(\Spd)=1+\frac{h_p(\Spd)-p^d}{p^d-\omega'_{p,d}}\qquad\text{and}\qquad h_q(\Spd)=\beta_{p,d}\,q^d-(\beta_{p,d}-1)\,(\omega'_{p,d})^e,
\]
where for $p=3$ the last term is to be read as zero when $e\ge1$.
\end{enumerate}
\end{theorem}

\begin{proof}
Let $q$ be a power of $p$. The two Jordan blocks of $u_{pq}$ have the sizes $\frac12(pq\pm1)=\eta q+\frac12(q\pm1)$. We apply Lemma~\ref{lem:digits} with $t=\eta$ and $s=\frac12(q\pm1)$ and add the two results. If $\eta$ is even, the second summands are $\theta_q(\lambda_\eta)\,\delta_s$; if $\eta$ is odd, they are $\theta_q(\lambda_\eta)\,\delta_{q-s}$ with $q-s=\frac12(q\mp1)$. In both cases
\begin{equation}\label{eq:digitsu}
u_{pq}=\theta_q(a)\,\delta_q+\theta_q(\lambda_\eta)\,u_q,\qquad a:=\begin{cases}2\delta_\eta,&\eta\text{ even},\\2\delta_{\eta+1},&\eta\text{ odd},\end{cases}
\end{equation}
and $a+\lambda_\eta=\delta_\eta+\delta_{\eta+1}=u_p$.

Let $p\ge5$ and write $p=3\zeta+r$ with $r\in\{1,2\}$; then $\zeta$ is even if $r=1$ and odd if $r=2$. The three blocks of $v_{pq}$ have the sizes $\lceil(pq-i)/3\rceil=\zeta q+s_i$ with $s_i:=\lceil(rq-i)/3\rceil$, $i=0,1,2$, and $0\le s_i\le q$. If $r=1$, the numbers $s_0,s_1,s_2$ are the sizes of the blocks of $v_q$. If $r=2$, then $q-s_i=\lfloor(q+i)/3\rfloor=\lceil(q-(2-i))/3\rceil$, so the numbers $q-s_0,q-s_1,q-s_2$ are the sizes of the blocks of $v_q$. In both cases Lemma~\ref{lem:digits} with $t=\zeta$ gives
\begin{equation}\label{eq:digitsv}
v_{pq}=\theta_q(a')\,\delta_q+\theta_q(\lambda_\zeta)\,v_q,\qquad a':=\begin{cases}3\delta_\zeta,&\zeta\text{ even},\\3\delta_{\zeta+1},&\zeta\text{ odd},\end{cases}
\end{equation}
and again $a'+\lambda_\zeta=v_p$. For $p=3$ the three blocks of $Z^3$ on $\kappa[Z]/(Z^{3q})$ have size $q$, so $v_{3q}=3\delta_q$; this is \eqref{eq:digitsv} with $a'=3\delta_1=v_3$ and with $0$ in place of $\lambda_\zeta$.

We apply Lemma~\ref{lem:carry} with $n=d+1$. The elements $u_q$ and $v_q$ of $\Gamma_q$ have dimension $q$, so that $c_i=1$ for all $i$. Taking $w_i=u_{pq}$ for all $i$ we obtain from \eqref{eq:digitsu}
\[
\mu\bigl(u_{pq}^{\,d+1}\bigr)=\mu\bigl(\lambda_\eta^{\,d+1}\bigr)\,\mu\bigl(u_q^{\,d+1}\bigr)+q^d\Bigl(\mu\bigl(u_p^{\,d+1}\bigr)-\mu\bigl(\lambda_\eta^{\,d+1}\bigr)\Bigr),
\]
which by \eqref{eq:hqtwo} is the recursion in (1). Taking $w_i=u_{pq}$ for $i\le d$ and $w_{d+1}=v_{pq}$ we obtain in the same way the recursion in (2); for $p=3$ the element $\lambda_\zeta$ is replaced by $0$. The numbers $\omega_{p,d}$ and $\omega'_{p,d}$ are nonnegative by Proposition~\ref{prop:multrule}(1), and by Corollary~\ref{cor:firstlevel}(4), $\omega_{p,d}\le(2p/3)^d<p^d$ and $\omega'_{p,d}\le(2p/3)^{d-1}<p^d$.

To solve the recursions, let $h_e$ denote $h_{p^e}$ of one of the two rings and let $\omega$ be the corresponding number, so that $h_0=1$ and $h_{e+1}=\omega\,h_e+(h_1-\omega)\,p^{de}$. Put $c=1+(h_1-p^d)/(p^d-\omega)$. Then $c\,(p^d-\omega)=h_1-\omega$, and therefore the numbers $c\,p^{de}-(c-1)\,\omega^e$ satisfy the same recursion with the same initial value. Hence $h_e=c\,p^{de}-(c-1)\,\omega^e$ for all $e$, and since $0\le\omega<p^d$ the limit of $h_e/p^{de}$ is $c$.
\end{proof}

Formulas of this shape are known. Han and Monsky \cite{HM93} proved that the Hilbert--Kunz function of a diagonal hypersurface is the sum of a leading term $c\,p^{de}$ and a correction $\Delta_e$ which satisfies $\Delta_{e+h}=\Lambda\,\Delta_e$ for suitable integers $h\ge1$ and $\Lambda$. The quotient formulas for $\eHK(\Rpd)$, $p>2$, and for $\eHK(\Spd)$, $p>3$, were derived from this result by Castillo-Rey \cite[Section~2]{CR25}; for the quadric, the Hilbert--Kunz function and the quotient formula were obtained by Meng \cite{Men26}, and the quotient formula appears also in \cite{PSSY25}. The proof above will be generalized in Section~\ref{sec:diag}.

\begin{corollary}\label{cor:trig}
Let $p$ be an odd prime and $d\ge1$, and let $\Sigma_r(p):=\sum_{k=0}^{p-1}\sec^r\bigl(\frac{2k\pi}p\bigr)$ for $r\ge0$.
\begin{enumerate}
\item[\textup{(1)}] We have
\[
\omega_{p,d}=\frac{(-1)^{\eta(d+1)}}p\,\Sigma_{d-1}(p),\qquad h_p(\Rpd)-p^d=\frac{(-1)^{\eta(d+1)}}p\bigl(\Sigma_{d+1}(p)-\Sigma_{d-1}(p)\bigr)=\omega_{p,d+2}-\omega_{p,d},
\]
and therefore
\begin{equation}\label{eq:alphasec}
\eHK(\Rpd)=1+\frac{\omega_{p,d+2}-\omega_{p,d}}{p^d-\omega_{p,d}}=\frac{p^{d+1}+(-1)^{\eta(d+1)}\bigl(\Sigma_{d+1}(p)-2\Sigma_{d-1}(p)\bigr)}{p^{d+1}-(-1)^{\eta(d+1)}\Sigma_{d-1}(p)}.
\end{equation}
\item[\textup{(2)}] We have
\begin{equation}\label{eq:hpS}
h_p(\Spd)-p^d=\frac1p\sum_{\substack{1\le l<p\\ l\text{ odd}}}\cot(l\vth)\,S_l\,\frac{\epsilon_l^{\,d}}{\sin^d(l\vth)},\qquad S_l:=\sum_{i=0}^2\sin\Bigl(\Bigl\lceil\frac{p-i}3\Bigr\rceil t_l\Bigr),
\end{equation}
and, for $p\ge5$,
\begin{equation}\label{eq:omegaprime}
\omega'_{p,d}=\frac{(-1)^{\eta d+\zeta}}p\Bigl(1+2\sum_{i=1}^\eta(-1)^{id}\cos\bigl((2\zeta+1)\,t_i\bigr)\sec^{d-1}(t_i)\Bigr).
\end{equation}
\end{enumerate}
\end{corollary}

\begin{proof}
(1) The numbers $\cos(2k\pi/p)$ with $1\le k\le p-1$ are the numbers $\cos(t_j)$ with $j$ even, $2\le j\le p-1$, each taken twice. For $1\le i\le\eta$ let $j=i$ if $i$ is even and $j=p-i$ if $i$ is odd; this is a bijection onto these even $j$, and $\cos(t_j)=(-1)^i\cos(t_i)$. Hence $\Sigma_r(p)=1+2\sum_{i=1}^\eta(-1)^{ir}\sec^r(t_i)$, and \eqref{eq:mulambdaeta} with $n=d+1$ and $j=0$ becomes the formula for $\omega_{p,d}$. Next, by \eqref{eq:hqtwo} and \eqref{eq:mudeltau} with $i=1$ and $n=d+1$,
\[
h_p(\Rpd)-p^d=\frac1p\sum_{\substack{1\le l<p\\ l\text{ odd}}}2\cos^2(l\vth)\,\frac{\epsilon_l^{\,d+1}}{\sin^{d+1}(l\vth)},
\]
because $\cot(l\vth)\sin(t_l)=2\cos^2(l\vth)$. Substitute $l=p-2i$ with $1\le i\le\eta$. Then $l\vth=\frac\pi2-t_i$ and $\epsilon_l=(-1)^{\eta+i}$, and $2\sin^2(t_i)\sec^{d+1}(t_i)=2\sec^{d+1}(t_i)-2\sec^{d-1}(t_i)$; so the sum is $(-1)^{\eta(d+1)}\bigl(\Sigma_{d+1}(p)-\Sigma_{d-1}(p)\bigr)$. This is $p\,(\omega_{p,d+2}-\omega_{p,d})$, because $d+3$ and $d+1$ have the same parity, and Theorem~\ref{thm:HKtwo}(1) gives \eqref{eq:alphasec}.

(2) By \eqref{eq:hqtwo}, $h_p(\Spd)=\sum_{i=0}^2\mu\bigl(\delta_{\lceil(p-i)/3\rceil}u_p^{\,d}\bigr)$. We apply \eqref{eq:mudeltau} with $n=d$ to each of the three terms; the leading terms add up to $p^d$, because the three sizes add up to $p$. Formula \eqref{eq:omegaprime} is \eqref{eq:mulambdaeta} with $n=d$ and $j=\zeta$.
\end{proof}

The second expression in \eqref{eq:alphasec} is the formula stated in \cite[Section~4.1]{CSR26}; an equivalent formula is given in \cite[Remark~4.3]{Men26}. By \eqref{eq:alphasec} the Hilbert--Kunz multiplicities of the quadrics of all dimensions are determined by the one sequence of integers $\omega_{p,d}=\mu(\lambda_\eta^{\,d+1})$.

\begin{remark}\label{rem:closedp}
The numbers $\cos(2k\pi/p)$, $0\le k<p$, are the roots of $T_p(X)-1$, where $T_p$ denotes the Chebyshev polynomial of the first kind, each counted with its multiplicity. Taking the logarithmic derivative and expanding at $X=0$ we find $\sum_{r\ge0}\Sigma_{r+1}(p)X^r=T_p'(X)/(1-T_p(X))$. The polynomial $T_p(X)=(-1)^\eta\bigl(pX-\frac16p(p^2-1)X^3+\cdots\bigr)$ is odd, and up to the common sign $(-1)^\eta$ its coefficients are polynomials in $p$. It follows that $\Sigma_r(p)$ is $(-1)^{\eta r}$ times a polynomial in $p$; compare \cite[Section~4.1]{CSR26}. For example $\Sigma_2(p)=p^2$, $\Sigma_3(p)=(-1)^\eta\frac12p(p^2+1)$ and $\Sigma_4(p)=\frac13p^2(p^2+2)$, so that
\[
\omega_{p,2}=1,\qquad\omega_{p,3}=p,\qquad\omega_{p,4}=\frac{p^2+1}2,\qquad\omega_{p,5}=\frac{p(p^2+2)}3,
\]
and \eqref{eq:alphasec} gives $\alpha_{p,2}=\frac32$, $\alpha_{p,3}=\frac43$ and the value $\alpha_{p,4}=(29p^2+15)/(24p^2+12)$ recorded in \cite{WY05}. A recursion for the polynomials $\omega_{p,d}$ which avoids trigonometric sums is given in Proposition~\ref{prop:universal}; with the values \eqref{eq:omega678} one finds in the same way
\[
\alpha_{p,5}=1+\frac{2(p^2+1)}{5(3p^2+2)},\qquad\alpha_{p,6}=1+\frac{61p^4+86p^2+45}{30\,(24p^4+19p^2+9)}.
\]
Rational expressions of this kind in every dimension, in terms of Bernoulli and Euler numbers and of Ehrhart polynomials, are given in \cite{Men26,PSSY25}. By Theorem~\ref{thm:HKtwo}(1), $h_q(R_{p,4})=\bigl((29p^2+15)\,q^4-(5p^2+3)\,(\frac12(p^2+1))^e\bigr)/(24p^2+12)$ for $q=p^e$.
\end{remark}

\begin{example}\label{ex:quadrics35}
By Example~\ref{ex:p35}, for $p=3$ we have $h_3(R_{3,d})=3^d+2^d$ and $\omega_{3,d}=\frac13\bigl(2^d-(-1)^d\bigr)$, so Theorem~\ref{thm:HKtwo}(1) gives $\alpha_{3,d}=1+3\cdot2^d/\bigl(3^{d+1}-2^d+(-1)^d\bigr)$ for $d\ge1$; for $d=4,5$ this is $\frac{23}{19}$ and $\frac{33}{29}$. For $p=5$ we have $h_5(R_{5,d})=5^d+2^dF_{d+2}$ and $\omega_{5,d}=\frac15\bigl(2^dL_{d-1}+1\bigr)$, so $\alpha_{5,d}=1+5\cdot2^dF_{d+2}/\bigl(5^{d+1}-2^dL_{d-1}-1\bigr)$; for $d=4$ this is $\frac{185}{153}$.
\end{example}

\begin{example}\label{ex:A2threefold}
Let $d=3$ and $p\ge5$, and let $\eps=\pm1$ be such that $p\equiv\eps$ modulo $3$. By Proposition~\ref{prop:multrule}, $\lambda_\eta^2=\lambda_0+\dots+\lambda_{p-1}$, while $\lambda_\eta\lambda_\zeta$ is the sum of the $2\zeta+1$ elements $\lambda_k$ with $\eta-\zeta\le k\le\eta+\zeta$. So
\[
\omega'_{p,3}=\mu\bigl(\lambda_\eta^2\cdot\lambda_\eta\lambda_\zeta\bigr)=2\zeta+1=\frac{2p+\eps}3.
\]
The number $h_p(S_{p,3})$ is given by Proposition~\ref{prop:susp}(1), applied to the Jordan type of $u_pv_p$, which is found from the rule $\delta_a\delta_b=\sum_{k=0}^{b-1}\delta_{a+b-1-2k}$ for $b\le a$ and $a+b-1\le p$ (Lemma~\ref{lem:products}(3) and induction on $b$). One finds
\[
h_p(S_{p,3})=p^3+\frac{(p-\eps)(23p^2+23\eps p+8)}{54},\qquad\beta_{p,3}=\frac{77p^2+77\eps p+26}{54p^2+54\eps p+18}.
\]
For $p=5,7,11$ this gives $h_p(S_{p,3})=177,487,1895$ and $\beta_{p,3}=\frac{87}{61},\frac{241}{169},\frac{472}{331}$. The whole Hilbert--Kunz function is then given by Theorem~\ref{thm:HKtwo}(2); for instance $h_{5^e}(S_{5,3})=(87\cdot125^e-26\cdot3^e)/61$. Closed forms in dimensions four and five, and for the hypersurfaces $X_1^2+\dots+X_d^2+Z^a$, are derived in Section~\ref{sec:power}.
\end{example}

Table~\ref{tab:firstlevel} lists the first-level data and the resulting multiplicities for $p=3,5,7$.

\begin{table}[ht]
\centering
\small
\begin{tabular}{cc|rrc|rrc}
$p$ & $d$ & $h_p(\Rpd)$ & $\omega_{p,d}$ & $\alpha_{p,d}$ & $h_p(\Spd)$ & $\omega'_{p,d}$ & $\beta_{p,d}$\\
\midrule
3 & 2 & 13 & 1 & 3/2 & 15 & 0 & 5/3\\
3 & 3 & 35 & 3 & 4/3 & 39 & 0 & 13/9\\
3 & 4 & 97 & 5 & 23/19 & 105 & 0 & 35/27\\
3 & 5 & 275 & 11 & 33/29 & 291 & 0 & 97/81\\
3 & 6 & 793 & 21 & 193/177 & 825 & 0 & 275/243\\
\midrule
5 & 2 & 37 & 1 & 3/2 & 41 & 1 & 5/3\\
5 & 3 & 165 & 5 & 4/3 & 177 & 3 & 87/61\\
5 & 4 & 753 & 13 & 185/153 & 793 & 11 & 391/307\\
5 & 5 & 3541 & 45 & 437/385 & 3669 & 35 & 1817/1545\\
5 & 6 & 16969 & 141 & 601/553 & 17385 & 115 & 157/141\\
\midrule
7 & 2 & 73 & 1 & 3/2 & 81 & 1 & 5/3\\
7 & 3 & 455 & 7 & 4/3 & 487 & 5 & 241/169\\
7 & 4 & 2897 & 25 & 359/297 & 3049 & 23 & 1513/1189\\
7 & 5 & 19047 & 119 & 169/149 & 19719 & 105 & 1401/1193\\
7 & 6 & 127697 & 521 & 15897/14641 & 130737 & 471 & 65133/58589\\
\end{tabular}
\caption{The Hilbert--Kunz functions of $\Rpd$ and $\Spd$ at the first level, the integers $\omega_{p,d}$ and $\omega'_{p,d}$ of Theorem~\ref{thm:HKtwo}, and the Hilbert--Kunz multiplicities.}\label{tab:firstlevel}
\end{table}

\subsection{The size of \texorpdfstring{$\eHK(\Spd)-1$}{eHK(S)-1}}
We express the result in terms of the concave function of \S\ref{ss:concave}. Let $P_q$ be the polygon of \S\ref{ss:concave} for $n=d$, and put $D_q(t):=P_q(t)-t$ and $D(t):=P^{(d)}(t)-t$ for $0\le t\le1$. These functions are concave and vanish at $0$ and $1$, and $D(i/p)=D_p(i/p)$ by Lemma~\ref{lem:grid}. By Lemma~\ref{lem:products}(1), $p^dP_p(i/p)=\mu(\delta_iu_p^{\,d})$, so \eqref{eq:mudeltau} gives, for $0\le i\le p$,
\begin{equation}\label{eq:Dgrid}
p^d\,D_p\bigl(\tfrac ip\bigr)=\frac1p\sum_{\substack{1\le l<p\\ l\text{ odd}}}\cot(l\vth)\,\sin(it_l)\,\frac{\epsilon_l^{\,d}}{\sin^d(l\vth)}.
\end{equation}
In particular $D_p(i/p)=D_p(1-i/p)$. By Propositions~\ref{prop:slopes} and~\ref{prop:compared}(1), $\alpha_{p,d}-1=2D(\frac12)$ and $\beta_{p,d}-1=3D(\frac13)$, while $h_p(\Rpd)/p^d-1=2D_p(\frac12)$ and $h_p(\Spd)/p^d-1=3D_p(\frac13)$. So Theorem~\ref{thm:HKtwo} says that
\begin{equation}\label{eq:Dexact}
D\bigl(\tfrac12\bigr)=\frac{D_p(\frac12)}{1-\omega_{p,d}\,p^{-d}},\qquad D\bigl(\tfrac13\bigr)=\frac{D_p(\frac13)}{1-\omega'_{p,d}\,p^{-d}}.
\end{equation}

The natural scale for these numbers is given by
\[
\rho=\rho_p:=\frac1{p\sin\vth}=\frac1{p\sin(\pi/2p)},
\]
since $p^d\rho^d=\sin^{-d}(\vth)$ is the size of the largest term in the sums of Corollary~\ref{cor:firstlevel}. The function $p\sin(\pi/2p)$ increases with $p$, from $\frac32$ at $p=3$ to the limit $\frac\pi2$; hence $\frac23=\rho_3>\rho_5>\rho_7>\dots>\frac2\pi$. For odd $l$ with $1\le l<p$ we put $r_l:=\sin\vth/\sin(l\vth)$, so that $r_1=1$ and $p^{-d}\sin^{-d}(l\vth)=\rho^dr_l^{\,d}$.

\begin{proposition}\label{prop:upperA2}
Let $p$ be an odd prime.
\begin{enumerate}
\item[\textup{(1)}] For $p\ge5$ and $d\ge1$,
\begin{equation}\label{eq:betarho}
\frac{\beta_{p,d}-1}{\rho^d}=\frac1{1-\omega'_{p,d}\,p^{-d}}\sum_{\substack{1\le l<p\\ l\text{ odd}}}\frac{\cot(l\vth)}p\,S_l\,\epsilon_l^{\,d}\,r_l^{\,d},
\end{equation}
with $S_l$ as in \eqref{eq:hpS}. For $p=3$ and $d\ge1$ we have $(\beta_{3,d}-1)/\rho_3^{\,d}=\frac32$.
\item[\textup{(2)}] For $p\ge5$ and $d\ge8$ we have $0\le\omega'_{p,d}\,p^{-d}<0.004$ and
\begin{equation}\label{eq:betabound}
\beta_{p,d}-1<1.6675\,\rho_p^{\,d}.
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
(1) The first formula is Theorem~\ref{thm:HKtwo}(2) combined with \eqref{eq:hpS}. For $p=3$ we have $\beta_{3,d}-1=(\frac23)^{d-1}$ by \eqref{eq:beta3}, and $\rho_3=\frac23$.

(2) We shall use the following elementary bounds, valid for odd $l$ with $3\le l<p$:
\begin{equation}\label{eq:elem}
r_l\le\frac\pi{2l},\qquad\frac2\pi\le\rho\le\frac23,\qquad\frac{\cot(l\vth)}p\le\frac2{\pi l},\qquad\sum_{\substack{l\ge3\\ l\text{ odd}}}l^{-s}\le3^{-s}\Bigl(1+\frac3{s-1}\Bigr)\quad(s>1).
\end{equation}
The first follows from $\sin(l\vth)\ge2l\vth/\pi$ and $\sin\vth\le\vth$; the third from $\cot y\le1/y$, and it also holds for $l=1$; the fourth by comparison with an integral. We estimate the three ingredients of \eqref{eq:betarho}. For $l=1$, the three numbers $\lceil(p-i)/3\rceil\,t_1$, $i=0,1,2$, lie in the interval $[0,\pi]$, and their mean is $\frac\pi3$. The sine is concave on $[0,\pi]$, so $S_1\le3\sin\frac\pi3$, and the term $l=1$ of the sum is at most $\frac2\pi\cdot\frac{3\sqrt3}2=\frac{3\sqrt3}\pi$. For $l\ge3$ we have $|S_l|\le3$, so by \eqref{eq:elem} these terms contribute at most
\[
\sum_{\substack{l\ge3\\ l\text{ odd}}}\frac2{\pi l}\cdot3\cdot\Bigl(\frac\pi{2l}\Bigr)^d\le\frac2\pi\Bigl(\frac\pi6\Bigr)^d\Bigl(1+\frac3d\Bigr).
\]
For the denominator, $\omega'_{p,d}\le\frac1p\bigl(1+2\sum_{i=1}^\eta\sec^{d-1}(t_i)\bigr)$ by \eqref{eq:omegaprime}, and the numbers $\sec(t_i)$, $1\le i\le\eta$, are the numbers $1/\sin(l\vth)=p\rho\,r_l$ for odd $l=p-2i$. Hence
\[
\frac{\omega'_{p,d}}{p^d}\le\frac1{p^{d+1}}+\frac{2\rho^{d-1}}{p^2}\sum_{\substack{1\le l<p\\ l\text{ odd}}}r_l^{\,d-1}\le\frac1{p^{d+1}}+\frac{2\rho^{d-1}}{p^2}\Bigl(1+\Bigl(\frac\pi6\Bigr)^{d-1}\Bigl(1+\frac3{d-2}\Bigr)\Bigr).
\]
For $p\ge5$ and $d\ge8$ we have $\rho\le\rho_5<0.6473$, and the right side is less than $0.004$. All three bounds decrease, or remain constant, when $d$ increases. Therefore, for all $p\ge5$ and all $d\ge8$,
\[
\frac{\beta_{p,d}-1}{\rho^d}\le\frac1{1-0.004}\Bigl(\frac{3\sqrt3}\pi+\frac2\pi\Bigl(\frac\pi6\Bigr)^8\Bigl(1+\frac38\Bigr)\Bigr)<1.6675,
\]
because $\frac{3\sqrt3}\pi<1.6540$ and $\frac2\pi(\frac\pi6)^8\cdot\frac{11}8<0.0050$.
\end{proof}

By the proof, $(\beta_{p,d}-1)/\rho_p^{\,d}$ is close to $3\sqrt3/\pi=1.6539\ldots$ when $p$ and $d$ are large; for $p=5$ and $d=8$ one has $h_5(S_{5,8})=409057$, $\omega'_{5,8}=1203$ and $\beta_{5,8}=\frac{203927}{194711}$, so that $(\beta_{5,8}-1)/\rho_5^{\,8}=1.537\ldots$.

\begin{remark}\label{rem:firstlevelonly}
The estimate \eqref{eq:betabound} rests on Theorem~\ref{thm:HKtwo}, and therefore on Theorem~\ref{thm:theta}. For the application in Section~\ref{sec:quadrics} this can be avoided. The function $D$ is concave and agrees with $D_p$ on the grid $\frac1p\ZZ$. So $D(\frac13)$ is bounded above by the linear extrapolation of $D_p$ from two neighboring grid points on the same side of $\frac13$, and also by the central value $D_p(\frac{p-1}{2p})$, because the two central grid values are equal. These bounds involve the first level only, through \eqref{eq:Dgrid}. For $d=8$ the first gives $4(\beta_{p,d}-1)/\rho^d<6.81$ for all $p\ge11$, and the second gives $7.03$ for $p=5$ and $7.33$ for $p=7$, in place of $4\cdot1.6675=6.67$. They still lie below the corresponding lower bounds $6.99$, $7.09$ and $7.34$ which are found for pairs of quadrics in the proof of Theorem~\ref{thm:twoquadrics}.
\end{remark}

\section{Complete intersections of two quadrics}\label{sec:quadrics}

In this section we prove Theorem~\ref{thm:twoeq}. For odd $p$ it is a consequence of the following theorem on arbitrary pairs of equations of order two.

\begin{theorem}\label{thm:twoquadrics}
Let $p$ be an odd prime, let $d\ge8$ and $N=d+2$, and let $T=K\ps{X_1,\dots,X_N}$ be a power series ring over a field $K$ of characteristic $p$, with maximal ideal $\fn$. For all $f,g\in\fn^2$,
\[
p^{-d}\,\len_T\bigl(T/(\fn^{[p]},f,g)\bigr)-1\ \ge\ 4\bigl(\eHK(\Spd)-1\bigr),
\]
and the inequality is strict if $d\ge9$. If moreover $f,g$ is a regular sequence, then $\eHK\bigl(T/(f,g)\bigr)-1\ge4\bigl(\eHK(\Spd)-1\bigr)$, with strict inequality if $d\ge9$.
\end{theorem}

The proof works at the first Frobenius level. We reduce to a pair of diagonal quadrics $F=\sum X_i^2$, $U=\sum c_iX_i^2$, determine the degrees in which the Jordan chains of $F$ of length less than $p$ lie, and bound the number of Jordan blocks of $U$ on the cokernel of $F$ from below by the dimension of that cokernel in two residue classes of degrees modulo $2p$. A finite Fourier transform evaluates this dimension as a trigonometric sum, which is then compared with \eqref{eq:betabound}. In characteristic two the argument is a count in an algebra with squarefree relations.

\subsection{Reduction to a pair of diagonal quadrics}\label{ss:diagred}
Let $p$ be odd and let $f,g\in\fn^2$ be as in Theorem~\ref{thm:twoquadrics}. In \S\S\ref{ss:diagred}--\ref{ss:count} the number $d=N-2\ge0$ is arbitrary. Extend $K$ to an algebraically closed field $\kappa$; this changes no length. Put $W_N=\kappa[X_1,\dots,X_N]/(X_1^p,\dots,X_N^p)$, so that $\len_T(T/(\fn^{[p]},f,g))=\dim_\kappa W_N/(f,g)$, where we use the same letters for the images of $f$ and $g$ in $W_N$. The dimension of $W_N/(f,g)$ is the corank of the linear map $W_N^2\to W_N$, $(a,b)\mapsto af+bg$, whose matrix has entries linear in the coefficients of $f$ and $g$. The corank of a matrix is upper semicontinuous, so it suffices to prove the lower bound of Theorem~\ref{thm:twoquadrics} for the pairs in a nonempty open subset of the affine space of pairs.

Let $\mathsf A$ and $\mathsf B$ be the symmetric matrices of the quadratic parts of $f$ and $g$. For a general pair, $\mathsf A$ is invertible and the endomorphism $\varphi=\mathsf A^{-1}\mathsf B$ has $N$ distinct eigenvalues $c_1,\dots,c_N$; these are open conditions, and they are satisfied by a diagonal pair. The endomorphism $\varphi$ is self-adjoint for the bilinear form $\mathsf A$, so eigenvectors $v_i,v_j$ for distinct eigenvalues are orthogonal for $\mathsf A$, and since $\mathsf A$ is nondegenerate we may scale them so that $\mathsf A(v_i,v_i)=1$. In the coordinates given by the basis $v_1,\dots,v_N$ the quadratic parts are
\[
F=\sum_{i=1}^NX_i^2,\qquad U=\sum_{i=1}^Nc_iX_i^2,\qquad c_i\ne c_j\ (i\ne j).
\]
In $W_N$ every substitution $X_i\mapsto X_i+\varphi_i$, with $\varphi_i$ in the square of the maximal ideal, is an automorphism. We remove the terms of degree $a\ge3$ from $f$ and $g$ by induction on $a$, assuming that $f\equiv F$ and $g\equiv U$ modulo terms of degree at least $a$. A pure power $X_i^a$ which occurs in $f$ or $g$ is removed by subtracting multiples of $X_i^{a-2}f$ from both equations; this is an invertible change of generators of the ideal $(f,g)$, and the only new terms of degree $a$ are mixed monomials. A monomial $w$ of degree $a$ which is divisible by $X_iX_j$ with $i\ne j$ is removed from both equations simultaneously by a substitution $X_i\mapsto X_i+c\,w/X_i$, $X_j\mapsto X_j+c'w/X_j$ with $c,c'\in\kappa$: it changes $(f,g)$ by $2w\,\bigl(c\,(1,c_i)+c'(1,c_j)\bigr)$ plus terms of degree greater than $a$, and the vectors $(1,c_i)$ and $(1,c_j)$ are independent. The induction stops because $W_N$ has no elements of degree greater than $N(p-1)$. Therefore
\[
\dim_\kappa W_N/(f,g)=\dim_\kappa W_N/(F,U)\qquad\text{for a general pair }(f,g).
\]
The estimate proved below holds for $F=\sum X_i^2$ and every homogeneous quadric $U$.

\subsection{Homogeneous Jordan bases}
\begin{lemma}\label{lem:graded}
Let $z$ be a nilpotent endomorphism, homogeneous of positive degree, of a finite-dimensional graded vector space $Y$. Then $Y$ has a Jordan basis for $z$ consisting of homogeneous Jordan chains. The number of chains of a given length starting in a given degree is determined by the graded $\kappa[z]$-module $Y$.
\end{lemma}

\begin{proof}
The subspaces $K_j=\ker z\cap z^{j-1}Y$ are graded and decreasing. For each $j$ choose homogeneous elements of $K_j$ forming a basis of $K_j/K_{j+1}$, and write each as $z^{j-1}v$ with $v$ homogeneous. The resulting chains $v,zv,\dots,z^{j-1}v$ end in a basis of $\ker z$. They are independent: in a dependence, apply $z^m$, where $m$ is the largest number of steps still to go to the end of a chain among the vectors with nonzero coefficient; this gives a dependence among the last vectors. They span, because their number is $\sum_jj\dim(K_j/K_{j+1})=\sum_j\dim K_j=\dim Y$. The graded dimensions of the quotients $K_j/K_{j+1}$ determine lengths and degrees.
\end{proof}

The numbers of chains of given length and initial degree form the \emph{Jordan degree type} of $z$ in the sense of \cite{IMM22}. Grade $W_n=\kappa[X_1,\dots,X_n]/(X_i^p)$ by degree. For an endomorphism of degree two, a homogeneous Jordan chain of length $j$ with initial degree $c-j+1$ occupies the degrees $c-j+1,c-j+3,\dots,c+j-1$; we call $c$ its \emph{center}. Write $V_j$ for a graded Jordan block of size $j$ and center $0$.

\begin{lemma}\label{lem:centers}
All homogeneous Jordan chains of $F=\sum_{i=1}^nX_i^2$ on $W_n$ of length less than $p$ have center $M_n=n(p-1)/2$.
\end{lemma}

\begin{proof}
In a tensor product of graded blocks we use the sum of the two endomorphisms. First, $V_p\otimes V_j$ consists of blocks of size $p$ for $j\le p$: in $\kappa[u,v]/(u^p,v^j)$ replace $u$ by $u'=u+v$; since $u^p=u'^p$, the algebra is free over $\kappa[u']/(u'^p)$. Second, $V_2\otimes V_j\cong V_{j+1}\oplus V_{j-1}$, with center $0$, for $1<j<p$: in $\kappa[u,v]/(u^2,v^j)$ the $j$th power of $u+v$ is $j\,uv^{j-1}\ne0$, which gives a chain from the bottom degree to the top degree; the quotient by $u+v$ has dimension two, so there are two chains, and the degrees not used by the first force the second to have length $j-1$ and center zero. Third, all blocks of size less than $p$ of $V_a\otimes V_b$ have center $0$, for $a,b\le p$: this is proved by induction on $a$, because for $1\le a<p$ the module $V_{a+1}\otimes V_b$ is a graded direct summand of $V_2\otimes(V_a\otimes V_b)$, and by the first two statements tensoring with $V_2$ takes a block of size less than $p$ and center $0$ to blocks of center $0$, and a block of size $p$ to blocks of size $p$. Finally, multiplication by $X^2$ on $\kappa[X]/(X^p)$ has two Jordan chains, on the even and on the odd powers, of lengths $(p\pm1)/2<p$, both with center $(p-1)/2$. Tensoring $n$ such factors proves the lemma.
\end{proof}

\subsection{Counting in two residue classes}\label{ss:count}
We return to $N=d+2$ variables, with $F=\sum_{i=1}^NX_i^2$ and a homogeneous quadric $U$, and put
\[
M=\tfrac12N(p-1),\qquad\ol W=W_N/FW_N.
\]
For a finite-dimensional graded vector space $Y$ write $\Hilb_Y(\zeta)=\sum_j(\dim_\kappa Y_j)\,\zeta^j$. Since $1+\zeta+\dots+\zeta^{p-1}=e^{i(p-1)t/2}\sin(pt/2)/\sin(t/2)$ for $\zeta=e^{it}$, the function
\[
H(t):=e^{-iMt}\,\Hilb_{W_N}(e^{it})=\Bigl(\frac{\sin(pt/2)}{\sin(t/2)}\Bigr)^N
\]
is a real trigonometric polynomial. We put also $\xi(t):=e^{-i(M+1)t}\,\Hilb_{\ol W}(e^{it})$.

Choose a homogeneous Jordan basis for $F$ on $W_N$. For $1\le j<p$ let $m_j$ be the number of chains of length $j$; by Lemma~\ref{lem:centers} all of them have center $M$. Let $\phi(t):=\sum e^{i(c-M)t}$, the sum being over the centers $c$ of the chains of length $p$. The Hilbert series of a chain of length $j$ and center $c$ at $\zeta=e^{it}$ is $e^{ict}\sin(jt)/\sin t$. Summing over all chains and multiplying by $e^{-iMt}\sin t$ we get
\begin{equation}\label{eq:sinH}
\sin(t)\,H(t)=\phi(t)\sin(pt)+\sum_{j=1}^{p-1}m_j\sin(jt).
\end{equation}
The first vectors of the chains form a homogeneous basis of $\ol W$, and the first vector of a chain of length $j$ and center $c$ has degree $c-j+1$. Hence
\begin{equation}\label{eq:xi}
\xi(t)=e^{-ipt}\phi(t)+\sum_{j=1}^{p-1}m_j\,e^{-ijt}.
\end{equation}
For $l\in\ZZ$ we have $\sin(pt_l)=0$ and $\cos(pt_l)=e^{-ipt_l}=(-1)^l$. Differentiating \eqref{eq:sinH} at $t=t_l$ gives $\bigl(\sin(t)H(t)\bigr)'\big|_{t=t_l}=p\,(-1)^l\phi(t_l)+\sum_jj\,m_j\cos(jt_l)$, and substituting the resulting value of $(-1)^l\phi(t_l)$ into \eqref{eq:xi} we find
\begin{equation}\label{eq:xitl}
\xi(t_l)=\frac1p\bigl(\sin(t)H(t)\bigr)'\Big|_{t=t_l}+\sum_{j=1}^{p-1}m_j\Bigl[\Bigl(1-\frac j{2p}\Bigr)e^{-ijt_l}-\frac j{2p}\,e^{ijt_l}\Bigr].
\end{equation}
In this formula the unknown centers of the chains of length $p$ have disappeared. For a residue $r$ modulo $2p$ let $\xi_r$ denote the sum of the dimensions of the graded pieces $\ol W_i$ with $i-M-1\equiv r\pmod{2p}$. Since $t_l=2\pi l/(2p)$, finite Fourier inversion gives $\xi_r=\frac1{2p}\sum_{l=0}^{2p-1}\xi(t_l)\,e^{-irt_l}$.

\begin{lemma}\label{lem:twoclass}
For every homogeneous quadric $U$,
\begin{equation}\label{eq:twoclass}
\dim_\kappa W_N/(F,U)=\dim_\kappa\ol W/U\ol W\ \ge\ \xi_{-p}+\xi_{1-p}.
\end{equation}
\end{lemma}

\begin{proof}
Multiplication by $U$ on $\ol W$ is homogeneous of degree two, and its $p$th power is zero. Choose a homogeneous Jordan basis of $U$ on $\ol W$ (Lemma~\ref{lem:graded}); the number of its chains is $\dim_\kappa\ol W/U\ol W$. A chain of length $j\le p$ occupies degrees $c',c'+2,\dots,c'+2(j-1)$. No two of these are congruent modulo $2p$, and all of them have the same parity. The classes of $-p$ and $1-p$ have different parities. So each chain has at most one vector in the union of the two classes, and summing over the chains gives the inequality.
\end{proof}

We evaluate the right-hand side. Since $e^{ipt_l}=(-1)^l$,
\[
\xi_{-p}+\xi_{1-p}=\frac1{2p}\sum_{l=0}^{2p-1}(-1)^l\bigl(1+e^{-it_l}\bigr)\,\xi(t_l),
\]
and we insert \eqref{eq:xitl}. The term $l=0$ of the derivative is $(\sin(t)H(t))'|_{t=0}=H(0)=p^N$ with the multiplier $2$, and contributes $p^{N-2}=p^d$. If $l\ne0$ is even, then $H$ vanishes to order $N\ge2$ at $t_l$, so the derivative of $\sin(t)H(t)$ vanishes there. Let $l$ be odd. Then $\sin(pt_l/2)=\epsilon_l$ and $\cos(pt_l/2)=0$, so $H(t_l)=\epsilon_l^N/\sin^N(t_l/2)$ and $H'(t_l)=-\frac N2\cot(t_l/2)\,H(t_l)$, and therefore
\[
\bigl(\sin(t)H(t)\bigr)'\Big|_{t=t_l}=\bigl(\cos t_l-N\cos^2(t_l/2)\bigr)\,\frac{\epsilon_l^N}{\sin^N(t_l/2)}.
\]
This expression takes the same value at $l$ and at $2p-l$. The multiplier $(-1)^l(1+e^{-it_l})$ vanishes at $l=p$, and for $l$ and $2p-l$ the two multipliers add up to $-2(1+\cos t_l)$. Since $t_l/2=l\vth$, we have $1+\cos t_l=2\cos^2(l\vth)$ and $N\cos^2(l\vth)-\cos(2l\vth)=d\cos^2(l\vth)+1$. So the odd indices contribute
\[
\frac1{p^2}\sum_{\substack{1\le l<p\\ l\text{ odd}}}2\cos^2(l\vth)\,\bigl(d\cos^2(l\vth)+1\bigr)\,\frac{\epsilon_l^N}{\sin^N(l\vth)}.
\]
Finally, the average over $l$ of $e^{i(m-r)t_l}$ is $1$ if $m\equiv r\pmod{2p}$ and $0$ otherwise. Among the exponents $\pm j$ with $1\le j<p$ which occur in \eqref{eq:xitl}, only $-(p-1)$ lies in one of the two classes $-p$, $1-p$. So the second term of \eqref{eq:xitl} contributes exactly $\frac{p+1}{2p}\,m_{p-1}$, and by \eqref{eq:mj} with $n=N$ and $j=p-1$,
\[
m_{p-1}=\frac2p\sum_{\substack{1\le l<p\\ l\text{ odd}}}\sin^2(2l\vth)\,\frac{\epsilon_l^N}{\sin^N(l\vth)}.
\]
With $\rho=1/(p\sin\vth)$ and $r_l=\sin\vth/\sin(l\vth)$ as in Section~\ref{sec:odd}, put, for odd $1\le l<p$,
\[
A_l:=2\rho^2\cos^2(l\vth)\,\bigl(d\cos^2(l\vth)+1\bigr),\qquad C_l:=\rho^2(p+1)\sin^2(2l\vth).
\]
Note that $p^{-(d+2)}\sin^{-N}(l\vth)=\rho^{d+2}r_l^{\,d+2}$ and that $\epsilon_l^N=\epsilon_l^{\,d}$. Collecting the three contributions, dividing by $p^d$, subtracting one and dividing by $\rho^d$, we obtain from \eqref{eq:twoclass}:

\begin{proposition}\label{prop:twoclasscount}
Let $p$ be odd, $d\ge0$, $N=d+2$, $F=\sum_{i=1}^NX_i^2$, and let $U$ be any homogeneous quadric in $X_1,\dots,X_N$. Then
\begin{equation}\label{eq:twoclasscount}
\frac{p^{-d}\dim_\kappa W_N/(F,U)-1}{\rho^d}\ \ge\ \frac{p^{-d}(\xi_{-p}+\xi_{1-p})-1}{\rho^d}=\sum_{\substack{1\le l<p\\ l\text{ odd}}}(A_l+C_l)\,\epsilon_l^{\,d}\,r_l^{\,d+2}.
\end{equation}
Moreover the sum of the terms with $C_l$ is nonnegative: it equals $\frac{p+1}{2p}\,m_{p-1}\,p^{-d}\rho^{-d}$.
\end{proposition}

\subsection{Comparison of the two sums}
By \eqref{eq:twoclasscount}, the first assertion of Theorem~\ref{thm:twoquadrics} for the pair $(F,U)$ follows from the inequality
\begin{equation}\label{eq:compare}
\sum_{\substack{1\le l<p\\ l\text{ odd}}}(A_l+C_l)\,\epsilon_l^{\,d}\,r_l^{\,d+2}\ \ge\ \frac{4\,(\beta_{p,d}-1)}{\rho^d}\qquad(d\ge8),
\end{equation}
with strict inequality for $d\ge9$. By Proposition~\ref{prop:upperA2}, the right side is equal to $6$ for $p=3$, and it is less than $4\cdot1.6675=6.67$ for $p\ge5$ and $d\ge8$. For the left side we use the bounds \eqref{eq:elem}.

\begin{proof}[Proof of Theorem~\ref{thm:twoquadrics}]
Let $p=3$. Only $l=1$ occurs, $\vth=\pi/6$, $\rho=\frac23$ and $r_1=1$. One computes $A_1=\frac d2+\frac23$ and $C_1=\frac43$, so \eqref{eq:compare} reads $\frac d2+2\ge6$: it is true for $d\ge8$ and strict for $d\ge9$.

Let $p\ge11$. We drop the sum of the $C_l$, which is nonnegative by Proposition~\ref{prop:twoclasscount}, and estimate the terms with $l\ge3$ by their absolute values, using $A_l\le2\rho^2(d+1)\le\frac89(d+1)$. For the leading term we use $\rho\ge\frac2\pi$ and $\cos^2\vth\ge c:=1-(\pi/22)^2$. This gives
\[
\sum_{\substack{1\le l<p\\ l\text{ odd}}}(A_l+C_l)\,\epsilon_l^{\,d}\,r_l^{\,d+2}\ \ge\ \frac8{\pi^2}\,c\,(dc+1)-\frac89\,(d+1)\Bigl(\frac\pi6\Bigr)^{d+2}\Bigl(1+\frac3{d+1}\Bigr).
\]
The first term on the right increases with $d$, and the second, which is $\frac89(d+4)(\frac\pi6)^{d+2}$, decreases. At $d=8$ the right side is greater than $6.99$. So the left side of \eqref{eq:compare} exceeds $6.99$ for all $p\ge11$ and $d\ge8$.

Let $p=5$ or $p=7$. There are at most two odd indices $l\ge3$, and for them $r_l\le r_3=1/(3-4\sin^2\vth)<\frac25$ and $A_l+C_l\le2\rho^2(d+1)+\rho^2(p+1)\le\frac89(d+5)$. So the terms with $l\ge3$ contribute at most $\frac{16}9(d+5)(\frac25)^{d+2}$ in absolute value; this decreases with $d$ and is less than $0.003$ at $d=8$. The leading term $A_1+C_1$ increases with $d$, and at $d=8$ it is
\[
A_1+C_1=2\rho^2\cos^2\vth\,(8\cos^2\vth+1)+\frac{4(p+1)\cos^2\vth}{p^2},
\]
which exceeds $7.10$ for $p=5$ and $7.35$ for $p=7$. (Use $0.30901<\sin\frac\pi{10}<0.30903$, $0.95105<\cos\frac\pi{10}<0.95107$, $0.22251<\sin\frac\pi{14}<0.22253$, $0.97492<\cos\frac\pi{14}<0.97494$.) So the left side of \eqref{eq:compare} exceeds $7.09$ for all $d\ge8$.

Thus for $p\ge5$ and $d\ge8$ the left side of \eqref{eq:compare} is greater than $6.99$ and its right side is less than $6.67$. By \eqref{eq:twoclasscount} this gives the first assertion of the theorem for the pair $(F,U)$, hence for a general pair by \S\ref{ss:diagred}, hence for all pairs by semicontinuity; strictness is preserved, because the colength can only increase under specialization. For the last assertion, if $f,g$ is a regular sequence, then $T/(f,g)$ has dimension $d$, and Lemma~\ref{lem:monotone} gives $h_q(T/(f,g))/q^d\ge h_p(T/(f,g))/p^d$ for all $q\ge p$.
\end{proof}

\begin{remark}\label{rem:boundary}
For $p=3$ the two-class count is $\xi_{-3}+\xi_{-2}=3^d+2^{d-1}(d+4)$, and $\beta_{3,d}-1=(\frac23)^{d-1}$. For $d=8$ the count is $3^8+6\cdot2^8$ and $3^8\cdot4(\beta_{3,8}-1)=6\cdot2^8$: the lower bound is exactly four times the excess of the $A_2$ hypersurface. The restriction $d\ge8$ in Theorem~\ref{thm:twoquadrics} cannot be removed at the first Frobenius level. A computation with the pairs $F=\sum X_i^2$, $U=\sum c_iX_i^2$ with distinct coefficients $c_i\in\FF_{27}$ gives, for $N=2,\dots,10$, the colengths $4,9,22,56,146,388,1050,2892,8098$ in $W_N$, which exceed the two-class count by one in each case; for $N=9$, that is $d=7$, the colength $2892$ is smaller than $3^7(1+4(\beta_{3,7}-1))=2955$. Some restriction is necessary also in the limit: for $d=2$ and odd $p$, the ring $B'$ of Theorem~\ref{thm:twoeq} with $f=g=s_1s_2$ is the union of the two quadric cones $z=\pm t$, $t^2=s_1s_2$, so that $\eHK(B')=3$ by Proposition~\ref{prop:assoc}, whereas $1+4(\eHK(S_{p,2})-1)=\frac{11}3$. We do not know the smallest $d$ for which the conclusion of Theorem~\ref{thm:twoeq} holds.
\end{remark}

\subsection{Characteristic two}
\begin{lemma}\label{lem:char2}
Let $D$ be a power series ring in $d\ge8$ variables over a field of characteristic two, with maximal ideal $\ft$, and $f,g\in\ft^2$. Then
\[
2^{-d}\,\len\bigl(D/(\ft^{[2]},f,g)\bigr)-\tfrac14\ \ge\ b_d,
\]
with strict inequality if $d\ge9$. For even $d=2r$ and a general pair the length is $2^{2r-2}+(r+3)\,2^{r-2}$.
\end{lemma}

\begin{proof}
Extend the field to its algebraic closure $\kappa$, and let $\Lambda=\kappa[s_1,\dots,s_d]/(s_1^2,\dots,s_d^2)$. In characteristic two the square of every element of its maximal ideal is zero; so every substitution $s_i\mapsto(\text{linear form})+(\text{higher terms})$ with invertible linear part is an automorphism of $\Lambda$. The length in question is the corank of the matrix of $(a,b)\mapsto af+bg$ on $\Lambda^2$, which is upper semicontinuous in the coefficients of $f,g$; so it suffices to bound it for a general pair.

Let $d=2r$ be even. Modulo squares, the quadratic part of $f$ is $\sum_{i<j}a_{ij}s_is_j$, an alternating matrix $\mathsf A$; similarly $\mathsf B$ for $g$. For a general pair $\mathsf A$ is invertible and the polynomial $\Pf(\mathsf B-\lambda\mathsf A)$ has $r$ distinct roots $c_1,\dots,c_r$. The endomorphism $\varphi=\mathsf A^{-1}\mathsf B$ is self-adjoint for the form $\mathsf A$, and its characteristic polynomial is the square of a Pfaffian, so each $c_i$ has a generalized eigenspace $E_i$ of dimension two. For $i\ne j$ these are orthogonal for $\mathsf A$: a power of $\varphi-c_i$ kills $E_i$ and is invertible on $E_j$, and it can be moved from one argument of the pairing to the other. So $\mathsf A$ is nondegenerate on each plane $E_i$, and $\mathsf B$, being alternating on a plane, is proportional to $\mathsf A$ there, necessarily by the factor $c_i$. Choosing bases $u_i,v_i$ of the $E_i$ with $\mathsf A(u_i,v_i)=1$ we get, modulo terms of degree at least three,
\[
f\equiv\sum_iu_iv_i,\qquad g\equiv\sum_ic_iu_iv_i,\qquad c_i\ne c_j\ (i\ne j).
\]
A squarefree monomial $w$ of degree $a\ge3$ involves variables $y_i,y_j$ from two different planes $E_i,E_j$. Let $y_i'$ be the partner of $y_i$ in its plane. The substitution $y_i'\mapsto y_i'+c\,w/y_i$ changes $(f,g)$ by $c\,w\,(1,c_i)$ plus terms of degree greater than $a$, and similarly for $j$. As $(1,c_i)$ and $(1,c_j)$ are independent, any multiples of $w$ can be removed from $f$ and $g$ simultaneously without changing lower degrees. Induction on the degree brings the pair to $F=\sum u_iv_i$, $G=\sum c_iu_iv_i$ exactly.

The algebra $\Lambda$ is the tensor product of the algebras $\Lambda_i=\kappa[u_i,v_i]/(u_i^2,v_i^2)$. Under multiplication by $\tau_i=u_iv_i$ each $\Lambda_i$ splits into the two lines $\kappa u_i$, $\kappa v_i$, killed by $\tau_i$, and the plane spanned by $1,\tau_i$. Choose for $j$ of the indices the plane and for the others one of the two lines ($2^{r-j}$ choices). The corresponding summand of $\Lambda$ is an algebra with squarefree relations on the $j$ chosen generators $\tau_i$, on which $F$ and $G$ act as the linear forms $\sum\tau_i$ and $\sum c_i\tau_i$, of joint rank $\min(j,2)$. Linear changes of the $\tau_i$ preserve the relations, so the quotient by the two forms has dimension $2^{\max(j-2,0)}$. Hence
\[
\len\bigl(\Lambda/(F,G)\bigr)=\sum_{j=0}^r\binom rj\,2^{r-j}\,2^{\max(j-2,0)}=2^{2r-2}+(r+3)\,2^{r-2}.
\]
Thus $2^{-d}\len-\frac14=(r+3)\,2^{-r-2}$, and $b_{2r}=\frac43\,2^{-r}$; so the inequality holds, strictly, for $r\ge4$.

Let $d=2r-1$ be odd. Add a free variable $s_{2r}$. This doubles the length, and the pair is a special pair in $2r$ variables; so the length is at least half the general value in $2r$ variables, and $2^{-d}\len-\frac14$ is again at least $(r+3)\,2^{-r-2}$, to be compared with $b_{2r-1}=2^{1-r}$: the inequality holds for $r\ge5$ and is strict for $r\ge6$. For $d=9$ discard all monomials of degree at least five. The remaining space has dimension $\sum_{i\le4}\binom9i=256$, and the image of multiplication by $f$ or by $g$ has dimension at most $\sum_{i\le2}\binom9i=46$. So the length is at least $256-2\cdot46=164>160=2^9(\frac14+b_9)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:twoeq}]
The ring $B'$ is free of rank four over $D$, with basis $1,t,z,tz$; so it has dimension $d$, and it is the quotient of the power series ring $T=D\ps{t,z}$ of dimension $N=d+2$ by the two elements $t^2-f$ and $z^2-g$, which lie in the square of its maximal ideal. Thus $B'$ is a complete intersection, and Lemma~\ref{lem:monotone} gives $\eHK(B')\ge h_p(B')/p^d$, the first inequality of \eqref{eq:twoeq}. The third inequality is Proposition~\ref{prop:compared}. For the second inequality let first $p$ be odd. Then Theorem~\ref{thm:twoquadrics} applies to $T$ and the two equations, and gives $h_p(B')\ge a_{p,d}$, with strict inequality for $d\ge9$. Let now $p=2$. Modulo the Frobenius power of the maximal ideal of $B'$ the squares of $t$ and $z$ vanish, so $h_2(B')=4\,\len\bigl(D/(\ft^{[2]},f,g)\bigr)$. By Lemma~\ref{lem:char2} and \eqref{eq:bdbound}, $2^{-d}h_2(B')-1\ge4b_d\ge4(\beta_{2,d}-1)$, and the first inequality is strict for $d\ge9$. In both cases, for $d\ge9$ the integer $h_p(B')$ is greater than $a_{p,d}$, hence at least $\lfloor a_{p,d}\rfloor+1$, which is \eqref{eq:margin}.
\end{proof}

\section{Hypersurfaces with the Hilbert--Kunz multiplicity of \texorpdfstring{$\Spd$}{S}}\label{sec:second}

Which hypersurfaces have the Hilbert--Kunz multiplicity of $\Spd$? If $p$ is odd or $d$ is even, the answer is: only $\Spd$ itself. If $p=2$ and $d$ is odd the answer is different, and it does not involve the cubic part of the equation. The tools are the classification of quadratic forms, the semicontinuity of the rank of a matrix, and the concave function of \S\ref{ss:concave}. Throughout this section the field $\kappa$ is algebraically closed of characteristic $p>0$. The colength $h_q$ is an invariant of the local ring, so a formal change of variables, or multiplication of the equation by a unit, does not affect $h_q(\kappa\ps{X}/(f))$; we call two power series \emph{equivalent} if they differ by such operations.

\subsection{Quadratic parts and normal forms}
For a quadratic form $P$ on $\kappa^n$ let $B_P(v,w)=P(v+w)-P(v)-P(w)$ be its polar form.

\begin{definition}\label{def:singdir}
A vector $v\ne0$ is a \emph{singular direction} of $P$ if $P(v)=0$ and $B_P(v,-)=0$. We put $N(P)=\{v\in\kappa^n\mid B_P(v,-)=0,\ P(v)=0\}$.
\end{definition}

The singular directions are the singular points of the projective quadric $P=0$. The set $N(P)$ is a linear subspace; in odd characteristic it is the radical of $B_P$, and in characteristic two both conditions matter. In every characteristic $N(Q_n)=0$.

\begin{lemma}\label{lem:quadforms}
Let $P$ be a quadratic form on $\kappa^n$.
\begin{enumerate}
\item[\textup{(1)}] If $N(P)=0$, then $P$ is linearly equivalent to $Q_n$.
\item[\textup{(2)}] In linear coordinates $(X,Y)$ such that $Y$ is a system of coordinates on $N(P)$, the form $P$ does not involve $Y$, and it becomes $Q_r(X)$, $r=n-\dim N(P)$, after a linear change of $X$.
\item[\textup{(3)}] Suppose that the coefficients of $P=P_s$ are polynomials in a parameter $s$, and that $N(P_{s_0})=0$ for some $s_0\in\kappa$. Then $P_s$, with $s$ an indeterminate, has no singular direction over an algebraic closure of $\kappa(s)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1), (2) This is the classification of quadratic forms over an algebraically closed field, in the form which is valid in every characteristic; see \cite[Section~7]{EKM08}, where $N(P)$ is called the radical of the quadratic form $P$. For $v\in N(P)$ and any $x$ we have $P(x+v)=P(x)$, so that $P$ is induced by a form on $\kappa^n/N(P)$ which has no singular direction. (3) A vector $v$ is a singular direction of $P_s$ if and only if it is a nontrivial solution of homogeneous equations whose coefficients lie in $\kappa[s]$. By the main theorem of elimination theory \cite[Chapter~14]{Eis95} there are polynomials $g_1,\dots,g_m\in\kappa[s]$ such that, for every field $K\supseteq\kappa$ and every $s_1\in K$, these equations have a nontrivial solution over an algebraic closure of $K$ at $s=s_1$ if and only if $g_1(s_1)=\dots=g_m(s_1)=0$. As there is no solution at $s_0$, not all $g_j$ are zero, and an indeterminate is not a common root of them.
\end{proof}

\begin{lemma}\label{lem:special}
Let $f_s\in\kappa[s]\ps{X_1,\dots,X_N}$ be a power series without constant term whose coefficients are polynomials in a parameter $s$, and fix $q$. Then there is an integer $h_q^{\mathrm{gen}}$ such that $h_q(\kappa\ps{X}/(f_{s_0}))\ge h_q^{\mathrm{gen}}$ for every $s_0\in\kappa$, with equality for all but finitely many $s_0$. Moreover $h_q^{\mathrm{gen}}$ is the value of $h_q$ for the same equation over any field containing $\kappa(s)$, with $s$ an indeterminate.
\end{lemma}

\begin{proof}
Only the finitely many coefficients of the monomials with exponents below $q$ enter the matrix of multiplication by $f_s$ on $W_q$, so its entries lie in $\kappa[s]$. Its rank over $\kappa(s)$ is the rank at all but finitely many $s_0$, an upper bound for the rank at every $s_0$, and it is unchanged by field extension.
\end{proof}

\begin{lemma}\label{lem:split}
Let $f\in\kappa\ps{X_1,\dots,X_r,Y_1,\dots,Y_s}$ have order at least two, with quadratic part $Q_r(X)$. After a formal change of variables which is the identity modulo terms of order two:
\begin{enumerate}
\item[\textup{(a)}] if $p$ is odd or $r$ is even, $f=Q_r(X)+\varphi(Y)$ with $\ord\varphi\ge3$;
\item[\textup{(b)}] if $p=2$ and $r$ is odd, $f=Q_{r-1}(X')+\varphi(W,Y)$ with $\varphi=W^2+(\text{terms of order}\ge3)$, where $W$ is the last of the variables $X$ and $X'$ denotes the others.
\end{enumerate}
In both cases the cubic terms of $\varphi$ which involve only the variables $Y$ are those of $f$.
\end{lemma}

\begin{proof}
Call a variable \emph{paired} if it occurs in a hyperbolic pair $U_iV_i$ of the quadratic part. Suppose that for some $m\ge3$ no term of degree between $3$ and $m-1$ involves a paired variable. Write the part of degree $m$ which involves paired variables as $\sum_i(U_ib_i+V_ib_i')$ with forms $b_i,b_i'$ of degree $m-1$, and substitute simultaneously $V_i\mapsto V_i-b_i$, $U_i\mapsto U_i-b_i'$. This cancels the chosen terms and adds terms of degree $2m-2>m$; the effect on the terms of $f$ of degree $j\ge3$ begins in degree $j+m-2\ge m+1$, and the quadratic terms in unpaired variables are untouched. So now no term of degree at most $m$ involves a paired variable, and the terms of degree less than $m$ have not changed. The successive substitutions for $m=3,4,\dots$ differ from the identity by terms of order $m-1\to\infty$, so their composite converges to a formal automorphism. This proves (b), and (a) when $r$ is even. If $p$ and $r$ are odd, the same operation splits off the square as well: a term $Wb$ of degree $m$ is removed by $W\mapsto W-b/2$, simultaneously with the other substitutions. The step $m=3$ changes the cubic terms only by cancelling those which involve a paired variable (or $W$, in odd characteristic), and the later steps do not change them.
\end{proof}

\begin{lemma}\label{lem:normalforms}
Let $f\in\kappa\ps{X_1,\dots,X_N}$ have order at least two, and let $P$ be its quadratic part.
\begin{enumerate}
\item[\textup{(1)}] The power series $f$ is equivalent to $Q_N$ if and only if $N(P)=0$.
\item[\textup{(2)}] Suppose that $p$ is odd or $N$ is odd. If $P$ is the form $Q_{N-1}$ in the first $N-1$ variables, and the coefficient of $Z^3$ in $f$ is not zero, where $Z=X_N$, then $f$ is equivalent to $Q_{N-1}+Z^3$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $N(P)=0$. By Lemma~\ref{lem:quadforms}(1) we may assume that $P=Q_N$. If $p$ is odd or $N$ is even, Lemma~\ref{lem:split}(a) with no variables $Y$ gives $f=Q_N$. If $p=2$ and $N$ is odd, part (b) gives $f=Q_{N-1}+W^2u(W)$ with a unit $u$; divide by $u$ and absorb the unit $u^{-1}$ into one variable of each hyperbolic pair. Conversely, a formal change of variables with linear part $L$, followed by multiplication by a unit $u$, changes the quadratic part $P$ into $u(0)\,P\circ L$. So $\dim N(P)$ is the same for equivalent power series, and $N(Q_N)=0$.

(2) Lemma~\ref{lem:split}(a), with $r=N-1$ and $Y=Z$, gives $f=Q_{N-1}+\varphi(Z)$, and $\varphi=Z^3u(Z)$ with a unit $u$, because the coefficient of $Z^3$ has not changed. Divide by $u$, absorb $u^{-1}$ into one variable of each hyperbolic pair, and, if a square $W^2$ is present (then $p$ is odd), replace $W$ by $W\sqrt u$.
\end{proof}

An isomorphism between two rings $\kappa\ps{X}/(f)$ and $\kappa\ps{X}/(g)$, with $f$ and $g$ of order at least two, is induced by an automorphism of $\kappa\ps{X}$; so the rings are isomorphic if and only if $f$ and $g$ are equivalent. By part (1), a hypersurface $\kappa\ps{X_0,\dots,X_d}/(f)$ with $\ord f\ge2$ is isomorphic to $\Rpd$ if and only if the quadratic part of $f$ has no singular direction.

\subsection{Separation of the values}
Recall from \eqref{eq:Hm} the numbers $H_m=H_m(p,d)=m\,P^{(d)}(1/m)$, the Hilbert--Kunz multiplicities of the hypersurfaces $Q_d+Z^m=0$. Thus $H_3=\beta_{p,d}$ and, if $p$ is odd or $d$ is even, $H_2=\alpha_{p,d}$.

\begin{lemma}\label{lem:chords}
Let $g$ be a concave function on $[0,1]$ with $g(0)=0$. For $0<x<y\le1$ one has $g(x)/x\ge g(y)/y$, and equality implies that $g$ is affine on $[0,y]$.
\end{lemma}

\begin{proof}
Subtract from $g$ the chord over $[0,y]$. The difference $\delta$ is concave and vanishes at $0$ and at $y$, so it is nonnegative on $[0,y]$; this is the inequality. In the case of equality $\delta(x)=0$. For any other point $t$ of $(0,y)$, the point $x$ lies between $t$ and one of the endpoints, and concavity gives $0=\delta(x)\ge c\,\delta(t)$ with some $c>0$. So $\delta=0$ on $[0,y]$.
\end{proof}

\begin{lemma}\label{lem:blockone}
Let $n\ge2$, and suppose that $n$ is even or $p$ is odd. Then for every $q\ge p$ the form $Q_n$ has a Jordan block of size one on $W_q=\kappa[X_1,\dots,X_n]/(X_i^q)$. Consequently $P^{(n)}(t)/t$ is strictly decreasing on $(0,1]$.
\end{lemma}

\begin{proof}
On each hyperbolic pair there are Jordan blocks of every size from $1$ to $q$ (Lemma~\ref{lem:twoops}(2)). If $n$ is even, choose a block of size one in each pair; the tensor product of these lines is a direct summand of $W_q$ on which $Q_n$ vanishes. Let $n$ and $p$ be odd. On $\kappa[W]/(W^q)$ multiplication by $W^2$ has a block of size $j=(q-1)/2$, on the odd powers of $W$. Choose a block of the same size $j$ on one pair, and a block of size one on each remaining pair. We claim that the tensor product of two blocks of size $j$ contains a block of size one as a direct summand. Let $T$ be a single nilpotent Jordan block on a space $V$ of dimension $j$. The second factor may be identified with $(V^*,-T^*)$, and the sum of the two endomorphisms becomes the map $A\mapsto TA-AT$ on $V\otimes V^*=\End_\kappa(V)$. This map kills the identity and preserves the matrices of trace zero, and since $p$ does not divide $j$, the scalar matrices are an invariant complement to the matrices of trace zero.

By \eqref{eq:seconddiff} and Lemma~\ref{lem:grid}, $2P(1/q)-P(0)-P(2/q)\ge q^{-n}>0$ for $P=P^{(n)}$ and every $q\ge p$. So $P$ is not affine on $[0,y]$ for any $y>0$, and Lemma~\ref{lem:chords} gives the strict monotonicity.
\end{proof}

\begin{corollary}\label{cor:separation}
Let $d\ge2$, and suppose that $p$ is odd or $d$ is even. Then
\[
1<\eHK(\Rpd)=H_2<\eHK(\Spd)=H_3<H_4<\dots<\eHK(R_{p,d-1}).
\]
For $p=2$ and odd $d$ one also has $\eHK(R_{2,d})<\eHK(S_{2,d})$.
\end{corollary}

\begin{proof}
We have $H_m=mP(1/m)$ for $P=P^{(d)}$, and $P(1)=1$; so Lemma~\ref{lem:blockone} gives $1<H_2<H_3<\cdots$. For fixed $m$ choose a power $q_0>m$ of $p$. By the same lemma, by the definition of the polygon $P_{q_0}$, and by Lemmas~\ref{lem:grid} and~\ref{lem:monotone},
\[
H_m<q_0\,P(1/q_0)=\frac{h_{q_0}\bigl(\kappa\ps{X_1,\dots,X_d}/(Q_d)\bigr)}{q_0^{\,d-1}}\le\eHK(R_{p,d-1}).
\]
The equalities $H_2=\alpha_{p,d}$ and $H_3=\beta_{p,d}$ are Proposition~\ref{prop:compared}(1). For $p=2$ and $d=2m+1$, by \eqref{eq:bdbound}, \eqref{eq:alpha2} and Proposition~\ref{prop:compared}(2), $\alpha_{2,d}-1\le b_{d+1}=\frac23\,2^{-m}<2^{-m}=\alpha_{2,d-1}-1=\beta_{2,d}-1$.
\end{proof}

That $\eHK(\Rpd)<\eHK(\Spd)$ in all cases is part of \cite[Theorem~A]{CR25}.

\subsection{The theorem}

\begin{theorem}\label{thm:second}
Let $d\ge2$, let $f\in\kappa\ps{X_1,\dots,X_{d+1}}$ be a nonzero power series of order at least two, with quadratic part $P$ and cubic part $J$, and let $R=\kappa\ps{X}/(f)$. Suppose that $R$ is not isomorphic to $\Rpd$, that is, $N(P)\ne0$.
\begin{enumerate}
\item[\textup{(1)}] Let $p$ be odd or $d$ be even. If $N(P)$ is a line on which $J$ does not vanish, then $R\cong\Spd$. In every other case $\eHK(R)\ge H_4(p,d)>\eHK(\Spd)$. In particular $\eHK(R)=\eHK(\Spd)$ if and only if $R\cong\Spd$.
\item[\textup{(2)}] Let $p=2$ and $d$ be odd. If $\dim N(P)=1$, then $f$ is equivalent to a power series
\[
Q_{d-1}+W^2+G(W,Z),\qquad G\in(W,Z)^3,
\]
and $h_q(R)=h_q(S_{2,d})=\beta_{2,d}\,q^d$ for every $q\ge2$; conversely, every power series of this form has $\dim N(P)=1$. If $\dim N(P)\ge2$, then $\eHK(R)\ge\beta_{2,d}+2\cdot4^{-d}$. In particular $\eHK(R)=\eHK(S_{2,d})$ if and only if $\dim N(P)=1$.
\end{enumerate}
In all cases $\eHK(R)\ge\eHK(\Spd)$.
\end{theorem}

The last statement is the theorem of Castillo-Rey \cite[Theorem~A]{CR25} for hypersurfaces. In case (2) the value $\eHK(S_{2,d})$ is attained by rings which are not isomorphic to $S_{2,d}$, for instance by $R_{2,d-1}\ps{Z}$, which is singular along a line.

\begin{proof}[Proof of Theorem~\ref{thm:second}(1)]
Suppose first that $N(P)$ is a line and that $J$ is not zero on it. Take this line as the $Z$-axis. By Lemma~\ref{lem:quadforms}(2), $P$ does not involve $Z$ and becomes $Q_d$ after a linear change of the other variables; the coefficient of $Z^3$ in $f$ is the value of $J$ at a point of the line. So $f$ is equivalent to $Q_d+Z^3$ by Lemma~\ref{lem:normalforms}(2).

In all other cases some nonzero $v\in N(P)$ satisfies $J(v)=0$: if $\dim N(P)\ge2$, restrict $J$ to a plane in $N(P)$; a binary cubic over $\kappa$ vanishes identically or has a linear factor. Take the line $\kappa v$ as the $Z$-axis. Then $P$ does not involve $Z$, and the coefficient of $Z^3$ in $f$ is zero. Deform the equation to $f_s=(1-s)f+s\,(Q_d+Z^4)$. Throughout the family the quadratic part is independent of $Z$, and the coefficient of $Z^3$ is zero. Let $K$ be an algebraic closure of $\kappa(s)$. At $s=1$ the quadratic part, as a form in the first $d$ variables, is $Q_d$; so by Lemma~\ref{lem:quadforms}(3) it has no singular direction over $K$, and it becomes $Q_d$ after a linear change of those variables over $K$. As $p$ is odd or $d$ is even, Lemma~\ref{lem:split}(a) then puts $f_s$ in the form $Q_d+\varphi(Z)$ over $K$, where $\varphi$ has order at least three and the coefficient of $Z^3$ in $\varphi$ is zero. Thus either $\varphi=0$, or $\varphi=Z^mu(Z)$ with $m\ge4$ and a unit $u$, which is removed as in the proof of Lemma~\ref{lem:normalforms}(2). The generic member of the family is therefore equivalent to $Q_d+Z^m$ for some $m\ge4$, of Hilbert--Kunz multiplicity $H_m$, or to $Q_d$ with a free variable $Z$, of Hilbert--Kunz multiplicity $\eHK(R_{p,d-1})$. By Lemma~\ref{lem:special}, for every $q$ the colength $h_q(R)$ of the member at $s=0$ is at least the colength of the generic member. Dividing by $q^d$ and letting $q\to\infty$ we obtain $\eHK(R)\ge\min\bigl(H_m,\eHK(R_{p,d-1})\bigr)\ge H_4>H_3$ by Corollary~\ref{cor:separation}.
\end{proof}

For case (2) let $p=2$, and for a power $q\ge2$ of two and a power series $H(W,Z)$ without constant term put $Y_q=\kappa[W,Z]/(W^q,Z^q)$ and $c_q(i,H)=\dim_\kappa Y_q/H^iY_q$. Let $F$ be a power series in further variables $X_1,\dots,X_n$, without constant term, and $m_j$ the number of Jordan blocks of size $j$ of $F$ on $\kappa[X_1,\dots,X_n]/(X_i^q)$. By Lemma~\ref{lem:tensor},
\begin{equation}\label{eq:FplusH}
h_q\bigl(\kappa\ps{X,W,Z}/(F+H)\bigr)=\sum_jm_j\,c_q(j,H).
\end{equation}

\begin{lemma}\label{lem:binary}
Let $p=2$ and $q\ge2$.
\begin{enumerate}
\item[\textup{(1)}] If $H=W^2+G$ with $G\in(W,Z)^3$, then all Jordan blocks of $H$ on $Y_q$ have size $q/2$, and $q^{-2}c_q(i,H)=\min(2i/q,1)$ for $i\ge0$.
\item[\textup{(2)}] If $H\in(W,Z)^3$, then $q^{-2}c_q(i,H)\ge\min(2i/q,1)$ for all $i\ge0$, and $c_4(1,H)\ge10$.
\end{enumerate}
\end{lemma}

\begin{proof}
In both cases every monomial of $H$ is divisible by $W^2$ or by $Z^2$, and $q/2$ is a power of two; so $H^{q/2}=0$ in $Y_q$, and all blocks have size at most $q/2$. (1) Since $\dim Y_q=q^2$, there are at least $2q$ blocks. There are also at most $2q$: the number of blocks is $\dim Y_q/HY_q$; filter this space by the powers of $Z$. The first quotient is $\kappa[W]/(W^q,H(W,0))$, of dimension two because $H(W,0)$ is $W^2$ times a unit, and each of the next $q-1$ quotients is a homomorphic image of the first. So there are exactly $2q$ blocks, all of size $q/2$, and \eqref{eq:jordan} gives the formula. (2) A block of size $j\le q/2$ contributes $\min(i,j)\ge j\min(2i/q,1)$ to $c_q(i,H)$, and the sizes add up to $q^2$. For the last claim, multiplication by $H$ on $Y_4$ takes the monomials of degree at least two into the span of $W^3Z^2$, $W^2Z^3$ and $W^3Z^3$, and the other monomials are $1,W,Z$. So the rank of $H$ on $Y_4$ is at most six.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:second}(2)]
Let $p=2$ and $d$ be odd, and put $n=d-1$ and $F=Q_n$, in the variables $X_1,\dots,X_n$. Suppose that $N(P)$ is a line, and take it as the $Z$-axis. By Lemma~\ref{lem:quadforms}(2) we may assume that $P=F+W^2$ in the other $d$ variables $X_1,\dots,X_n,W$, and Lemma~\ref{lem:split}(b) puts the equation in the form $F+H$ with $H=W^2+G(W,Z)$ and $G\in(W,Z)^3$. Conversely, an equation of this form has $P=F+W^2$, and $N(P)$ is the $Z$-axis. By \eqref{eq:FplusH} and Lemma~\ref{lem:binary}(1), for $q\ge2$
\[
h_q\bigl(F+H\bigr)=\sum_jm_j\,q^2\min(2j/q,1)=2q\sum_jm_j\min(j,q/2)=2\,P^{(n)}_q\bigl(\tfrac12\bigr)\,q^d=2\,P^{(n)}\bigl(\tfrac12\bigr)\,q^d
\]
by \eqref{eq:polygon} and Lemma~\ref{lem:grid}. This does not depend on $G$; so it is the colength of $S_{2,d}$, for which $G=Z^3$, and the constant $2P^{(n)}(\frac12)$ is $\beta_{2,d}$.

Suppose now that $\dim N(P)\ge2$, and choose a plane in $N(P)$, with coordinates $W,Z$. Then $P$ involves only the other $n$ variables. Interpolate from $f$ to $F$ by $f_s=(1-s)f+sF$. Over an algebraic closure $K$ of $\kappa(s)$ the quadratic part of $f_s$, a form in those $n$ variables, has no singular direction (Lemma~\ref{lem:quadforms}(3)), so it becomes $F$ after a linear change of variables; and since $n$ is even, Lemma~\ref{lem:split}(a) puts $f_s$ in the form $F+H$ with $H\in(W,Z)^3$. At $q=4$ the form $F$ has a Jordan block of size one (Lemma~\ref{lem:blockone}). By \eqref{eq:FplusH} and Lemma~\ref{lem:binary}, the colength of the generic member at $q=4$ exceeds the number $\beta_{2,d}\,4^d$ just computed by at least two. Lemmas~\ref{lem:special} and~\ref{lem:monotone} give $\eHK(R)\ge h_4(R)/4^d\ge\beta_{2,d}+2\cdot4^{-d}$.
\end{proof}

\begin{example}\label{ex:secondvalue}
(1) Let $d=3$ and $p\ge5$. The threefold $UV+W^3+Z^3=0$ has $N(P)$ equal to the plane of the variables $W,Z$, and $J=W^3+Z^3$ vanishes at $(1,-1)$. Hence $\eHK\ge H_4(p,3)>\beta_{p,3}$, although no monomial of degree four is visible in the equation. For $p=5$ the three numbers are $\beta_{5,3}=\frac{87}{61}$, $H_4(5,3)=\frac{89}{61}$ and $\eHK(UV+W^3+Z^3)=\frac{95}{61}$, by Examples~\ref{ex:A2threefold} and~\ref{ex:A3} and Corollary~\ref{cor:onestep}.

(2) Let $p=2$ and $d=3$, so that $\beta_{2,3}=\frac32$. The equations $UV+H(W,Z)=0$ with $H=W^2+Z^3$, $W^2$, $W^2+WZ^2$ and $W^2+W^2Z+Z^5$ all have $\dim N(P)=1$ and $h_q=\frac32q^3$ for $q\ge2$; the first has an isolated singularity, while for the second the whole $Z$-axis is singular. For $H=W^3+Z^3$, $Z^3$ and $0$, where $\dim N(P)=2$, one finds $h_4=100$, $104$ and $112$, in accordance with the bound $h_4\ge96+2$ of the theorem.
\end{example}

\subsection{The rings which attain the second value}
We can now prove Corollary~\ref{cor:swy} and describe the rings with $\eHK(R)=\eHK(\Spd)$.

\begin{proof}[Proof of Corollary~\ref{cor:swy}]
The inequality $\eHK(\Spd)>\eHK(\Rpd)$ is Corollary~\ref{cor:separation}. If $R$ is not a hypersurface, then $\eHK(R)>\eHK(\Spd)$ by Theorem~\ref{thm:main}. Let $R$ be a hypersurface. The completion of $R$ has the same Hilbert--Kunz function as $R$; it is isomorphic to $\kappa\ps{X_0,\dots,X_d}/(f)$ for a nonzero power series $f$ of order at least two, because $R$ is not regular. If it is not isomorphic to $\Rpd$, then $\eHK(R)\ge\eHK(\Spd)$ by Theorem~\ref{thm:second}. This proves (2), and (1) follows.
\end{proof}

\begin{proposition}\label{prop:secondrings}
Let $(R,\fm,\kappa)$ be a formally unmixed Noetherian local ring of characteristic $p>0$ and dimension $d\ge2$ with algebraically closed residue field.
\begin{enumerate}
\item[\textup{(1)}] If $p$ is odd or $d$ is even, then $\eHK(R)=\eHK(\Spd)$ if and only if the completion of $R$ is isomorphic to $\Spd$.
\item[\textup{(2)}] If $p=2$ and $d$ is odd, then $\eHK(R)=\eHK(S_{2,d})$ if and only if the completion of $R$ is isomorphic to $\kappa\ps{X_1,\dots,X_{d-1},W,Z}/\bigl(Q_{d-1}+W^2+G(W,Z)\bigr)$ for some $G\in(W,Z)^3$. All these rings have the Hilbert--Kunz function $h_q=\eHK(S_{2,d})\,q^d$, $q\ge2$.
\end{enumerate}
\end{proposition}

\begin{proof}
If $\eHK(R)=\eHK(\Spd)$, then $R$ is a hypersurface by Theorem~\ref{thm:main}; it is not regular, because $\eHK(\Spd)>1$; and its completion is not isomorphic to $\Rpd$, by Corollary~\ref{cor:separation}. The rings described in (1) and (2) have these three properties as well. So in both directions we may assume that the completion of $R$ is $\kappa\ps{X_0,\dots,X_d}/(f)$ for a nonzero power series $f$ of order at least two, and that it is not isomorphic to $\Rpd$. For such rings the two statements are Theorem~\ref{thm:second}.
\end{proof}

If $p$ is odd or $d$ is even, there is a gap above the second value among hypersurfaces: by Theorem~\ref{thm:second} and Corollary~\ref{cor:separation}, a hypersurface of dimension $d\ge2$ which is not regular and whose completion is isomorphic neither to $\Rpd$ nor to $\Spd$ has Hilbert--Kunz multiplicity at least $H_4(p,d)=\eHK(Q_d+Z^4)$, the multiplicity of the $A_3$ singularity, and $H_4(p,d)>\eHK(\Spd)$. For odd $p$ the number $H_4(p,d)$ is computed in Section~\ref{sec:power}. The proof of Theorem~\ref{thm:main} does not decide whether a ring which is not a hypersurface can have Hilbert--Kunz multiplicity below $H_4(p,d)$.

\begin{example}\label{ex:dimthree}
Let $d=3$ and $p\ge5$. The three smallest values of $\eHK$ for formally unmixed rings of dimension three with algebraically closed residue field are $1$, $\alpha_{p,3}=\frac43$ and $\beta_{p,3}=(77p^2+77\eps p+26)/(54p^2+54\eps p+18)$, where $p\equiv\eps=\pm1$ modulo $3$, attained exactly by the regular rings, by the cone $UV+XY=0$ and by the $A_2$ threefold $UV+W^2+Z^3=0$. The smallest value among the remaining hypersurfaces is that of the $A_3$ threefold $UV+W^2+Z^4=0$, which is $\frac{89}{61}$ for $p=5$; the Veronese ring $\kappa\ps{u,v,w}^{(2)}$ has $\eHK=2$, and so has the ring $\kappa\ps{x,xy,y^2,y^3,z}$, which is not normal (Example~\ref{ex:nonnormal}).
\end{example}

\section{Diagonal hypersurfaces}\label{sec:diag}

The proof of Theorem~\ref{thm:HKtwo} used the expansions \eqref{eq:digitsu} and \eqref{eq:digitsv} of the classes $u_{pq}$ and $v_{pq}$, and Lemma~\ref{lem:carry}. In this section we carry out the same computation for an arbitrary diagonal hypersurface
\[
f=X_1^{a_1}+\dots+X_n^{a_n},\qquad a_i\ge2,\quad p\nmid a_1\cdots a_n,
\]
in odd characteristic $p$. The new feature is that the second summand of the expansion of $[X^a]_{pq}$ need not involve the class $[X^a]_q$: it involves the class of multiplication by $X^a$ on a truncated polynomial ring $\kappa[X]/(X^{rq})$ with $1\le r\le a-1$. The numbers $r$ which occur form a finite set, on which multiplication by $p$ acts as a permutation. In Sections~\ref{sec:diag} and~\ref{sec:power}, $p$ is an odd prime and the notation of Section~\ref{sec:HM} is in force.

\subsection{Truncations and their expansions}
For integers $a\ge2$ and $0\le r\le a$, and for a power $q$ of $p$, let
\[
X_{a,r}(q):=\bigl[\kappa[X]/(X^{rq}),\,X^a\bigr]=\sum_{i=0}^{a-1}\delta_{\lceil(rq-i)/a\rceil}
\]
be the class of multiplication by $X^a$ on $\kappa[X]/(X^{rq})$; here $\delta_n=0$ for $n\le0$. Thus $X_{a,1}(q)=[X^a]_q$, $X_{a,a}(q)=a\,\delta_q$, $X_{a,r}(1)=r\,\delta_1$ and $\dim X_{a,r}(q)=rq$, and $X_{a,r}(q)$ lies in $\Gamma_q$. Now let $f=X_1^{a_1}+\dots+X_n^{a_n}$ and $d=n-1$. For $\br=(r_1,\dots,r_n)$ with $0\le r_i\le a_i$ we put
\begin{equation}\label{eq:Hr}
H_\br(q):=\mu\bigl(X_{a_1,r_1}(q)\cdots X_{a_n,r_n}(q)\bigr)=\len\Bigl(\frac{\kappa\ps{X_1,\dots,X_n}}{(X_1^{r_1q},\dots,X_n^{r_nq},f)}\Bigr),\qquad F_\br(q):=H_\br(q)-r_1\cdots r_n\,q^d.
\end{equation}
For $\br=\one:=(1,\dots,1)$ this is the Hilbert--Kunz function, $H_\one(q)=h_q(f)$.

\begin{lemma}\label{lem:Fnonneg}
For all $\br$ and $q$ as above, $F_\br(q)\ge0$, and $F_\br(1)=0$.
\end{lemma}

\begin{proof}
On the space $W=\kappa[X_1,\dots,X_n]/(X_i^{r_iq})$, of dimension $r_1\cdots r_nq^n$, we have $f^q=\sum_iX_i^{a_iq}=0$, because $a_i\ge r_i$. So every Jordan block of $f$ on $W$ has size at most $q$, and there are at least $\dim W/q$ blocks. For $q=1$ the endomorphism is zero.
\end{proof}

\begin{lemma}\label{lem:digitsX}
Let $a\ge2$ be prime to $p$, let $1\le r\le a-1$, and write $pr=at+b$ with $0<b<a$, so that $0\le t\le p-1$. Then for every power $q$ of $p$
\[
X_{a,r}(pq)=\begin{cases}\theta_q(a\,\delta_t)\,\delta_q+\theta_q(\lambda_t)\,X_{a,b}(q),&t\text{ even},\\[2pt]\theta_q(a\,\delta_{t+1})\,\delta_q+\theta_q(\lambda_t)\,X_{a,a-b}(q),&t\text{ odd}.\end{cases}
\]
\end{lemma}

\begin{proof}
The $a$ Jordan blocks of $X_{a,r}(pq)$ have the sizes $\lceil(rpq-i)/a\rceil=tq+s_i$ with $s_i:=\lceil(bq-i)/a\rceil$, $0\le i\le a-1$, and $0\le s_i\le q$. The numbers $s_i$ are the sizes of the blocks of $X_{a,b}(q)$. Moreover
\[
q-s_i=\Bigl\lfloor\frac{(a-b)q+i}a\Bigr\rfloor=\Bigl\lceil\frac{(a-b)q-(a-1-i)}a\Bigr\rceil,
\]
so the numbers $q-s_i$ are the sizes of the blocks of $X_{a,a-b}(q)$. Now apply Lemma~\ref{lem:digits} to each of the $a$ blocks and add.
\end{proof}

For $q=1$ the lemma reads $X_{a,r}(p)=a\,\delta_t+b\,\lambda_t$ for even $t$, and $X_{a,r}(p)=a\,\delta_{t+1}+(a-b)\,\lambda_t$ for odd $t$. In the situation of Lemma~\ref{lem:digitsX} we put
\[
\tau_a(r):=t=\Bigl\lfloor\frac{pr}a\Bigr\rfloor,\qquad\sigma_a(r):=\begin{cases}b,&t\text{ even},\\a-b,&t\text{ odd}.\end{cases}
\]
The number $\sigma_a(r)$ is the distance from $pr$ to the nearest multiple of $2a$; in other words, $\sigma_a(r)\equiv\pm pr\pmod{2a}$ and $1\le\sigma_a(r)\le a-1$. Since $p$ is a unit modulo $2a$, it follows that $\sigma_a$ is a permutation of the set $\{1,\dots,a-1\}$, and $\sigma_a^h(1)=1$ if and only if $p^h\equiv\pm1$ modulo $2a$. For example, $\tau_2(1)=\eta$; for $p\ge5$ we have $\sigma_3(1)=1$ and $\tau_3(1)=\zeta$; and $\sigma_4(1)=1$ if $p\equiv\pm1$ modulo $8$, while $\sigma_4(1)=3$, $\sigma_4(3)=1$ if $p\equiv\pm3$ modulo $8$.

\subsection{The Hilbert--Kunz function}
Let $\mathcal S:=\{1,\dots,a_1-1\}\times\dots\times\{1,\dots,a_n-1\}$ be the set of \emph{states}, and let $\sigma\colon\mathcal S\to\mathcal S$ be the permutation $\sigma(\br)=(\sigma_{a_1}(r_1),\dots,\sigma_{a_n}(r_n))$. For a state $\br$ put
\begin{equation}\label{eq:ArCr}
A_\br:=\mu\bigl(\lambda_{\tau_{a_1}(r_1)}\cdots\lambda_{\tau_{a_n}(r_n)}\bigr),\qquad C_\br:=F_\br(p)=H_\br(p)-r_1\cdots r_n\,p^d.
\end{equation}
Both are computed at the first level.

\begin{theorem}\label{thm:diag}
Let $p$ be an odd prime, let $n\ge2$, let $a_1,\dots,a_n\ge2$ be integers prime to $p$, and let
\[
R=\kappa\ps{X_1,\dots,X_n}/(X_1^{a_1}+\dots+X_n^{a_n}),\qquad d=\dim R=n-1.
\]
\begin{enumerate}
\item[\textup{(1)}] For every state $\br$ the numbers $A_\br$ and $C_\br$ are nonnegative integers, and $A_\br\le2(2p/3)^{d-1}<p^d$.
\item[\textup{(2)}] For every state $\br$ and every power $q$ of $p$, $F_\br(pq)=A_\br\,F_{\sigma(\br)}(q)+C_\br\,q^d$.
\item[\textup{(3)}] Let $\br^{(j)}=\sigma^j(\one)$ be the orbit of the state $\one$, and put $A_j=A_{\br^{(j)}}$ and $C_j=C_{\br^{(j)}}$ for $j\ge0$. Then for every $e\ge0$
\begin{equation}\label{eq:hpe}
h_{p^e}(R)=p^{de}+\sum_{j=0}^{e-1}A_0A_1\cdots A_{j-1}\,C_j\,p^{d(e-1-j)}.
\end{equation}
\item[\textup{(4)}] Let $h\ge1$ be the period of the orbit, that is, the least positive integer such that $p^h\equiv\pm1$ modulo $2a_i$ for every $i$, and let $\Lambda=A_0A_1\cdots A_{h-1}$. Then
\begin{equation}\label{eq:eHKdiag}
\eHK(R)=1+\frac{\sum_{j=0}^{h-1}A_0\cdots A_{j-1}\,C_j\,p^{d(h-1-j)}}{p^{dh}-\Lambda},
\end{equation}
and for $0\le i<h$ and $t\ge0$
\begin{equation}\label{eq:hperiodic}
h_{p^{i+th}}(R)=\eHK(R)\,p^{d(i+th)}-\bigl(\eHK(R)\,p^{di}-h_{p^i}(R)\bigr)\Lambda^t.
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
(1) The numbers $C_\br$ are nonnegative by Lemma~\ref{lem:Fnonneg}, and the numbers $A_\br$ by Proposition~\ref{prop:multrule}(1). For the bound we use Proposition~\ref{prop:characters}(3). By \eqref{eq:chilambda}, $|\chi_k(\lambda_j)|\le1/\cos(k\vth)$ for $1\le k\le p-1$, and $|\chi_0(\lambda_j)|=1$. Since $1+\cos t_k=2\cos^2(k\vth)$ and $\cos(k\vth)\ge\cos((p-1)\vth)=\sin\vth$,
\[
A_\br\le\frac1p\Bigl(1+\sum_{k=1}^{p-1}\frac{2\cos^2(k\vth)}{\cos^n(k\vth)}\Bigr)\le\frac1p\bigl(1+2(p-1)\sin^{2-n}(\vth)\bigr)\le2\sin^{2-n}(\vth)\le2\Bigl(\frac{2p}3\Bigr)^{n-2},
\]
because $n\ge2$ and $p\sin\vth\ge\frac32$. Finally $2(2p/3)^{n-2}<p^{n-1}$ for $p\ge3$.

(2) Let $t_i=\tau_{a_i}(r_i)$ and $s_i=\sigma_{a_i}(r_i)$. By Lemma~\ref{lem:digitsX},
\[
X_{a_i,r_i}(pq)=\theta_q(c_i)\,\delta_q+\theta_q(\lambda_{t_i})\,X_{a_i,s_i}(q),
\]
where $c_i\in\Gamma_p$ is $a_i\delta_{t_i}$ or $a_i\delta_{t_i+1}$, and where $c_i+s_i\lambda_{t_i}=X_{a_i,r_i}(p)$, by the case $q=1$ of the same lemma. The class $X_{a_i,s_i}(q)\in\Gamma_q$ has dimension $s_iq$. So Lemma~\ref{lem:carry} gives
\[
H_\br(pq)=A_\br\,H_{\sigma(\br)}(q)+q^d\bigl(H_\br(p)-s_1\cdots s_n\,A_\br\bigr).
\]
Substituting $H_{\sigma(\br)}(q)=F_{\sigma(\br)}(q)+s_1\cdots s_nq^d$ and subtracting $r_1\cdots r_np^dq^d$ we obtain the assertion.

(3) By induction on $e$ we show that $F_{\br^{(i)}}(p^e)=\sum_{j=0}^{e-1}A_i\cdots A_{i+j-1}\,C_{i+j}\,p^{d(e-1-j)}$ for all $i\ge0$. For $e=0$ both sides are zero (Lemma~\ref{lem:Fnonneg}). The step from $e$ to $e+1$ is (2) with $\br=\br^{(i)}$ and $q=p^e$, since $\sigma(\br^{(i)})=\br^{(i+1)}$. The case $i=0$ is \eqref{eq:hpe}.

(4) The sequences $A_j$ and $C_j$ are periodic with period $h$. Put $\Delta_e=h_{p^e}(R)-p^{de}$ and $D=\sum_{j=0}^{h-1}A_0\cdots A_{j-1}C_j\,p^{d(h-1-j)}$. Applying (2) $h$ times, starting from the state $\one$ and $q=p^{e+h-1}$, we get $\Delta_{e+h}=\Lambda\,\Delta_e+D\,p^{de}$ for $e\ge0$. Let $c=1+D/(p^{dh}-\Lambda)$; the denominator is positive by (1). Then $D=(c-1)(p^{dh}-\Lambda)$, and the last equation can be written as $h_{p^{e+h}}(R)-c\,p^{d(e+h)}=\Lambda\bigl(h_{p^e}(R)-c\,p^{de}\bigr)$. By induction on $t$, $h_{p^{i+th}}(R)-c\,p^{d(i+th)}=\Lambda^t\bigl(h_{p^i}(R)-c\,p^{di}\bigr)$. Dividing by $p^{d(i+th)}$ and letting $t\to\infty$ we find $\eHK(R)=c$, because $0\le\Lambda<p^{dh}$.
\end{proof}

Thus the Hilbert--Kunz function of a diagonal hypersurface with exponents prime to $p$ is determined by the $2h$ integers $A_0,\dots,A_{h-1}$ and $C_0,\dots,C_{h-1}$. For $h=1$ the formulas reduce to
\begin{equation}\label{eq:onestep}
\eHK(R)=1+\frac{h_p(R)-p^d}{p^d-A_0},\qquad h_{p^e}(R)=\eHK(R)\,p^{de}-\bigl(\eHK(R)-1\bigr)A_0^{\,e},\qquad A_0=\mu\Bigl(\prod_{i=1}^n\lambda_{\lfloor p/a_i\rfloor}\Bigr).
\end{equation}
For the quadric the only state is $\one$, and $A_\one=\mu(\lambda_\eta^{\,d+1})=\omega_{p,d}$; for the $A_2$ hypersurface and $p\ge5$ the state $\one$ is fixed, and $A_\one=\mu(\lambda_\eta^{\,d}\lambda_\zeta)=\omega'_{p,d}$. So Theorem~\ref{thm:HKtwo} is the case $h=1$ of Theorem~\ref{thm:diag} for these two families. In general the correction term in \eqref{eq:hperiodic} is a geometric progression along each residue class of $e$ modulo $h$, and the Hilbert--Kunz multiplicity is rational, as was proved in \cite{HM93}.

\begin{remark}\label{rem:oddexp}
Suppose that $a$ is odd and $p\equiv\pm1$ modulo $a$. Then $\sigma_a(1)=1$: if $p=at+1$, then $t$ is even; and if $p=at+a-1$, then $t$ is odd, and $a-b=1$. Hence for a diagonal hypersurface all of whose exponents are odd, the formulas \eqref{eq:onestep} hold as soon as $p\equiv\pm1$ modulo every exponent. For even exponents this is not so: $\sigma_4(1)=3$ for $p=11$.
\end{remark}

\begin{example}\label{ex:fermat}
Let $f=X^4+Y^4+Z^4$. The period is $h=1$ if $p\equiv\pm1$ modulo $8$ and $h=2$ if $p\equiv\pm3$ modulo $8$. For $p=3$ the two states are $(1,1,1)$ and $(3,3,3)$, with $\tau_4(1)=0$ and $\tau_4(3)=2$, so that $A_0=\mu(\lambda_0^3)=1$, $A_1=\mu(\lambda_2^3)=0$, $C_0=h_3(f)-9=18$ and $C_1=H_{(3,3,3)}(3)-27\cdot9=9$, and \eqref{eq:eHKdiag} gives $\eHK(f)=1+(18\cdot9+9)/81=\frac{28}9$. Evaluating the theorem for all primes $3\le p<60$ one finds $\eHK(X^4+Y^4+Z^4)=3$ for $p\equiv\pm1$ and $3+p^{-2}$ for $p\equiv\pm3$ modulo $8$. In four variables and characteristic five the period is again two, with $A_0=A_1=3$ and $C_0=C_1=214$. So $\Lambda=9$, the numerator of \eqref{eq:eHKdiag} is $214\cdot125+3\cdot214=27392$, and
\[
\eHK\bigl(X_1^4+X_2^4+X_3^4+X_4^4\bigr)=1+\frac{27392}{5^6-9}=\frac{168}{61},\qquad h_{5^e}=\frac{168}{61}\,5^{3e}-\frac{107}{61}\,3^e\qquad(p=5),
\]
by \eqref{eq:hperiodic} and $h_5=339$. This is the example of Han and Monsky \cite{HM93}; see \cite[Section~3]{Hun13}.
\end{example}

\begin{example}\label{ex:three}
For $f=X^3+Y^3+Z^3$ and $p\ge5$ the period is one by Remark~\ref{rem:oddexp}, and $A_0=\mu(\lambda_\zeta^3)=1$ by \eqref{eq:multrule}. For $p=5,7,11,13$ one finds $h_p(f)=55,109,271,379$, and in each case \eqref{eq:onestep} gives $\eHK(f)=\frac94$. For $f=X^2+Y^3+Z^5$ and $p=7$ the period is two, with $(A_0,A_1)=(1,1)$ and $(C_0,C_1)=(47,77)$; hence $\eHK(X^2+Y^3+Z^5)=1+(47\cdot49+77)/(49^2-1)=\frac{239}{120}$.
\end{example}

\subsection{A square among the exponents}
When one of the terms of $f$ is a square, the numbers $r$ and $a-r$ can be identified for every other term, and what matters is the class of $p$ modulo $a$, up to sign. This explains an observation of Castillo-Rey \cite[Section~2]{CR25}: the quotient formula of Theorem~\ref{thm:HKtwo} remains valid for diagonal hypersurfaces with one exponent equal to two and $p\equiv\pm1$ modulo the others, and it fails in general.

Let $q$ be a power of $p$ and $\Lambda_q=\kappa[T]/(T^q)$. The pairs $(W,T)$ with $T^q=0$ are the finite-dimensional $\Lambda_q$-modules, and $\delta_q$ is the class of the free module of rank one. Let $\syz_q\colon\Gamma_q\to\Gamma_q$ be the additive map with $\syz_q(\delta_j)=\delta_{q-j}$ for $1\le j\le q$; thus $\syz_q(\delta_j)$ is the class of the kernel of the projection of $\Lambda_q$ onto $\Lambda_q/(T^j)$.

\begin{lemma}\label{lem:syz}
Let $q$ be a power of the odd prime $p$.
\begin{enumerate}
\item[\textup{(1)}] Let $0\to K\to F\to M\to0$ be an exact sequence of finite-dimensional $\Lambda_q$-modules in which $F$ is free. Then $[K]\equiv\syz_q[M]$ modulo $\ZZ\,\delta_q$.
\item[\textup{(2)}] For all $y,y'\in\Gamma_q$ we have $\syz_q(y)\cdot y'\equiv\syz_q(y\cdot y')$ modulo $\ZZ\,\delta_q$.
\item[\textup{(3)}] For every $y\in\Gamma_q$, $u_q\cdot\syz_q(y)=u_q\cdot y+\bigl(\dim\syz_q(y)-\dim y\bigr)\,\delta_q$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Decompose $M$ into Jordan blocks, $M\cong\bigoplus_{j=1}^m\Lambda_q/(T^{s_j})$. The kernel of the projection $P=\Lambda_q^m\to M$ has class $\syz_q[M]$. Let $\pi\colon F\to M$ be any surjection from a free module. It lifts to a homomorphism $\varphi\colon F\to P$, which is surjective by Nakayama's lemma and therefore splits: $F=F'\oplus P'$ with $F'=\ker\varphi$ and $P'\cong P$. Then $\ker\pi\cong F'\oplus\ker(P\to M)$, and $F'$ is free.

(2) Both sides are additive in $y$ and in $y'$, so we may assume that $y=[M]$ and $y'=[N]$ are classes of modules. Let $0\to K\to P\to M\to0$ be as in (1), with $P$ free of rank $m$ and $[K]=\syz_q(y)$. Tensoring over $\kappa$ with $N$ gives an exact sequence $0\to K\otimes N\to P\otimes N\to M\otimes N\to0$ of $\Lambda_q$-modules, where $T$ acts on each term as $T\otimes1+1\otimes T$; their classes are $\syz_q(y)\,y'$, $m\,\delta_qy'$ and $y\,y'$. By Lemma~\ref{lem:products}(2) the middle term is free, and (1) applies.

(3) We have $\syz_q(u_q)=u_q$, because $q-\frac12(q\pm1)=\frac12(q\mp1)$. Applying (2) twice, $u_q\cdot\syz_q(y)\equiv\syz_q(u_q\cdot y)\equiv\syz_q(u_q)\cdot y=u_q\cdot y$ modulo $\ZZ\,\delta_q$, and the multiple of $\delta_q$ is found by comparing dimensions.
\end{proof}

\begin{proposition}\label{prop:reflect}
Let $a\ge2$ and $0\le r\le a$, and let $q$ be a power of the odd prime $p$.
\begin{enumerate}
\item[\textup{(1)}] $X_{a,a-r}(q)\equiv\syz_q\bigl(X_{a,r}(q)\bigr)$ modulo $\ZZ\,\delta_q$, and $u_q\cdot X_{a,a-r}(q)=u_q\cdot X_{a,r}(q)+(a-2r)\,q\,\delta_q$.
\item[\textup{(2)}] Let $f=X_1^{a_1}+\dots+X_n^{a_n}$ with $a_1=2$, let $\br=(r_1,\dots,r_n)$ with $r_1=1$ and $0\le r_i\le a_i$, and let $\bar\br$ be obtained from $\br$ by replacing $r_i$ with $a_i-r_i$ for some of the indices $i\ge2$. Then $F_{\bar\br}(q)=F_\br(q)$ for every $q$. If moreover the $a_i$ are prime to $p$ and $\br$ is a state, then $A_{\bar\br}=A_\br$ and $C_{\bar\br}=C_\br$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Let $T$ act as $X^a$ on the three terms of the exact sequence
\[
0\longrightarrow\kappa[X]/(X^{(a-r)q})\xrightarrow{\ \cdot X^{rq}\ }\kappa[X]/(X^{aq})\longrightarrow\kappa[X]/(X^{rq})\longrightarrow0.
\]
The middle term is free over $\Lambda_q$ with basis $1,X,\dots,X^{a-1}$, so Lemma~\ref{lem:syz}(1) gives the congruence, and Lemma~\ref{lem:syz}(3) gives the equation, since $\dim X_{a,a-r}(q)-\dim X_{a,r}(q)=(a-2r)q$.

(2) It suffices to change one index $i\ge2$. By (1), and because $\delta_qy=\dim(y)\,\delta_q$ for $y\in\Gamma_q$,
\[
H_{\bar\br}(q)-H_\br(q)=(a_i-2r_i)\,q\cdot\mu\Bigl(\delta_q\prod_{j\ne1,i}X_{a_j,r_j}(q)\Bigr)=(a_i-2r_i)\,q^{n-1}\prod_{j\ne1,i}r_j,
\]
and this is the difference of the leading terms $\bar r_1\cdots\bar r_nq^d$ and $r_1\cdots r_nq^d$. So $F_{\bar\br}=F_\br$, and in particular $C_{\bar\br}=C_\br$. For the last statement note that $\tau_a(a-r)=p-1-\tau_a(r)$, because $pr/a$ is not an integer. By Proposition~\ref{prop:multrule}(3), $\lambda_{p-1}\lambda_t=\lambda_{p-1-t}$ and $\lambda_{p-1}\lambda_\eta=\lambda_\eta$; hence $\lambda_\eta\lambda_{\tau_a(a-r)}=\lambda_\eta\lambda_{p-1}\lambda_{\tau_a(r)}=\lambda_\eta\lambda_{\tau_a(r)}$, and since $\tau_{a_1}(1)=\eta$ the product defining $A_\br$ does not change.
\end{proof}

\begin{theorem}\label{thm:square}
In the situation of Theorem~\ref{thm:diag} suppose that one of the exponents is equal to two. Let $\bar h$ be the least positive integer such that $p^{\bar h}\equiv\pm1$ modulo $a_i$ for every $i$, the sign being allowed to depend on $i$. Then the sequences $(A_j)$ and $(C_j)$ of Theorem~\ref{thm:diag}(3) are periodic with period $\bar h$, and the formulas \eqref{eq:eHKdiag} and \eqref{eq:hperiodic} hold with $\bar h$ in place of $h$.
\end{theorem}

\begin{proof}
We may assume $a_1=2$. The permutations $\sigma_a$ commute with the reflection $r\mapsto a-r$: since $pa\equiv a$ modulo $2a$, the distance from $p(a-r)$ to the nearest multiple of $2a$ is $a$ minus the distance from $pr$. The $i$th entry of $\sigma^{\bar h}(\one)$ is the distance from $p^{\bar h}$ to the nearest multiple of $2a_i$, which is $1$ or $a_i-1$ by the choice of $\bar h$. So $\br^{(\bar h)}$ is obtained from $\br^{(0)}=\one$ by reflecting some of the entries with index $i\ge2$, and therefore $\br^{(j+\bar h)}$ is obtained in the same way from $\br^{(j)}$, for every $j\ge0$. By Proposition~\ref{prop:reflect}(2), $A_{j+\bar h}=A_j$ and $C_{j+\bar h}=C_j$. The proof of Theorem~\ref{thm:diag}(4) used only the periodicity of these two sequences.
\end{proof}

\begin{corollary}\label{cor:onestep}
Let $p$ be an odd prime, let $a_1,\dots,a_n\ge2$ be integers with $n\ge2$, and let $R=\kappa\ps{X_1,\dots,X_n}/(X_1^{a_1}+\dots+X_n^{a_n})$ and $d=n-1$. Suppose that $p\equiv\pm1$ modulo $a_i$ for every $i$, and that one of the exponents is two or all of them are odd. Put $A=\mu\bigl(\prod_i\lambda_{\lfloor p/a_i\rfloor}\bigr)$. Then $h_{pq}(R)=A\,h_q(R)+\bigl(h_p(R)-A\bigr)q^d$ for every $q=p^e$, and consequently
\[
\eHK(R)=1+\frac{h_p(R)-p^d}{p^d-A},\qquad h_q(R)=\eHK(R)\,q^d-\bigl(\eHK(R)-1\bigr)A^e.
\]
\end{corollary}

\begin{proof}
Theorem~\ref{thm:square} with $\bar h=1$, respectively Remark~\ref{rem:oddexp}; the recursion is Theorem~\ref{thm:diag}(2) for the state $\one$, combined with Proposition~\ref{prop:reflect}(2) when there is a square.
\end{proof}

Every odd prime is congruent to $\pm1$ modulo $4$, and every prime $p\ge5$ is congruent to $\pm1$ modulo $3$ and modulo $6$. So the corollary applies to all diagonal hypersurfaces with a square and with further exponents from $\{2,3,4,6\}$, in every characteristic $p\ge5$; among them are the singularities $A_1$, $A_2$, $A_3$, $D_4$, $E_6$ and their suspensions by squares.

\begin{example}\label{ex:fifth}
Let $f=X^2+Y^2+Z^5$ and $p=7$. Then $7^2\equiv-1$ modulo $5$, so $\bar h=2$; the orbit of $\one$ is $(1,1,1)$, $(1,1,3)$, and $A_0=A_1=1$, $C_0=h_7(f)-49=38$, $C_1=H_{(1,1,3)}(7)-3\cdot49=58$. By \eqref{eq:eHKdiag}, $\eHK(f)=1+(38\cdot49+58)/(49^2-1)=\frac95$, in agreement with \eqref{eq:An}. The expression $1+(h_7-49)/(49-A_0)=\frac{43}{24}$ is not the Hilbert--Kunz multiplicity; that the one-step formula fails for this singularity was pointed out in \cite[Section~2]{CR25}. More generally, for $f=X^2+Y^2+Z^a$ with $p\nmid a$ every $A_\br$ is a coefficient of $\lambda_\eta^2=\lambda_0+\dots+\lambda_{p-1}$, so $\Lambda=1$, and \eqref{eq:hperiodic} says that $h_q(f)-\eHK(f)\,q^2$ is a periodic function of $e$, as \eqref{eq:An} shows directly.
\end{example}

\begin{example}\label{ex:nonmonotone}
Let $f=X^2+Y^2+Z^3+W^5$, of dimension three. For $p\ge7$ we have $\bar h=1$ if $p\equiv\pm1$ modulo $5$ and $\bar h=2$ if $p\equiv\pm2$ modulo $5$. Theorem~\ref{thm:square} gives the following values.
\[
\begin{array}{c|ccccccc}
p&7&11&13&17&19&29&31\\\hline
\eHK(f)&\frac{95694}{58817}&\frac{83}{51}&\frac{3926089}{2413382}&\frac{19632551}{12068746}&\frac{929}{571}&\frac{19829}{12189}&\frac{24221}{14889}\\[3pt]
&1.626979&1.627451&1.626800&1.626727&1.626970&1.626795&1.626771
\end{array}
\]
For instance, for $p=7$ the orbit is $(1,1,1,1)$, $(1,1,1,3)$ with $(A_0,A_1)=(3,5)$ and $(C_0,C_1)=(212,346)$. The values do not decrease with $p$. For the quadrics, by contrast, $\eHK(\Rpd)$ is a decreasing function of the characteristic, by the theorem of Meng \cite{Men26}; see also \cite{PSSY25}.
\end{example}

\section{Sums of squares and one further power}\label{sec:power}

We now evaluate the constants of Theorems~\ref{thm:diag} and~\ref{thm:square} for the hypersurfaces
\[
f_{d,a}:=X_1^2+\dots+X_d^2+Z^a\qquad(d\ge1,\ a\ge2),
\]
of dimension $d$. For $a=2$ this is the quadric $\Rpd$ and for $a=3$ the hypersurface $\Spd$; in general $f_{d,a}$ defines the singularity of type $A_{a-1}$. The state $\one$ has $A_\one=\mu(\lambda_\eta^{\,d}\lambda_{\lfloor p/a\rfloor})$ and $C_\one=h_p(f_{d,a})-p^d$, and if $p\equiv\pm1$ modulo $a$ these two numbers determine the whole Hilbert--Kunz function (Corollary~\ref{cor:onestep}). Both are values of universal polynomials.

\subsection{The coefficients of the powers of \texorpdfstring{$\lambda_\eta$}{lambda eta}}
For $r\ge0$ and $0\le j\le p-1$ let $N_r(j):=\mu(\lambda_\eta^{\,r}\lambda_j)$, which by Proposition~\ref{prop:multrule}(2) is the coefficient of $\lambda_j$ in $\lambda_\eta^{\,r}$. Thus $\omega_{p,d}=N_{d+1}(0)=N_d(\eta)$ and $\omega'_{p,d}=N_d(\zeta)$.

\begin{proposition}\label{prop:universal}
Let $p$ be an odd prime.
\begin{enumerate}
\item[\textup{(1)}] The numbers $N_r(j)$ are nonnegative integers, $N_r(j)=N_r(p-1-j)$ for $r\ge1$, and $N_2(j)=1$ for all $j$.
\item[\textup{(2)}] For $r\ge1$ and $0\le j\le\eta$, $N_{r+1}(j)=N_r(\eta)+2\sum_{s=1}^jN_r(\eta-s)$.
\item[\textup{(3)}] Define polynomials $P_r(p,z)$ with rational coefficients, for $r\ge2$, by $P_2=1$ and
\[
P_{r+1}(p,z)=P_r(p,p)+2\sum_{s=1}^{(z-1)/2}P_r(p,p-2s),
\]
where the sum of the polynomial $P_r(p,p-2s)$ over $1\le s\le j$ is regarded as a polynomial in $j=(z-1)/2$. Then $P_r$ has total degree $r-2$, and $N_r(j)=P_r(p,2j+1)$ for every odd prime $p$ and $0\le j\le\eta$.
\end{enumerate}
The first of these polynomials are
\begin{gather*}
P_3=z,\qquad P_4=\frac{2pz-z^2+1}2,\qquad P_5=\frac{z\,(3p^2+4-z^2)}6,\\
P_6=\frac{z^4-4pz^3-10z^2+(8p^3+20p)\,z+9}{24},\qquad P_7=\frac{z\bigl(z^4-(10p^2+20)z^2+25p^4+60p^2+64\bigr)}{120}.
\end{gather*}
\end{proposition}

\begin{proof}
(1) Nonnegativity is Proposition~\ref{prop:multrule}(1). By part (3) of that proposition, $\lambda_{p-1}\lambda_\eta^{\,r}=\lambda_\eta^{\,r}$ for $r\ge1$, while multiplication by $\lambda_{p-1}$ exchanges $\lambda_j$ and $\lambda_{p-1-j}$; this gives the symmetry. Also $\lambda_\eta^2=\lambda_0+\dots+\lambda_{p-1}$. (2) By Proposition~\ref{prop:multrule}(3), $N_{r+1}(j)=\mu\bigl(\lambda_\eta^{\,r}\cdot\lambda_\eta\lambda_j\bigr)=\sum_{k=\eta-j}^{\eta+j}N_r(k)$, and $N_r(\eta+s)=N_r(\eta-s)$ by (1). (3) The index $\eta-s$ corresponds to $z=p-2s$, and the index $\eta$ to $z=p$. So the recursion for the $P_r$ is the recursion (2), and the claim follows by induction on $r$, starting from $N_2=1$.
\end{proof}

By construction $P_r(p,1)=P_{r-1}(p,p)$, and these are the numbers $\omega_{p,r-1}$. From the list we read off the values of Remark~\ref{rem:closedp} once more, and
\begin{equation}\label{eq:omega678}
\omega_{p,6}=\frac{5p^4+10p^2+9}{24},\qquad\omega_{p,7}=\frac{p\,(2p^4+5p^2+8)}{15},\qquad\omega_{p,8}=\frac{61p^6+175p^4+259p^2+225}{720},
\end{equation}
the last one from $P_8(p,p)$. For the $A_2$ hypersurface, $\omega'_{p,d}=P_d(p,2\zeta+1)$, where $2\zeta+1=\frac13(2p+\eps)$ if $p\equiv\eps=\pm1$ modulo $3$; for instance
\[
\omega'_{p,3}=\frac{2p+\eps}3,\qquad\omega'_{p,4}=\frac{4p^2+\eps p+4}9,\qquad\omega'_{p,5}=\frac{(2p+\eps)(23p^2-4\eps p+35)}{162}.
\]
Polynomial expressions for the numbers $\omega_{p,d}$ are obtained in other ways in \cite{Men26,PSSY25}.

\subsection{The first-level excess}

\begin{theorem}\label{thm:excess}
Let $p$ be an odd prime, let $3\le a<p$, write $p=am+s$ with $1\le s\le a-1$, and let $d\ge1$. Then
\begin{equation}\label{eq:excess}
h_p(f_{d,a})-p^d=a\sum_{j=0}^{m-1}(2j+1)\,N_d(j)+(2p-s)\,N_d(m)+2p\sum_{j=m+1}^{\eta-1}N_d(j)+p\,N_d(\eta).
\end{equation}
All terms on the right are nonnegative integers.
\end{theorem}

\begin{proof}
The class of $Z^a$ on $\kappa[Z]/(Z^p)$ is $[Z^a]_p=(a-s)\,\delta_m+s\,\delta_{m+1}$, and $h_p(f_{d,a})=\mu\bigl(u_p^{\,d}\,[Z^a]_p\bigr)$ by \eqref{eq:hqdiag}. Note that $m\ge1$ and $m+1\le\eta$. Put
\[
B:=(a-s)\,(\lambda_{m-1}+\lambda_m)+s\,(\lambda_m+\lambda_{m+1})\in\Gamma_p.
\]
Let $l$ be odd with $1\le l\le p-1$, and let $k=p-l$, which is even. We claim that
\[
\chi_k(\lambda_\eta)=\chi_l(u_p),\qquad\chi_k(\lambda_{j-1}+\lambda_j)=4\cos^2(l\vth)\,\chi_l(\delta_j)\quad(1\le j\le p-1).
\]
The first equation follows from \eqref{eq:chiu}: $\cos(k\vth)=\sin(l\vth)$, and $(-1)^{\eta+k/2}=\epsilon_l$. For the second, recall from the proof of Proposition~\ref{prop:multrule} that $\chi_k(\lambda_j)=\sin((2j+1)l\vth)/\sin(l\vth)$. So $\chi_k(\lambda_{j-1}+\lambda_j)=2\sin(2jl\vth)\cos(l\vth)/\sin(l\vth)$, while $\chi_l(\delta_j)=\sin(2jl\vth)/\bigl(2\sin(l\vth)\cos(l\vth)\bigr)$. Consequently $\chi_k(B)=4\cos^2(l\vth)\,\chi_l\bigl([Z^a]_p\bigr)$, and $\chi_0(B)=0$ because $\chi_0(\lambda_j)=(-1)^j$.

We apply Proposition~\ref{prop:characters}(3) twice. For $b=u_p^{\,d}\,[Z^a]_p$ we have $\chi_0(b)=p^{d+1}$, and $\chi_k(b)=0$ for even $k\ge2$ by \eqref{eq:chiu}; so
\[
h_p(f_{d,a})-p^d=\frac1p\sum_{\substack{1\le l<p\\ l\text{ odd}}}2\cos^2(l\vth)\,\chi_l(u_p)^d\,\chi_l\bigl([Z^a]_p\bigr).
\]
For $b'=\lambda_\eta^{\,d+2}B$ we have $\chi_0(b')=0$, and $\chi_k(b')=0$ for odd $k$. For even $k=p-l$ we have $1+\cos t_k=2\sin^2(l\vth)$ and $\chi_k(\lambda_\eta)^{d+2}=\chi_l(u_p)^d/\sin^2(l\vth)$. Hence
\[
\mu\bigl(\lambda_\eta^{\,d+2}B\bigr)=\frac1p\sum_{\substack{1\le l<p\\ l\text{ odd}}}2\,\chi_l(u_p)^d\cdot4\cos^2(l\vth)\,\chi_l\bigl([Z^a]_p\bigr)=4\bigl(h_p(f_{d,a})-p^d\bigr).
\]
Let $k_j$ be the coefficient of $\lambda_j$ in $\lambda_\eta^2B$. By Proposition~\ref{prop:multrule}(2), $\mu\bigl(\lambda_\eta^{\,d+2}B\bigr)=\sum_{j=0}^{p-1}k_jN_d(j)$. Since $\lambda_\eta^2=\sum_k\lambda_k$, the coefficient of $\lambda_j$ in $\lambda_\eta^2\lambda_i$ is the number of terms of the product $\lambda_i\lambda_j$, which for $i,j\le\eta$ is $2\min(i,j)+1$ by \eqref{eq:multrule}. Therefore, for $0\le j\le\eta$,
\begin{align*}
k_j&=(a-s)\bigl(2\min(m-1,j)+1\bigr)+a\bigl(2\min(m,j)+1\bigr)+s\bigl(2\min(m+1,j)+1\bigr)\\
&=\begin{cases}2a\,(2j+1),&j<m,\\4p-2s,&j=m,\\4p,&m<j\le\eta,\end{cases}
\end{align*}
where we have used $am+s=p$. Moreover $k_{p-1-j}=k_j$, because $\lambda_\eta^2B$ is fixed under multiplication by $\lambda_{p-1}$, and $N_d(p-1-j)=N_d(j)$ by Proposition~\ref{prop:universal}(1). So $4\bigl(h_p(f_{d,a})-p^d\bigr)=2\sum_{j=0}^{\eta-1}k_jN_d(j)+k_\eta N_d(\eta)$, which is four times the right side of \eqref{eq:excess}.
\end{proof}

For $a=2$ the corresponding statement is $h_p(\Rpd)-p^d=N_{d+3}(0)-N_{d+1}(0)=\sum_{j=1}^{p-1}N_{d+1}(j)$, by \eqref{eq:alphasec} and $\lambda_\eta^2=\sum_j\lambda_j$. Thus for all the hypersurfaces $f_{d,a}$ the number $h_p-p^d$ is a sum of numbers of Jordan blocks with positive weights, whereas the trigonometric expressions \eqref{eq:hpS} and \eqref{eq:alphasec} for the same numbers are alternating sums.

\subsection{Closed forms}

\begin{corollary}\label{cor:closed}
Let $p$ be an odd prime, let $3\le a<p$, and suppose that $p\equiv\eps$ modulo $a$ with $\eps=\pm1$. Put $\mathsf P=\eps p$ and $\mathsf T=p^2+\eps p$. Then $A_\one=P_d\bigl(p,\frac1a(2p+\eps(a-2))\bigr)$, and:
\begin{enumerate}
\item[\textup{(1)}] for $d=2$: $A_\one=1$, $h_p(f_{2,a})-p^2=\dfrac{(a-1)(p^2-1)}a$, and $\eHK(f_{2,a})=2-\dfrac1a$;
\item[\textup{(2)}] for $d=3$: $A_\one=\dfrac{2p+\eps(a-2)}a$, $h_p(f_{3,a})-p^3=\dfrac{(p-\eps)\bigl((3a^2-4)\,\mathsf T+4(a-1)(a-2)\bigr)}{6a^2}$, and
\[
\eHK(f_{3,a})=\frac{(9a^2-4)\,\mathsf T+2(a-2)(5a-2)}{6a\,\bigl(a\,\mathsf T+a-2\bigr)};
\]
\item[\textup{(3)}] for $d=4$:
\[
\eHK(f_{4,a})=\frac{(4a^3-2a+1)(\mathsf P^3+\mathsf P^2)+(5a^3-13a^2+16a-5)\,\mathsf P+3(a-1)(3a-1)}{3a\,\bigl(a^2(\mathsf P^3+\mathsf P^2+\mathsf P)-2(a-1)(\mathsf P-1)\bigr)}.
\]
\end{enumerate}
In each case $h_{p^e}(f_{d,a})=\eHK(f_{d,a})\,p^{de}-\bigl(\eHK(f_{d,a})-1\bigr)A_\one^{\,e}$ for all $e\ge0$.
\end{corollary}

\begin{proof}
If $\eps=1$, then $s=1$ and $m=(p-1)/a$; if $\eps=-1$, then $s=a-1$ and $m=(p+1)/a-1$. In both cases $2m+1=\frac1a(2p+\eps(a-2))$, and $A_\one=N_d(m)=P_d(p,2m+1)$. The number $h_p-p^d$ is given by \eqref{eq:excess}, in which $N_d(j)=P_d(p,2j+1)$. For $d=2$ all $N_2(j)$ are equal to one. For $d=3$ we have $N_3(j)=2j+1$, and the sum is $\frac a3\,m(4m^2-1)+(2p-s)(2m+1)+2p\bigl(\eta^2-(m+1)^2\bigr)+p^2$. Substituting the values of $m$ and $s$ gives the stated polynomials, and then $\eHK=1+(h_p-p^d)/(p^d-A_\one)$ by Corollary~\ref{cor:onestep}; for $d=3$ note that $p^3-A_\one=\frac1a(p-\eps)(a\,\mathsf T+a-2)$. The case $d=4$ is the same computation with $N_4(j)=P_4(p,2j+1)$; we have carried out this summation with a computer algebra system.
\end{proof}

For $a=3$ and $d=3$ this is the formula for $\beta_{p,3}$ of Example~\ref{ex:A2threefold}. In dimensions four and five the $A_2$ hypersurface has, for $p\ge5$ and $p\equiv\eps=\pm1$ modulo $3$,
\[
\beta_{p,4}=\frac{103p^3+103\eps p^2+61p+48\eps}{9\,(9p^3+9\eps p^2+5p+4\eps)},\qquad\beta_{p,5}=\frac{11401p^4+11401\eps p^3+8871p^2+7571\eps p+2660}{60\,(162p^4+162\eps p^3+116p^2+101\eps p+35)},
\]
the first by part (3) of the corollary and the second by the same computation with $P_5$.

\begin{example}\label{ex:A3}
Every odd prime is congruent to $\pm1$ modulo $4$, so for $a=4$ the corollary applies in every characteristic $p\ge5$. In dimension three,
\[
\eHK\bigl(X_1^2+X_2^2+X_3^2+Z^4\bigr)=\frac{35\,\mathsf T+18}{12\,(2\mathsf T+1)},\qquad\mathsf T=p^2+\eps p,\quad p\equiv\eps\pmod4,
\]
which is $\frac{89}{61}$, $\frac{124}{85}$ and $\frac{967}{663}$ for $p=5,7,11$; and $A_\one=\frac12(p+\eps)$, so that for $p=5$ the Hilbert--Kunz function is $h_{5^e}=\frac{89}{61}\,125^e-\frac{28}{61}\,3^e$.
\end{example}

\begin{remark}\label{rem:largep}
Letting $p\to\infty$ in Corollary~\ref{cor:closed} we find the limits $2-\frac1a$, $\frac32-\frac2{3a^2}$ and $\frac43-\frac{2a-1}{3a^3}$ of $\eHK(f_{d,a})$ for $d=2,3,4$, along the primes $p\equiv\pm1$ modulo $a$. For $a=3$ they are $\frac53$, $\frac{77}{54}$ and $\frac{103}{81}$, and the same expressions with $a=2$ are the numbers $1+c_d=\frac32,\frac43,\frac{29}{24}$ of the quadrics. By the theorem of Gessel and Monsky \cite{GM10} the limit of the Hilbert--Kunz multiplicity of a diagonal hypersurface as $p\to\infty$ exists without any restriction on the residue class of $p$. The function which interpolates the numbers $q^{-n}\dim_\kappa W_q/f^iW_q$, and its limit as $p\to\infty$, are studied for diagonal $f$ in \cite{CSTZ24}; in the notation of \S\ref{ss:concave} this is the function $P^{(n)}$ for general diagonal equations.
\end{remark}


\begin{thebibliography}{CSTZ24}

\bibitem[AE08]{AE08} I.~M. Aberbach and F.~Enescu, \emph{Lower bounds for Hilbert--Kunz multiplicities in local rings of fixed dimension}, Michigan Math. J. \textbf{57} (2008), 1--16.

\bibitem[AE13]{AE13} I.~M. Aberbach and F.~Enescu, \emph{New estimates of Hilbert--Kunz multiplicities for local rings of fixed dimension}, Nagoya Math. J. \textbf{212} (2013), 59--85.

\bibitem[BS13]{BS13} M.~P. Brodmann and R.~Y. Sharp, \emph{Local Cohomology: An Algebraic Introduction with Geometric Applications}, 2nd ed., Cambridge Univ. Press, 2013.

\bibitem[CH98]{CH98} L.~Chiang and Y.-C. Hung, \emph{On Hilbert--Kunz functions of some hypersurfaces}, J. Algebra \textbf{199} (1998), 499--527.

\bibitem[CR25]{CR25} J.~Castillo-Rey, \emph{Strong Watanabe--Yoshida conjecture for complete intersections}, preprint, arXiv:2506.09019, 2025.

\bibitem[CSA24]{CSA24} N.~O. Cox-Steib and I.~M. Aberbach, \emph{Bounds for the Hilbert--Kunz multiplicity of singular rings}, Acta Math. Vietnam. \textbf{49} (2024), 39--60.

\bibitem[CSR26]{CSR26} N.~Cox-Steib and R.~Redner, \emph{The linear algebra of the Han--Monsky representation ring}, Electron. J. Linear Algebra \textbf{42} (2026), 329--348.

\bibitem[CSTZ24]{CSTZ24} A.~Caminata, S.~Shideler, K.~Tucker and F.~Zerman, \emph{$F$-signature functions of diagonal hypersurfaces}, preprint, arXiv:2403.12863, 2024; to appear in Math. Z.

\bibitem[CZ25]{CZ25} A.~Caminata and F.~Zerman, \emph{Hilbert--Kunz series, $F$-signature series, and weak $p$-fractals}, preprint, arXiv:2510.19355, 2025.

\bibitem[DGPS]{DGPS} W.~Decker, G.-M. Greuel, G.~Pfister and H.~Sch\"onemann, \textsc{Singular} 4-4-1 --- \emph{A computer algebra system for polynomial computations}, \url{https://www.singular.uni-kl.de}.

\bibitem[Eis95]{Eis95} D.~Eisenbud, \emph{Commutative Algebra with a View Toward Algebraic Geometry}, Graduate Texts in Mathematics 150, Springer, New York, 1995.

\bibitem[EKM08]{EKM08} R.~Elman, N.~Karpenko and A.~Merkurjev, \emph{The Algebraic and Geometric Theory of Quadratic Forms}, Amer. Math. Soc. Colloquium Publications 56, Amer. Math. Soc., Providence, RI, 2008.

\bibitem[ES05]{ES05} F.~Enescu and K.~Shimomoto, \emph{On the upper semi-continuity of the Hilbert--Kunz multiplicity}, J. Algebra \textbf{285} (2005), 222--237.

\bibitem[FH79]{FH79} W.~Fulton and J.~Hansen, \emph{A connectedness theorem for projective varieties, with applications to intersections and singularities of mappings}, Ann. of Math. (2) \textbf{110} (1979), 159--166.

\bibitem[GM10]{GM10} I.~M. Gessel and P.~Monsky, \emph{The limit as $p\to\infty$ of the Hilbert--Kunz multiplicity of $\sum x_i^{d_i}$}, preprint, arXiv:1007.2004, 2010.

\bibitem[HM93]{HM93} C.~Han and P.~Monsky, \emph{Some surprising Hilbert--Kunz functions}, Math. Z. \textbf{214} (1993), 119--135.

\bibitem[HS06]{HS06} C.~Huneke and I.~Swanson, \emph{Integral Closure of Ideals, Rings, and Modules}, London Math. Soc. Lecture Note Series 336, Cambridge Univ. Press, 2006.

\bibitem[Hun13]{Hun13} C.~Huneke, \emph{Hilbert--Kunz multiplicity and the $F$-signature}, in \emph{Commutative Algebra}, Springer, New York, 2013, 485--525.

\bibitem[HY02]{HY02} C.~Huneke and Y.~Yao, \emph{Unmixed local rings with minimal Hilbert--Kunz multiplicity are regular}, Proc. Amer. Math. Soc. \textbf{130} (2002), 661--665.

\bibitem[IMM22]{IMM22} A.~Iarrobino, P.~Macias Marques and C.~McDaniel, \emph{Artinian algebras and Jordan type}, J. Commut. Algebra \textbf{14} (2022), 365--414.

\bibitem[JNS+23]{JNS+23} J.~Jeffries, Y.~Nakajima, I.~Smirnov, K.-i. Watanabe and K.-i. Yoshida, \emph{Lower bounds on Hilbert--Kunz multiplicities and maximal $F$-signatures}, Math. Proc. Cambridge Philos. Soc. \textbf{174} (2023), 247--271.

\bibitem[Kah25]{Kah25} Y.~Kahane, \emph{A proof of a conjecture of Watanabe--Yoshida via Ehrhart theory}, preprint, arXiv:2512.20442, 2025.

\bibitem[KK12]{KK12} K.~Kaveh and A.~G. Khovanskii, \emph{Newton--Okounkov bodies, semigroups of integral points, graded algebras and intersection theory}, Ann. of Math. (2) \textbf{176} (2012), 925--978.

\bibitem[Kun69]{Kun69} E.~Kunz, \emph{Characterizations of regular local rings of characteristic $p$}, Amer. J. Math. \textbf{91} (1969), 772--784.

\bibitem[Kun76]{Kun76} E.~Kunz, \emph{On Noetherian rings of characteristic $p$}, Amer. J. Math. \textbf{98} (1976), 999--1013.

\bibitem[Mat86]{Mat86} H.~Matsumura, \emph{Commutative Ring Theory}, Cambridge Univ. Press, 1986.

\bibitem[Men25]{Men25} C.~Meng, \emph{Limits of $F$-invariants and Riemann--Stieltjes integral}, preprint, arXiv:2507.13898, 2025 (first version under the title \emph{Analysis in Hilbert--Kunz theory}).

\bibitem[Men26]{Men26} C.~Meng, \emph{Hilbert--Kunz multiplicity of quadrics decreases}, preprint, arXiv:2606.04346, 2026.

\bibitem[Mon83]{Mon83} P.~Monsky, \emph{The Hilbert--Kunz function}, Math. Ann. \textbf{263} (1983), 43--49.

\bibitem[MT06]{MT06} P.~Monsky and P.~Teixeira, \emph{$p$-Fractals and power series II. Some applications to Hilbert--Kunz theory}, J. Algebra \textbf{304} (2006), 237--255.

\bibitem[PSSY25]{PSSY25} I.~Pak, B.~Shapiro, I.~Smirnov and K.-i. Yoshida, \emph{Hilbert--Kunz multiplicity of quadrics via Ehrhart theory}, preprint, arXiv:2508.17915, 2025.

\bibitem[Ser00]{Ser00} J.-P. Serre, \emph{Local Algebra}, Springer Monographs in Mathematics, Springer, Berlin, 2000.

\bibitem[SGA2]{SGA2} A.~Grothendieck, \emph{Cohomologie locale des faisceaux coh\'erents et th\'eor\`emes de Lefschetz locaux et globaux (SGA~2)}, North-Holland, Amsterdam, 1968.

\bibitem[Stacks]{Stacks} The Stacks Project Authors, \emph{The Stacks Project}, \url{https://stacks.math.columbia.edu}, 2026.

\bibitem[Tri21]{Tri21} V.~Trivedi, \emph{The lower bound on the HK multiplicities of quadric hypersurfaces}, preprint, arXiv:2101.03905, 2021.

\bibitem[Tri23]{Tri23} V.~Trivedi, \emph{The Hilbert--Kunz density functions of quadric hypersurfaces}, Adv. Math. \textbf{430} (2023), 109207.

\bibitem[WY00]{WY00} K.-i. Watanabe and K.-i. Yoshida, \emph{Hilbert--Kunz multiplicity and an inequality between multiplicity and colength}, J. Algebra \textbf{230} (2000), 295--317.

\bibitem[WY01]{WY01} K.-i. Watanabe and K.-i. Yoshida, \emph{Hilbert--Kunz multiplicity of two-dimensional local rings}, Nagoya Math. J. \textbf{162} (2001), 87--110.

\bibitem[WY05]{WY05} K.-i. Watanabe and K.-i. Yoshida, \emph{Hilbert--Kunz multiplicity of three-dimensional local rings}, Nagoya Math. J. \textbf{177} (2005), 47--75.

\end{thebibliography}
\end{document}